\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{circleplustext}{2295}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{hatwide}{0302}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{tildewider}{02DC}
\pdfglyphtounicode{tildewidest}{02DC}
\pdfglyphtounicode{mapsto}{21A6}
\fi
\usepackage{amsmath,amssymb}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\AtBeginDocument{\typeout{LAYOUT paper=\the\paperwidth,\the\paperheight;
 body=\the\textwidth,\the\textheight; offsets=\the\oddsidemargin,\the\evensidemargin,\the\topmargin;
 head=\the\headheight,\the\headsep; foot=\the\footskip}}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\ifdefined\pdfliteral
\let\LMmapsto\mapsto
\renewcommand{\mapsto}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF21A6> >> BDC}%
  \LMmapsto\pdfliteral direct{EMC}}}
\newcommand{\LMsymboltext}[2]{\mathord{%
  \pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}%
  #2\pdfliteral direct{EMC}}}
\let\LMwidetilde\widetilde
\newcommand{\LMcapitalF}{F}
\renewcommand{\widetilde}[1]{%
  \def\LMbase{#1}%
  \ifx\LMbase\LMcapitalF\LMsymboltext{00460303}{\LMwidetilde{#1}}%
  \else\LMwidetilde{#1}\fi}
\else
\newcommand{\LMsymboltext}[2]{#2}
\fi
\hypersetup{pdftitle={A strong classification of Lie brackets for smooth small-time local controllability},
  pdfsubject={Scalar-input analytic control-affine systems and free Lie algebras},
  pdfauthor={Haibo Lu}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Lfr}{\mathfrak L}
\newcommand{\nfr}{\mathfrak n}
\newcommand{\hfr}{\mathfrak h}
\newcommand{\Afr}{\mathcal A}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Tc}{\mathcal T}
\newcommand{\Kc}{\mathcal K}
\newcommand{\gradF}{F^{\mathrm g}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cc}{C^\infty_c}
\newcommand{\ST}{\textup{smooth-STLC}}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\parthead}[1]{\par\noindent\textbf{#1}\enspace}
\title[Strong classification of Lie brackets]{A strong classification of Lie brackets for smooth small-time local controllability}
\author[Haibo Lu]{Haibo Lu\\Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
For scalar-input real analytic control-affine systems at a drift
equilibrium, we construct a rational bihomogeneous basis of the real
free Lie algebra. One partition works at every input cutoff and on
all positive orders together, with unrestricted drift counts.
If good evaluations span the state space and bad evaluations vanish,
the system is smoothly small-time locally controllable.
Such controllability requires each bad evaluation to lie in the
good span. This answers Beauchard and Marbach's Open problem~5.4.
We determine possible bad counts and sharp drift bounds.
For same-dimensional analytic realizations of labelled bracket
evaluations through input order $k\ge4$, full span through four gives
bounded-degree polynomial witnesses for each attainable controllability
outcome. If the linearized reachable space has dimension at most
three or order four adds no direction, we decide at $k=4$ whether
some realization is controllable and whether all are. Full span then
implies agreement. These cases cover dimensions $d\le4$.
\end{abstract}
\maketitle

\section{The classification problem}\label{sec:intro}

In the four-dimensional example of Beauchard and Marbach
\cite[Proposition~1.21]{BMq}, two quartic brackets have values
$4e_4$ and $-24\lambda e_4$ at the origin. For $\lambda>0$ the two
vectors span the same line, yet controllability depends on their
relative sizes. In their basis $\Bcal^\star$ both
brackets are classified as bad.
Allowing one bad value to compensate for the other therefore misses
the dependence on $\lambda$.

Can we choose a basis so that controllability requires compensation
by good values alone, while retaining a sufficient condition for
controllability? We prove that a single choice works simultaneously
at all input orders.

We consider the system
\begin{equation}\label{eq:system}
  \dot z=f_0(z)+u f_1(z),\qquad z(0)=0,\qquad f_0(0)=0
\end{equation}
on $\R^d$, for any $d\ge1$. Both vector fields are real analytic near
the origin, and $u$ is real valued. We use the controllability notion
of \cite[Definitions~1.2 and~1.3]{BMq}.

\begin{definition}\label{def:stlc}
System \eqref{eq:system} is \emph{smoothly small-time locally
controllable} (\ST) if for every integer $m\ge0$ and every $T,\rho>0$
there exists $r>0$ such that every $z_*$ with $|z_*|<r$ is equal to
$z(T;u)$ for some
\[
 u\in W^{m,\infty}_0(0,T),\qquad
 \|u\|_m:=\sum_{j=0}^m\|u^{(j)}\|_{L^\infty(0,T)}\le\rho .
\]
The traces of orders $0,\ldots,m-1$ vanish at both ends. There is no
trace condition for $m=0$.
\end{definition}

Let $\Lfr$ be the real free Lie algebra on the drift letter $X_0$
and the input letter $X_1$. Write $S_{p,n}$ for the component with
$p$ occurrences of $X_1$ and $n$ of $X_0$, and set
$S_p=\bigoplus_{n\ge0} S_{p,n}$. We call $p$ the input order.
Each element of a bihomogeneous basis belongs to one $S_{p,n}$ and
may be a linear combination of bracket monomials. Substitution of
$f_i$ for $X_i$ gives a vector field $f_b$ for each $b\in\Lfr$.
As in \cite[Definitions~1.5--1.10]{BMq}, we use
\[
  [V,W]=DW\,V-DV\,W,\qquad E(b)=f_b(0).
\]
We write $\ad_a b=[a,b]$. Spans consist of finite real linear
combinations, and inclusions allow equality.

\begin{definition}[{\cite[Definition~5.3, (5.5)]{BMq}}]\label{def:strong}
A bihomogeneous basis $\Bcal$ \emph{strongly classifies} the input
orders $1,\ldots,k$ if its elements in those orders admit a partition
into good and bad elements with respective spans $G_{\le k}$ and
$D_{\le k}$ such that, for every system \eqref{eq:system},
\begin{align}
 E(G_{\le k})=\R^d,\quad E(D_{\le k})=\{0\}
       &\quad\Longrightarrow\quad \ST,                         \label{eq:suff}\\
 \ST &\quad\Longrightarrow\quad E(D_{\le k})\subset E(G_{\le k}).
                                                                 \label{eq:nec}
\end{align}
There is no restriction on $n$ in either implication.
\end{definition}

The classification problem goes back to Kawski
\cite[Sections~1.6.3 and~5.3]{BMq}. In a \emph{weak}
classification one keeps \eqref{eq:suff} and replaces
\eqref{eq:nec} by a test for each bad element $b$ separately.
Under \ST, $E(b)$ must lie in the span of the values of
\emph{all} the other basis elements in the specified orders
\cite[Definition~5.3, (5.4)]{BMq}. Beauchard and Marbach prove
weak classification through order four for their basis
$\Bcal^\star$ \cite[Theorem~1.18]{BMq}.

Their result for factor-parity Hall sets treats all orders and
several inputs under the Lie algebra rank condition. If all other
bad values vanish, a bad value outside the good span obstructs
$L^\infty$ small-time local controllability
\cite[Theorem~1.7, (1.3)--(1.4)]{BMh}. Under this vanishing
hypothesis the good span equals the span of all the other values.

In \cite[pp.~26--27, Definition~5.3 and Open problem~5.4]{BMq},
Beauchard and Marbach ask whether \emph{some} bihomogeneous basis
satisfies both \eqref{eq:suff} and \eqref{eq:nec} for $k=4$.

We answer this question by using the coefficient of a single word.
Realize $\Lfr$ in the free associative algebra with $[a,b]=ab-ba$,
write $1,0$ for the letters $X_1,X_0$ in a word, and put
\[
                   \chi_{p,n}(b)=[1^p0^n]b .
\]
A rational basis will mean a basis of the real algebra whose elements
have rational word coefficients.

\begin{mainthm}\label{thm:main}
There is a rational bihomogeneous basis of $\Lfr$ and a single
partition of its positive input orders that strongly classifies
$1,\ldots,k$ for every $k\ge1$. The two implications also hold for
the union of all positive orders. In each bidegree with $p>0$ even and $n$ odd
there is exactly one bad element $R_{p,n}$, and the good elements
span
\begin{equation}\label{eq:hyperplane}
             G_{p,n}=\ker(\chi_{p,n}|_{S_{p,n}}).
\end{equation}
All other elements of positive input order are good. Every good
element can be chosen to be a bracket monomial.
\end{mainthm}

Taking $k=4$ in Theorem~\ref{thm:main} answers Open problem~5.4
affirmatively. In particular, the basis has thirteen good elements
and one bad element in $S_{4,5}$. Our proof of \eqref{eq:suff}
gives smooth compactly supported controls. For this partition the
proof of \eqref{eq:nec} uses only $m=0$ in Definition~\ref{def:stlc}.

The basis is prescribed in \cite[Open problem~1.20]{BMq}. There one
seeks a subset of $\Bcal^\star$ at all orders. Vanishing on that
subset together with full Lie rank should imply \ST. In the
necessary condition (1.28) of that paper, \ST\ should imply
that for each $b$ in the subset, $E(b)$ lies in the span of the
values of $\Bcal^\star\setminus\{b\}$. Our change of basis
leaves this question open.

The key to Theorem~\ref{thm:main} is to choose the same $R_{p,n}$
for steering and for compensation. For steering, we use the series of iterated
integrals of the drift and input. At a suitable reference control,
the logarithm of each finite truncation has surjective differential
in the free Lie coordinates with time fixed. Time reversal and
changes of sign give successive series $P_j$. At length $j=p+n$
we take $R_{p,n}$ from $\log P_{j-1}$.
Through length $j$, $\log P_j$ then belongs to the Lie subalgebra
generated by $X_0$ and the bad elements (Lemma~\ref{lem:center}).

At truncation length $L$ we choose to place $P_L$ on the left in
\eqref{eq:prescribe}. We expand $P_L-1$ in products of bihomogeneous
components of $\log P_L$. After scaling, each such product through
the leading order of the variation in \eqref{eq:ball} begins with a
Lie factor whose value vanishes at the origin under the hypotheses
of \eqref{eq:suff}.

For compensation, we use
\begin{equation*}\tag{1.4a}\label{eq:comb}
      L_p=\ad_{X_1}^p X_0,\qquad
      \Delta b=[b,X_0],\qquad
      V_{p,n}=\Delta^{n-1}L_p\quad(n\ge1).
\end{equation*}
For even $p>0$, controllability requires $E(L_p)$ to lie in the
span of values of strictly lower input order. Beauchard and Marbach
proved this under the weaker primitive norm hypothesis
\cite[Theorem~1.10, (1.18)]{BMo}. Proposition~\ref{prop:first}
gives a direct estimate. The lower span is invariant under
$Df_0(0)$, so it also contains every $E(V_{p,n})$.

For even $p>0$ and odd $n$, integration against a Bernoulli polynomial gives
$\chi_{p,n}(R_{p,n})\ne0$. Since $\chi_{p,n}(V_{p,n})=1$,
\[
       R_{p,n}-\chi_{p,n}(R_{p,n})V_{p,n}\in G_{p,n}
\]
by \eqref{eq:hyperplane}. Induction on $p$ now expresses every bad
value as a linear combination of good values.

\subsection{The number of bad elements}

Beauchard and Marbach ask whether the number of good elements in
$S_{4,5}$ is the same for all weakly classifying bases and partitions
\cite[Section~5.3.1]{BMq}. The number varies even among strong
classifications, each of which is weak. For strong classifications
we determine the entire interval of possible bad counts in each
bidegree. Its upper endpoint comes from closing the bad elements
of Theorem~\ref{thm:main} under brackets and repeated applications
of $\Delta$.

For $p\ge1$ and $n\ge0$, let $\kappa_{p,n}$ be the dimension in
bidegree $(p,n)$ of the free Lie algebra on the following formal
generators. There is one generator of bidegree $(q,b+\nu)$ for
each triple $(q,b,\nu)$ with $q>0$ even, $b>0$ odd and $\nu\ge0$.
Different triples give distinct generators even when their
bidegrees coincide.

\begin{mainthm}\label{thm:counts}
In any strong classification through $k$, the number $d^-_{p,n}$
of bad elements in $S_{p,n}$ satisfies
\begin{equation}\label{eq:minimum}
 \mathbf 1_{\{p\ {\rm even},\ n\ {\rm odd}\}}
              \le d^-_{p,n}\le\kappa_{p,n}
                         \qquad(1\le p\le k,\ n\ge0).
\end{equation}
The bounds also hold for a classification on all positive input
orders together. The basis in Theorem~\ref{thm:main} can be
chosen so that every choice of integers in these intervals,
independently in every bidegree, is realized on this same basis
by a partition that works at every cutoff. All $R_{p,n}$ remain
bad and all good elements remain bracket monomials.
\end{mainthm}

Since $\dim S_{4,5}=14$, the possible counts in this component
range from one to seven bad elements, or equivalently from seven
to thirteen good elements, on the same basis. If $S_{4,5}$ has
just one bad element, it cannot be a scalar multiple of a bracket
monomial. We prove this in Proposition~\ref{prop:tree} using the
quartic competition.

\subsection{What the evaluations determine}

What can the bracket values tell us when all bad values lie in
the good span and at least one is nonzero? In this case
$\{0\}\ne E(D_{\le k})\subseteq E(G_{\le k})$, and neither
\eqref{eq:suff} nor \eqref{eq:nec} decides controllability.
We ask whether the same data allow a controllable system and
whether they require every such system to be controllable.
To measure the directions supplied by successive orders, set
\[
 \mathcal F_0=\{0\},\qquad
 \mathcal F_j=E\Big(\bigoplus_{p=1}^{j}S_p\Big).
\]
The \emph{data through order $k$} are the linear maps
$E|_{S_{p,n}}$ for $1\le p\le k$ and all $n\ge0$. In comparing two
systems we identify their tangent spaces by one fixed linear
isomorphism. A \emph{realization} is a system \eqref{eq:system}
in the same dimension with the prescribed data. We assume that
the data admit at least one realization. Although the drift count
is unbounded, both comparison of data and computation of the span
require only finitely many evaluations.

\begin{mainthm}\label{thm:drift}
For two $d$-dimensional systems, agreement of their data through
order $k$ is equivalent to agreement for
\[
                      1\le p\le k,\qquad n\le p(d-1)+1 .
\]
For $d\ge2$, the evaluations with $n\le p(d-2)+1$ in each order
$p\le k$ already span $\mathcal F_k$. In dimension one only $E(X_1)$
is needed for the span. Both bounds for $d\ge2$ and the comparison
bound for $d=1$ are optimal at each input order, even if all lower
orders are known.
\end{mainthm}

Theorem~\ref{thm:compatibility} characterizes realizable tables
by closure of the kernel under brackets whose input orders stay
within the prescription, with the drift value fixed at zero.
Given the lower data and the linearized drift,
Theorem~\ref{thm:freevalues} counts the independent vectors at
the next order. Proposition~\ref{prop:read} recovers them with
one common list of scalar controls.

For a given analytic system and for the two realization questions,
Theorem~\ref{thm:alltests} gives distinct criteria in terms of
finite real polynomial tests. They may require arbitrarily high
orders. In particular, existence in \eqref{eq:someboxes} requires
a single integer sequence $(N_h)_{h\ge1}$ whose prefix of length
$H$ works for every $H$.

When the evaluations through order four span $\R^d$, we can bound
the degree of a polynomial realization for each attainable answer.
Here \emph{rational data} means that the prescribed values of all
bracket monomials are rational in the given tangent coordinates.

\begin{mainthm}\label{thm:extension}
Let $k\ge4$ and $\mathcal F_4=\R^d$. Put
\[
             N=6\max\{\lfloor k/6\rfloor+1,\,4d-2\}.
\]
For each of the two possible answers to \ST, if any realization of
the data through order $k$ has that answer, a real polynomial
realization of ordinary degree at most $N$ has it. The polynomial
realization can be chosen so that every analytic realization of
its data through order $N$ has the same answer.

If $\dim\mathcal F_3=d-1$, one can replace $N$ throughout by
$2\lfloor k/2\rfloor+2$. In this case, for rational data, a positive
answer can be witnessed by a polynomial system over $\Q$.
\end{mainthm}

In proving Theorem~\ref{thm:extension} we first treat the cases
where a lower-order obstruction or direct steering already decides
both realization questions. If one direction remains at order four,
we use Theorem~\ref{thm:tests} to eliminate the unspecified
coefficients from both criteria. With several new directions we
use the controls from the proof of Theorem~\ref{thm:main} to
compensate a polynomial perturbation. Theorem~\ref{thm:vector}
then reduces the two questions to tests involving finitely many
real coefficients. These tests still quantify over arbitrarily
short controls. The degree bound in Theorem~\ref{thm:extension}
concerns the witnesses. It gives no cutoff for deciding
controllability of a given analytic system.

For fourth-order data, two cases admit a finite decision procedure
for both realization questions. We use signed cubic integrals to
test compensation and quartic lower bounds to exclude
controllability in the presence of higher terms.

\begin{mainthm}\label{thm:finitefour}
Suppose $\dim\mathcal F_1\le3$ or $\mathcal F_4=\mathcal F_3$.
This includes every system of dimension $d\le4$. For realizable data
through input order four, finitely many arithmetic operations and
order comparisons on the table in Theorem~\ref{thm:drift} decide
whether some realization is \ST\ and whether every realization is
\ST. If $\mathcal F_4=\R^d$, all realizations have the same answer.
Every attainable answer has a polynomial realization of ordinary
degree at most five, over $\Q$ for rational data.
\end{mainthm}

For example, $\dot x=u,\ \dot y=0$ and $\dot x=u,\ \dot y=x^5$
have the same data through order four. The first system stays on
a line and fails \ST. In the second, repeated differentiation of
$x^5$ gives $E(L_5)=120\partial_y$. Every bracket containing at
least two drift letters vanishes, since the fields $a(x)\partial_y$
commute. The only nonzero values occur in input orders one and five,
both good in Theorem~\ref{thm:main}. By \eqref{eq:suff} the second
system is \ST. Thus the two realization questions in
Theorem~\ref{thm:finitefour} can have different answers even in
dimension two.

\head{Organization}
Section~\ref{sec:construction} constructs the rational basis of
Theorem~\ref{thm:main}. We prove \eqref{eq:suff} by lifting a
local inverse of the free endpoint map in Section~\ref{sec:steer}
and \eqref{eq:nec} by using flow coordinates in
Section~\ref{sec:necessary}. Section~\ref{sec:count} proves the
bounds in Theorem~\ref{thm:counts}. In Section~\ref{sec:compensate}
we attain them by reducing the remaining obstructions to integrals
of nonnegative monomials.

Section~\ref{sec:finite} uses the graded equations to prove
Theorem~\ref{thm:drift} and to characterize realizable tables.
Section~\ref{sec:graded} gives a cone criterion for controllability
of the graded system and recovers the independent vectors at the
next order. In Section~\ref{sec:fulltests} we use regular controls
to obtain the polynomial tests for analytic systems.

Sections~\ref{sec:tests} and~\ref{sec:vector} prove the scalar
and general cases of Theorem~\ref{thm:extension} by estimating
higher terms and constructing short controls with prescribed
endpoints. Section~\ref{sec:examples} treats the quartic competition
and a sixth-order obstruction to finite determination.
Section~\ref{sec:lowrank} proves Theorem~\ref{thm:finitefour}
by reducing the graded system to explicit polynomial equations.
Section~\ref{sec:end} describes the remaining open questions.

\head{Conventions and notation}
Unless another control space is specified, controllability refers
to Definition~\ref{def:stlc}. We write $\cc(0,T)$ for the space
of real smooth functions compactly supported in $(0,T)$.
We use Euclidean norms on finite-dimensional spaces unless
another norm is specified.

In $S_{p,n}$ the total length is $p+n$. We use $\ad_b c=[b,c]$
and $\Delta b=[b,X_0]$. In a product of differential operators
the rightmost acts first. Accordingly, the earliest time is on
the left in an iterated integral.

\section{A rational choice of the bad elements}\label{sec:construction}

We construct the bad elements $R_{p,n}$ from logarithms of iterated
integral series. The reference input serves two purposes. We use
its primitive to prove that $\chi_{p,n}(R_{p,n})\ne0$ and its dense
set of jumps to obtain the regularity needed for steering.

\subsection{Finite word algebras and time operations}

We work first in the truncated free associative algebra $\Afr_L$ of
words in $X_0,X_1$ of length at most $L$, with all longer words set to
zero. Its unit is the empty word. Write $\Lfr_L$ for the image of
$\Lfr$ in $\Afr_L$ and $\nfr_L$ for the ideal of $\Lfr_L$ spanned by
brackets containing at least one $X_1$. Exponential and logarithm are
mutually inverse polynomial maps between the ideal of elements in $\Afr_L$
with zero constant term and its translate by the unit.

For $v\in L^1(0,1)$, define the truncated signature $S_v(t)$ by
\begin{equation}\label{eq:signature}
   \dot S_v=S_v(X_0+v X_1),\qquad S_v(0)=1,\qquad S(v)=S_v(1).
\end{equation}
The coefficient of a word $i_1\cdots i_l$ in $S_v(t)$ is the integral
of $\prod_{j=1}^l v_{i_j}(t_j)$ over $0<t_1<\cdots<t_l<t$, where
$v_0=1$ and $v_1=v$. This convention agrees with the free equation in
\cite[Section~5.3.2]{BMq}. All identities below commute with
truncation to any smaller $L$.

We record the algebraic facts about the logarithm that will be used.
If $S=\exp Z$, differentiation of the finite exponential gives
\begin{equation}\label{eq:dexp}
 S^{-1}\dot S=\int_0^1 e^{-s\ad_Z}\dot Z\dd s,\qquad
 \dot S S^{-1}=\int_0^1 e^{s\ad_Z}\dot Z\dd s .
\end{equation}
Since $Z$ has zero constant term, $\ad_Z$ raises length and is
nilpotent. Both operators on $\dot Z$ in \eqref{eq:dexp} are thus
polynomials in $\ad_Z$ with constant term $I$ and have polynomial
inverses. For $Z=\log S_v$ the first identity expresses $\dot Z$
as $X_0+vX_1$ plus iterated brackets of $Z$ with $X_0+vX_1$.
At each length these brackets involve only shorter components of
$Z$. Induction on length, with drift term $tX_0$, gives
\begin{equation}\label{eq:slice}
                      \log S(v)\in X_0+\nfr_L .
\end{equation}
For $A,B\in\Lfr_L$ we apply the first identity of \eqref{eq:dexp} to
$S(t)=e^Ae^{tB}$ and integrate from $0$ to $1$. This gives
\begin{equation*}\tag{2.3a}\label{eq:shorter}
  \big(\log(e^A e^B)\big)_j=A_j+B_j+
      Q_j(A_1,\ldots,A_{j-1},B_1,\ldots,B_{j-1}),
\end{equation*}
where subscripts denote length components. Each term of $Q_j$ is a
scalar multiple of an iterated bracket of at least two components.
In particular $\log(e^A e^B)\in\Lfr_L$.

For $a>0$, let $\delta_a$ multiply words of length $j$ by $a^j$.
The control $v(t/a)$ on $(0,a)$ has endpoint $\delta_a S(v)$.
Concatenation gives multiplication in chronological order.
Negating $v$ acts by the automorphism $\iota$ with
$\iota X_1=-X_1$ and $\iota X_0=X_0$.

Replacing $v(t)$ by $v(1-t)$ reverses each word, as one sees by
reversing the integration simplex. Word reversal $\rev$ is an
anti-automorphism. It preserves powers and so commutes with the
logarithm. Since $\rev[a,b]=-[\rev a,\rev b]$, its action on the
homogeneous Lie component of length $j$ is $(-1)^{j-1}$.

\subsection{The control and its recursion}

We choose a control with a jump at every interior dyadic rational
and a signature computable by recursion. For
$t=\sum_{j\ge1}\epsilon_j2^{-j}$ with $\epsilon_j\in\{0,1\}$, put
\begin{equation}\label{eq:digits}
             v_*(t)=\sum_{j\ge1}\epsilon_j3^{-j},\qquad Q=S(v_*).
\end{equation}
At interior dyadic points either expansion gives the same integrals.
The function $v_*$ is increasing, positive almost everywhere and
bounded by $1/2$. At a point of least denominator $2^j$ in $(0,1)$
its jump is $3^{-j}-\sum_{r>j}3^{-r}=3^{-j}/2$.

On the two halves of the interval,
$v_*((i+t)/2)=(i+v_*(t))/3$ for $i=0,1$ almost everywhere.
Concatenating the two rescaled controls gives
\begin{equation}\label{eq:rationals}
 Q=A_0(Q)A_1(Q),\qquad
 A_i X_0=\tfrac12 X_0+\tfrac i6 X_1,\qquad A_i X_1=\tfrac16 X_1 ,
\end{equation}
where $A_i$ is the algebra homomorphism with the indicated values.
By \eqref{eq:signature}, both the constant term and the $X_0$
coefficient of $Q$ are one. With these normalizations,
\eqref{eq:rationals} determines all other coefficients over $\Q$.

Indeed, at each length $j$ we solve in increasing input degree $p$.
Proper cuts of a word involve only shorter lengths. Substituting
an $X_1$ for an $X_0$ raises the input degree, so the only term of
the same length and input degree comes from the word itself. Its
multiplier is $2(1/2)^{j-p}(1/6)^p=2^{1-j}3^{-p}<1$ for every
remaining word.

\begin{construction}\label{con:rec}
Starting with \eqref{eq:rationals}, define
\begin{align}
 P_1&=\delta_{1/2}\big(Q\,\iota\rev(Q)\big),\nonumber\\
 P_j&=\delta_{1/2}\big(P_{j-1}J_j(P_{j-1})\big),\qquad
 J_j=\begin{cases}\rev,&j\ \mathrm{even},\\
                       \iota,&j\ \mathrm{odd},
       \end{cases}\qquad j\ge2 .                                \label{eq:P}
\end{align}
For $p>0$ even and $n$ odd, let
\begin{equation}\label{eq:bad}
           R_{p,n}=\big(\log P_{p+n-1}\big)_{p,n},
\end{equation}
where the subscript denotes projection to $S_{p,n}$.
Only the truncation through length $p+n$ is needed.
\end{construction}

Let $v_j$ be the control of duration one producing $P_j$ in
\eqref{eq:P}, and write $x_j(t)=\int_0^t v_j(s)\dd s$. The first
half of $v_1$ is a compressed copy of $v_*$ and the second is its
negated time reversal. Thus $x_1$ vanishes at both ends, is
symmetric about $1/2$ and is strictly increasing on $[0,1/2]$.
Each subsequent step preserves zero mean, so every $x_j$ vanishes
at both ends.

\subsection{The coefficient of the word \texorpdfstring{$1^p0^n$}{with all inputs first}}

To verify that the elements \eqref{eq:bad} complement the prescribed
good hyperplanes, we first express $\chi_{p,n}(\log S(v))$ for any
zero-mean input $v$ in terms of the Bernoulli polynomials defined by
\[
                  \frac{ze^{tz}}{e^z-1}
               =\sum_{h\ge0} B_h(t)\frac{z^h}{h!}.
\]

\begin{lemma}\label{lem:bernoulli}
Let $p,n\ge1$ and $L\ge p+n$. If $x(t)=\int_0^t v(s)\dd s$
and $x(1)=0$, then in $\Afr_L$
\begin{equation}\label{eq:bern}
 [1^p0^n]\log S(v)
      =\frac{1}{p!(n-1)!}\int_0^1 x(t)^p B_{n-1}(1-t)\dd t .
\end{equation}
In particular $\chi_{p,n}(R_{p,n})\ne0$ for every $p>0$ even and
$n$ odd.
\end{lemma}

\begin{proof}
We first evaluate the logarithm coefficient and then track the
resulting integral through the recursion \eqref{eq:P}.

\head{Step 1. Cutting the word}
For $1\le a\le n$, integration at the first drift letter gives
\[
 [1^p0^a]S(v)=
       \frac{1}{p!(a-1)!}\int_0^1 x(t)^p(1-t)^{a-1}\dd t .
\]
For $1\le a\le p$ we have $[1^a]S(v)=x(1)^a/a!=0$. Thus in each
nonzero contribution to $[1^p0^n](S(v)-1)^{r+1}$ the first
factor contains all $p$ inputs and at least one drift. The other
$r$ factors are nonempty drift words. Each contributes $e^z-1$,
where $z$ counts drift letters. Summing with the logarithm
coefficients gives the multiplier
\[
 \sum_{r\ge0}\frac{(-1)^r}{r+1}(e^z-1)^r=\frac{z}{e^z-1}.
\]
Multiplying by $z e^{(1-t)z}$ from the first factor and extracting the
coefficient of $z^n$ yields \eqref{eq:bern}.

\head{Step 2. The two half intervals}
Now let $p>0$ and $h=n-1$ both be even. Reversal of a zero-mean
control changes its primitive from $x(t)$ to $-x(1-t)$. Since
$x_1$ is symmetric about $1/2$, so is every $x_j^p$ by induction.
For $j\ge2$, $x_j^p$ consists of two copies of $2^{-p}x_{j-1}^p$,
each compressed to a half interval. The generating function gives
\[
 B_h(1-t)=B_h(t),\qquad
 B_h(t/2)+B_h((1+t)/2)=2^{1-h}B_h(t).
\]
Thus for $j\ge2$ the integral in \eqref{eq:bern} is multiplied by
$2^{-p}\cdot\frac12\cdot 2^{1-h}=2^{-p-h}$ at each step of
\eqref{eq:P}.

\head{Step 3. Strict sign in the first step}
For $h=0$ the integral is positive since $B_0=1$. For even $h\ge2$
we prove strict monotonicity of $B_h$ on $[0,1/2]$. We use
$B_j'=jB_{j-1}$ and $\int_0^1 B_j(t)\dd t=0$ for $j\ge1$.
By reflection, $B_{2m}$ has integral zero on $[0,1/2]$ for
$m\ge1$. For odd $j>1$, the identities $B_j(1-t)=-B_j(t)$ and
$B_j(1)=B_j(0)$ give $B_j(0)=B_j(1/2)=0$.

First, $B_2'=2B_1=2t-1<0$ on $(0,1/2)$. Suppose $B_{2m}$ is
strictly monotone on $[0,1/2]$. Its zero integral implies that it
changes sign exactly once in the interior. Hence $B_{2m+1}$ has
just one interior extremum. It vanishes at both endpoints, so
it has a strict constant sign inside. Now
$B_{2m+2}'=(2m+2)B_{2m+1}$ gives the next monotonicity assertion.

Let $t_0$ be the unique zero of $B_h$ in $(0,1/2)$. Since $x_1$
is nonnegative and strictly increasing there, the two factors in
\[
             (x_1(t)^p-x_1(t_0)^p)B_h(t)
\]
change sign only at $t_0$. Their product therefore has a strict
constant sign on this half interval except at $t_0$.
Subtracting $x_1(t_0)^p$ does not change
the integral against $B_h$. By symmetry and Step~2 the integral
stays nonzero up to $j=p+n-1$, proving
$\chi_{p,n}(R_{p,n})\ne0$.
\end{proof}

\subsection{Good monomials and the logarithms of the free endpoints}

We can now select the good elements of \eqref{eq:hyperplane} directly
among bracket monomials. Call a subtree of a bracket tree \emph{mixed}
if it contains both letters $X_0$ and $X_1$, and denote by $C_{p,n}$
the span of those bracket trees in $S_{p,n}$ in which some node has
two mixed children. Recall $V_{p,n}$ from \eqref{eq:comb}.

\begin{lemma}\label{lem:trees}
For $p,n\ge1$ one has
\[
        C_{p,n}=\ker(\chi_{p,n}|_{S_{p,n}}),\qquad
        \chi_{p,n}(V_{p,n})=1 .
\]
\end{lemma}
\begin{proof}
In every word obtained by expanding a bracket tree, disjoint
subtrees occupy disjoint intervals of letters. The word $1^p0^n$
has only one change of letter, so it cannot contain two disjoint
mixed intervals. Hence $\chi_{p,n}$ vanishes on $C_{p,n}$.

Consider a nonzero tree with no pair of mixed children. A pure
subtree of length greater than one would be zero. Thus, up to sign,
the tree starts with $[X_1,X_0]$ and is built by bracketing with
one letter at a time. For a mixed subtree $b$, Jacobi gives
\[
   \Delta[X_1,b]-[X_1,\Delta b]=[[X_1,X_0],b].
\]
The right side has two mixed children, and further bracketing
preserves this feature. We may therefore interchange $\ad_{X_1}$
and $\Delta$ in the tree modulo $C_{p,n}$. The quotient
$S_{p,n}/C_{p,n}$ is spanned by
$V_{p,n}=\Delta^{n-1}\ad_{X_1}^{p-1}[X_1,X_0]$.
In its expansion $1^p0^n$ comes uniquely from left multiplication
by $X_1$ at each $\ad_{X_1}$ step and right multiplication by
$X_0$ at each $\Delta$ step. Its coefficient is one, proving both
assertions.
\end{proof}

For each even $p>0$ and odd $n$, we choose as good elements a
maximal independent list of the trees spanning $C_{p,n}$ in
Lemma~\ref{lem:trees}. We adjoin $R_{p,n}$ as the single bad
element. In each other bidegree with $p>0$ we choose a maximal
independent list of bracket monomials and declare them all good.
We may take each list in lexicographic order of fully parenthesized
expressions after fixing an order on the alphabet. Together with
$X_0$ these elements form a rational bihomogeneous basis by
Lemmas~\ref{lem:bernoulli} and~\ref{lem:trees}.

Let $\hfr$ be the bihomogeneous Lie subalgebra generated by $X_0$
and all the $R_{p,n}$. To prescribe endpoints in
Section~\ref{sec:steer}, we need $\log S(v_j)=\log P_j$ to lie
in $\hfr$ through length $j$. This is where the index $p+n-1$
in \eqref{eq:bad} enters the induction.

\begin{lemma}\label{lem:center}
For every $j\ge1$, all components of $\log P_j$ of length at most $j$
belong to $\hfr$.
\end{lemma}
\begin{proof}
The length-one component of $\log P_1$ is $X_0\in\hfr$.
Assume the assertion through step $j-1$. Each $J_j$ acts by a
sign on each Lie bidegree. By \eqref{eq:shorter} and the induction
hypothesis, all nonlinear terms through length $j$ are brackets of
components in $\hfr$. The linear terms of length less than $j$ also
belong to $\hfr$. The linear part at length $j$ is
\[
       2^{-j}(I+J_j)(\log P_{j-1})_{\text{length }j}.
\]
For even $j$, $J_j=\rev$ acts on length $j$ by $(-1)^{j-1}=-1$,
so the sum vanishes. For odd $j$, $J_j=\iota$ acts by $(-1)^p$
in input degree $p$. Thus $I+J_j$ vanishes for odd $p$ and
doubles the components with even $p$. The pure drift component
is zero in length $j>1$. For even $p>0$ the remaining component,
including the factor $2^{-j}$, is $2^{1-j}R_{p,j-p}\in\hfr$
by \eqref{eq:bad}.
\end{proof}

\section{Steering the true endpoint}\label{sec:steer}

The logarithms in Lemma~\ref{lem:center} will serve as centers of
open sets in the affine space \eqref{eq:slice}. We first show that
each such center can be realized exactly by a smooth control, with a
continuous choice of control for nearby logarithms.

\subsection{Regularity at a fixed time}

For a fixed $L$, call $v$ regular if the differential of
$v\mapsto\log S(v)$ on variations in $\cc(0,1)$ maps onto $\nfr_L$.
Only the variations need to be smooth in this definition.

\begin{lemma}\label{lem:regular}
The controls $v_*$ and $v_j$, $j\ge1$, are regular for every $L$.
Near $\log P_j$ in $X_0+\nfr_L$, the map $v\mapsto\log S(v)$
admits a smooth right inverse with values in a finite-dimensional
subspace of $\cc(0,1)$. On a smaller neighborhood its values are
bounded in every fixed $W^{m,\infty}$ norm.
\end{lemma}
\begin{proof}
By varying \eqref{eq:signature}, we obtain
\begin{equation}\label{eq:variations}
 DS(v)[w]S(v)^{-1}
       =\int_0^1\Ad_{S_v(t)}X_1\,w(t)\dd t,\qquad
                      \Ad_g b=g b g^{-1}.
\end{equation}
Indeed, differentiating $(DS_v(t)[w])S_v(t)^{-1}$ in time cancels
the two terms containing $X_0+vX_1$. By \eqref{eq:dexp} the
differential of $v\mapsto\log S(v)$ is \eqref{eq:variations}
followed by an invertible linear operator on $\nfr_L$.

Suppose $\ell\in\nfr_L^*$ vanishes on the image of
\eqref{eq:variations} at $v_*$. Testing the continuous column
against smooth compactly supported $w$ gives
$\ell\Ad_{S_{v_*}(t)}X_1=0$ for every $t$. Whenever a fixed
$b\in\nfr_L$ satisfies $\ell\Ad_{S_{v_*}(t)}b=0$ for all $t$,
differentiation almost everywhere gives
\[
 a(t)+v_*(t)c(t)=0,\qquad
 \begin{pmatrix}a(t)\\ c(t)\end{pmatrix}
   =\begin{pmatrix}
     \ell\Ad_{S_{v_*}(t)}[X_0,b]\\
     \ell\Ad_{S_{v_*}(t)}[X_1,b]
    \end{pmatrix}.
\]
At each interior dyadic point we take limits from both sides
through the full-measure set where this equality holds.
Subtracting the two equations gives $c=0$ there, since the jump
is nonzero. Then $a=0$ there as well. By continuity and density,
$a=c=0$ everywhere.

Iterating from $b=X_1$ and evaluating at $t=0$, we see that
$\ell$ vanishes on all successive adjoints of $X_1$ by the two
generators. Their span is invariant under $\ad_{X_0}$ and
$\ad_{X_1}$, hence under the whole Lie algebra by Jacobi. It is
therefore the ideal $\nfr_L$ generated by $X_1$, so $\ell=0$.

Varying only the first half of the control in each step of
\eqref{eq:P} preserves surjectivity. Compression acts by the invertible
map $\delta_{1/2}$ on $\nfr_L$, and right multiplication by a fixed
second endpoint leaves the right-translated variation unchanged.

To pass to smooth controls, we fix $\dim\nfr_L$ variations in
$\cc(0,1)$ whose images at $v_j$ form a basis. We use these as
parameter directions and approximate the base control $v_j$ in
$L^1$ by $v_{j,l}\in\cc(0,1)$. The maps from parameters to
logarithms converge in $C^1$ on compact parameter sets. Indeed,
they are polynomials in the parameters with coefficients given by
iterated integrals continuous in $L^1$.

We translate the target by $-\log P_j$ and normalize by the
inverse differential at $v_j$. Write $g_l$ for the resulting map
with base control $v_{j,l}$. On a sufficiently small closed ball
$|s|\le r$, for all large $l$,
\[
        \sup_{|s|\le r}\|Dg_l(s)-I\|<1/2,\qquad |g_l(0)|<r/4 .
\]
For $|q|<r/4$, the map $s\mapsto s-g_l(s)+q$ is a contraction of
this ball into itself. Fixing one such $l$ gives an inverse near
the original target $\log P_j$. It is smooth by the inverse function
theorem. The base control and variations now span a fixed
finite-dimensional subspace of $\cc(0,1)$. Bounded parameters give
the asserted bounds in each fixed norm.
\end{proof}

\subsection{A scaling that separates input orders}

The kernel of $E$ is a Lie subalgebra, since two fields that
vanish at zero have a bracket vanishing there. It need not be an
ideal. In proving \eqref{eq:suff} we choose $P_L$ as the left
factor in \eqref{eq:prescribe} and apply Lemma~\ref{lem:center}
to $\log P_L$.

\begin{proof}[Proof of \eqref{eq:suff}]
We select finitely many good directions and scale the free endpoint
so that only input orders at most $k$ enter the leading calculation.
We then estimate the error for the true trajectory.

\head{Step 1. Choice of the finite system}
We choose good basis elements $b_i\in S_{p_i,n_i}$,
$1\le i\le d$, with $p_i\le k$ such that the vectors $E(b_i)$
form a basis of $\R^d$. Under the hypotheses on the union, we
choose the $b_i$ first and then set $k=\max_i p_i$.
For given $m,T,\rho$, let
\[
  N=\max_i n_i,\qquad a\in\N,\quad a>\max\{N,m+1\},\qquad
  L=ak+N,\qquad \omega(p,n)=ap+n .
\]
In $\Afr_L$, write $Z=\log P_L$. For $\theta\in\R^d$ with $|\theta|\le1$
and $0<\tau\le1$, we prescribe the time-one free endpoint
\begin{equation}\label{eq:prescribe}
       \exp Z\ \exp\Big(\eta\sum_{i=1}^d
                  \tau^{L-\omega(p_i,n_i)}\theta_i b_i\Big).
\end{equation}
Every exponent $L-\omega(p_i,n_i)$ is nonnegative. By
\eqref{eq:shorter} the logarithm of \eqref{eq:prescribe} belongs
to $X_0+\nfr_L$, since every $b_i$ contains an input. It converges
to $Z$ uniformly in $(\tau,\theta)$ as $\eta\to0$. For a fixed
sufficiently small $\eta>0$, Lemma~\ref{lem:regular} therefore gives
controls $v_{\tau,\theta}\in\cc(0,1)$ depending continuously on
$(\tau,\theta)$ and uniformly bounded in $\|\cdot\|_m$.

\head{Step 2. The short control}
For $0<\tau<\min\{1,T\}$, we keep $u=0$ on $[0,T-\tau]$ and set
\[
       u(T-\tau+t)=\tau^{a-1}v_{\tau,\theta}(t/\tau),
                         \qquad 0<t<\tau .
\]
Then $u\in\cc(0,T)$ and $\|u\|_m=O(\tau^{a-1-m})\to0$ since
$a>m+1$. A change of variables multiplies each word of bidegree
$(p,n)$ on this interval by $\tau^{ap+n}$. This scaling respects
products.

Since $a(k+1)>L$, weight $\omega\le L$ implies $p\le k$.
By Lemma~\ref{lem:center}, each bihomogeneous component of $Z$ in
this range is a Lie polynomial in $X_0$ and bad elements of input
order at most $k$. Indeed, the generators are bihomogeneous and
input orders add under brackets. Thus every such component
evaluates to zero by the hypotheses of \eqref{eq:suff},
$f_0(0)=0$ and closure of $\ker E$ under brackets.

\head{Step 3. The endpoint in state space}
Let $\mathcal D_i h=Dh\,f_i$. We evaluate a word $i_1\cdots i_j$
by $(\mathcal D_{i_1}\cdots\mathcal D_{i_j}\id)(0)$. On Lie
elements this agrees with $E$ by the commutator rule for derivations.

In the scaled product \eqref{eq:prescribe}, we expand the first
exponential in products of bihomogeneous components of $Z$. Through
power $\tau^L$, each nonconstant term from this exponential evaluates
to zero, since its leftmost Lie factor acts at the origin in a zero
direction. In the second exponential the linear term acquires exactly
the factor $\tau^L$. Higher powers are $O(\tau^{2L})$. Every mixed
term also has at least one positive power of $\tau$ from the first
exponential, so it is $O(\tau^{L+1})$ in either order.
We obtain, uniformly for $|\theta|\le1$,
\begin{equation}\label{eq:ball}
 z(T;u)=\eta\tau^L\sum_i\theta_i E(b_i)+O(\tau^{L+1}).
\end{equation}

For the trajectory of \eqref{eq:system}, we justify \eqref{eq:ball}
by iterating the integral chain rule on $[T-\tau,T]$ through word
length $L$. The remainder is a finite sum of integrals of length
$L+1$ with the first evaluation taken along the trajectory. Since
$\int_{T-\tau}^T(1+|u|)\dd t=O(\tau)$, the trajectories stay in
a common compact neighborhood for small $\tau$. All derivatives
in these integrals are uniformly bounded there, giving a remainder
$O(\tau^{L+1})$. In the finite sum, terms discarded by weight have
at least the same order.

In the basis $E(b_i)$, dividing \eqref{eq:ball} by $\eta\tau^L$
gives a continuous map $\theta\mapsto\theta+r_\tau(\theta)$ on
the closed unit ball. We fix $\tau$ so small that
$\sup_{|\theta|\le1}|r_\tau(\theta)|<1/2$ and $\|u\|_m\le\rho$
for every parameter. For $|q|<1/2$, Brouwer's theorem applied to
$\theta\mapsto q-r_\tau(\theta)$ gives a preimage of $q$.
This proves Definition~\ref{def:stlc}.
\end{proof}

\section{A one-sided estimate and strong necessity}\label{sec:necessary}

For \eqref{eq:suff} we used a Lie subalgebra of elements whose
values vanish. To prove \eqref{eq:nec} it suffices to estimate
$L_p$ from \eqref{eq:comb} for even $p\ge2$. We introduce flow
coordinates in which lower orders cannot contribute to a missing
direction. These coordinates will also let us compare analytic
realizations.

\subsection{Coordinates from the filtration by input order}\label{subsec:chart}

Fix $k\ge1$. If $f_1(0)=0$, both fields vanish at the origin.
Then all bracket values vanish there, every trajectory from the
origin is constant and \ST\ fails. For the coordinate construction
we assume $f_1(0)\ne0$.

For each $1\le j\le k$ we choose $b_i\in S_j$ whose values
extend a basis of $\mathcal F_{j-1}$ to one of $\mathcal F_j$.
Each such column has weight $w_i=j$. We include $X_1$ and put it
last among the columns. If $\mathcal F_k\ne\R^d$, we complete
the frame with constant fields of weight $k+1$, placed first.
Let $C_i$ be the resulting fields, with $C_i=f_{b_i}$ for the
chosen Lie elements. Write $C$ for the matrix with columns $C_i(0)$.

For the local flow $\phi_i^s$ of $C_i$, set
\begin{equation}\label{eq:chart}
 \Phi(y)=\phi_d^{y_d}\circ\cdots\circ\phi_1^{y_1}(0),\qquad
 \wt(y^\alpha)=w\cdot\alpha .
\end{equation}
Since $D\Phi(0)=C$ is invertible, $\Phi$ defines local coordinates in
which \eqref{eq:system} becomes
\begin{equation}\label{eq:chartdyn}
                \dot y=F(y)+u e,\qquad e=e_d ,
\end{equation}
because the last flow is that of $f_1$. We also write $x$ for
$y_d$. The following weight estimates determine how much of $F$
we can recover from the chosen frame and the evaluations.

\begin{lemma}\label{lem:normal}
Every monomial of $F_i$ has weight at least $w_i$. The polynomial
$F^{[k]}$ obtained by retaining the terms of weight at most $k$
in all rows is determined by the data through order $k$ and the
choice of columns. Conversely, replacing the terms of weight greater
than $k$ by arbitrary convergent power series of those weights
preserves all the data through order $k$ in the frame $C$.
\end{lemma}
\begin{proof}
We use the pullback of a field $W$ by a flow $\phi_i^s$,
\[
  (\phi_i^s)^*W(q)=D\phi_i^s(q)^{-1}W(\phi_i^s(q)).
\]
Its derivative at $s=0$ is $[C_i,W]$. The flow property gives
$\ad_{C_i}^l W$ for its $l$th derivative at zero. Pulling
$D\Phi(y)F(y)=f_0(\Phi(y))$ back by the full composition in
\eqref{eq:chart} yields the identity $U(y)F(y)=G(y)$ with
\begin{align}
 G(y)&=C^{-1}\big(e^{y_1\ad_{C_1}}\cdots
                        e^{y_d\ad_{C_d}}f_0\big)(0), \nonumber\\
 U_i(y)&=C^{-1}\big(e^{y_1\ad_{C_1}}\cdots
                       e^{y_{i-1}\ad_{C_{i-1}}}C_i\big)(0).
                                                        \label{eq:pull}
\end{align}
Here $U_i$ is column $i$ of $U$, and the exponentials denote
Taylor series at $y=0$. For $\partial_{y_i}\Phi$ the later flows
cancel under pullback and the $i$th flow preserves $C_i$.

For $w\cdot\alpha\le k$, the coefficient of $y^\alpha$ in $G$
is a Lie evaluation in the frame $C$, divided by $\alpha!$.
Its input order is $w\cdot\alpha$. In $U_i$ the coefficient
vanishes unless $\alpha_j=0$ for all $j\ge i$. With this restriction
the same rule applies with input order $w\cdot\alpha+w_i$ when
this is at most $k$. No constant complement field occurs in either
range. By the choice of frame,
\begin{equation}\label{eq:weight}
 [y^\alpha]G_l=0\quad\text{if }w\cdot\alpha<w_l,\qquad
 [y^\alpha]U_{li}=0\quad\text{if }w\cdot\alpha+w_i<w_l .
\end{equation}
Since $U(0)=I$, we solve $F=G-(U-I)F$ in increasing ordinary
degree. In row $l$, each term of $(U-I)_{li}F_i$ uses an earlier
degree of $F_i$ and hence has weight at least
$(w_l-w_i)+w_i=w_l$ by \eqref{eq:weight} and induction.
A product of weight at most $k$ requires $U_i$ only through weight
$k-w_i$. This proves both the weight bound and the dependence on
the data.

For the converse, the drift derivation $D(\,\cdot\,)F$ does not
lower weight, and the input derivation $\partial_x$ lowers weight
by at most one. Applying a term $H_i\partial_{y_i}$ with
$\wt(H_i)>k$ to any polynomial gives only terms of weight greater
than $k$, since a nonzero differentiated monomial has nonnegative
weight. In a word with at most $k$ inputs there are then too few
input derivatives left to give a constant term. Applying this to
the coordinate functions proves equality of every word evaluation
at zero in that range, and hence of the Lie evaluations. The argument
uses only finitely many coefficients for each word.
\end{proof}

With the same Lie elements and complementary directions, each
realization thus has the same truncated drift $F^{[k]}$ in its
own chart. Transporting this polynomial system by the linear map
$C$ gives a realization of ordinary degree at most $k$ in the
original tangent space,
\[
                 \LMsymboltext{006603030030}{\widetilde f_0}(z)=C F^{[k]}(C^{-1} z),\qquad
                 \LMsymboltext{006603030031}{\widetilde f_1}(z)=C e .
\]

For example, consider the system
\[
   \dot x=u,\qquad \dot y=x,\qquad \dot z=x^3+y^3,\qquad
                     \dot w=x^2y^2+xz+yz .
\]
The coordinates $(x,y,z,w)$ have weights $(1,1,3,4)$. Indeed,
the drift preserves weight and the input derivation lowers it by
one, while
\[
 [f_1,f_0]=\partial_y+3x^2\partial_z+(2xy^2+z)\partial_w,\qquad
 \tfrac16\ad_{f_1}^3 f_0=\partial_z,\qquad
 [\partial_z,[f_1,f_0]]=\partial_w .
\]
With columns $\partial_w,\partial_z,[f_1,f_0],f_1$ in this order,
the chart \eqref{eq:chart} sends $(a,b,c,d')$ to
$(x,y,z,w)=(d',c,b,a+bc)$. In the first flow coordinate
$a=w-yz$, the term $xz$ cancels in
$\dot w-z\dot y-y\dot z$, leaving $x^2y^2+yz-yx^3-y^4$.
This illustrates the role of $U$ in \eqref{eq:pull}.

\subsection{The first drift at an even order}

Write $X(t)=\int_0^t u(s)\dd s$. We need an asymptotic expansion whose
remainder is small relative to $\int_0^T |X|^p\dd t$, even when this
integral is much smaller than $\|u\|_\infty^p$.

\begin{proposition}\label{prop:first}
Let $p\ge2$ and let $\lambda$ be a row vanishing on $\mathcal F_{p-1}$.
There is an analytic function $\varphi$ near zero with
$\varphi(0)=0$, $D\varphi(0)=\lambda$, such that for small $T$ and
small $\|u\|_\infty$,
\begin{equation}\label{eq:relative}
 \varphi(z(T;u))=
    \frac{\lambda E(L_p)}{p!}\int_0^T X(t)^p\dd t
       +O\left((T+\|X\|_\infty)\int_0^T|X(t)|^p\dd t\right).
\end{equation}
The constant is independent of the control and of $T$ in this range.
\end{proposition}

\begin{proof}
If $f_1(0)=0$, both $z(T;u)$ and $E(L_p)$ vanish, so we can take
$\varphi(z)=\lambda z$. Otherwise we use \eqref{eq:chart} with
$k=p-1$ and set $\varphi(z)=\lambda C\Phi^{-1}(z)$. Since
$\lambda$ annihilates $\mathcal F_{p-1}$, only coordinates of
weight $p$ occur. Write
\[
 y(t)=e X(t)+q(t),\qquad q'=F(eX+q),\quad q(0)=0,\qquad
 R(t)=\max\big\{|X(t)|,\max_i |q_i(t)|^{1/w_i}\big\}.
\]
For small $T$ and small $\|X\|_\infty$, local Lipschitz continuity
of $F$ and Gronwall's inequality give
$\|q\|_\infty\le C_2 T\|X\|_\infty$. Thus the trajectory stays in a
fixed coordinate neighborhood. By Lemma~\ref{lem:normal},
$|q_i'|\le C_0 R^{w_i}$. Put $J=\int_0^T |X|^p\dd t$ and take all
norms on $(0,T)$. Integration with $q_i(0)=0$ gives
\[
 \|q_i\|_{L^{p/w_i}}\le C_0 T\,\|R\|_{L^p}^{w_i},\qquad
 \int_0^T R^p\le J+\sum_i(C_0T)^{p/w_i}\int_0^T R^p .
\]
For sufficiently small $T$ the sum of the coefficients is at most
$1/2$, so $\int_0^T R^p\le2J$.

In a row of weight $p$, the derivative $\partial_{y_j}F_i$ has
weight at least $p-w_j$. The mean value formula on the segment
from $eX$ to $eX+q$ therefore gives
\[
   |F_i(eX+q)-F_i(eX)|\le C_1\sum_j |q_j|R^{p-w_j}.
\]
For $w_j<p$, H\"older's inequality with conjugate exponents
$p/w_j$ and $p/(p-w_j)$ gives
\[
 \int_0^T |q_j|R^{p-w_j}\dd t
 \le \|q_j\|_{L^{p/w_j}}\|R\|_{L^p}^{p-w_j}
 \le C_0 T\|R\|_{L^p}^p=O(TJ).
\]
For $w_j=p$ the same bound follows directly from the $L^1$
estimate on $q_j$.

On the input axis the Taylor expansion of $F_i(eX)$ starts in
degree at least $p$. By invariance of Lie brackets under changes
of coordinates,
$\partial_x^p F(0)=(\ad_e^p F)(0)=C^{-1}E(L_p)$.
Higher powers integrate to $O(\|X\|_\infty J)$. Since
$\lambda Ce=0$, integration of $\lambda C F(y(t))$ proves
\eqref{eq:relative}.
\end{proof}

For even $p$ the leading term of \eqref{eq:relative} has a fixed
sign. We use this sign to prove $E(L_p)\in\mathcal F_{p-1}$ under
\ST, then apply the linearized drift to obtain the inclusion for
all $V_{p,n}$.

\begin{proof}[Proof of \eqref{eq:nec} and completion of Theorem~\ref{thm:main}]
Assume that \eqref{eq:system} is \ST. Fix an even integer $p\ge2$ and
a row $\lambda$ annihilating $\mathcal F_{p-1}$, and put
$c=\lambda E(L_p)/p!$. If $c\ne0$, let $C_*$ be a uniform constant
for the remainder in \eqref{eq:relative}, and fix $T,\rho>0$ small
enough that Proposition~\ref{prop:first} applies and
$C_*(T+T\rho)<|c|/2$. For every control with $\|u\|_\infty\le\rho$, we
have $\|X\|_\infty\le T\rho$, so setting $J=\int_0^T |X(t)|^p\dd t$
yields
\[
   |\varphi(z(T;u))-cJ|\le |c|J/2 .
\]
Thus $c\varphi(z(T;u))\ge c^2J/2\ge0$ throughout this reachable
set, including when $J=0$. Since $\varphi(0)=0$ and
$D\varphi(0)=\lambda\ne0$, every neighborhood of zero contains
points of both signs of $\varphi$. This contradicts
Definition~\ref{def:stlc} for $m=0$ at the chosen $T,\rho$.
It follows for every row annihilating $\mathcal F_{p-1}$ that
$\lambda E(L_p)=0$. Thus
\begin{equation*}\tag{4.5a}\label{eq:even}
        \ST\quad\Longrightarrow\quad E(L_p)\in\mathcal F_{p-1}
                             \qquad(p\ge2\ \text{even}).
\end{equation*}
This inclusion also follows from \cite[p.~4, Theorem~1.10, (1.18)]{BMo}
with index $p/2$. Indeed, $\|X\|_\infty\le T\|u\|_\infty$, so the
case $m=0$ of Definition~\ref{def:stlc} suffices for the
$W^{-1,\infty}$ hypothesis there.

Since $f_0(0)=0$, we have $E(\Delta b)=Df_0(0)E(b)$.
The operator $\Delta$ preserves input order, so each
$\mathcal F_j$ is invariant under $Df_0(0)$. Consequently
$E(V_{p,n})\in\mathcal F_{p-1}$ for every $n\ge1$. By
Lemma~\ref{lem:trees},
\[
        R_{p,n}-\chi_{p,n}(R_{p,n})V_{p,n}\in G_{p,n}
                              \qquad(p>0\ \text{even},\ n\ \text{odd}).
\]
We prove $\mathcal F_p=E(G_{\le p})$ by induction. At input
order one all elements are good. Assume the equality through
$p-1$. At odd $p$ we again add only good elements. At even $p$,
for each bad $R_{p,n}$ we have $E(V_{p,n})\in E(G_{\le p-1})$,
so by \eqref{eq:hyperplane}
\[
             E(R_{p,n})\in E(G_{p,n})+E(G_{\le p-1}).
\]
This accounts for every bad element of order $p$ and proves the
induction step. Thus \eqref{eq:nec} holds at every finite cutoff
and, by taking the union, at all positive orders together.
\end{proof}

\section{Counting bad elements in each bidegree}\label{sec:count}

Two families of polynomial systems give the bounds in
Theorem~\ref{thm:counts}. Integrator chains with a nonnegative last
derivative test individual bidegrees for the lower bound.
For the upper bound a quotient of a finite free system gives the
spanning equality in Lemma~\ref{lem:quotient} for every strong
classification. We then construct complementary spaces of the
extremal dimensions. In Section~\ref{sec:compensate} we prove
necessity for this choice and construct one basis realizing all
admissible counts.

\subsection{Nonnegative outputs of integrator chains}

Put $M_a=\Delta^a X_1$ for $a\ge0$. Their Lie span contains
$X_1$ and is stable under $\Delta$ by the derivation rule.
It is therefore an ideal of $\Lfr$, equal to the positive input
ideal. A monomial in $p$ of the $M_a$ has drift count equal to
the sum of their indices. In particular $S_{1,a}=\R M_a$.

For $p>0$ even and $n$ odd, division of $(n-1)/2$ by $p/2$
gives unique integers $j\ge1$ and $0\le s<p/2$ such that
\[
                 n=1+p(j-1)+2s .
\]
For $\alpha=(p,j,s)$ write $n_\alpha=n$ and
$r_\alpha=j+\mathbf 1_{\{s>0\}}$. We use the monomial
\[
                   Q_\alpha(x)=x_j^{p-2s}x_{j+1}^{2s},
\]
omitting the second factor when $s=0$. It depends on at most two
consecutive primitives. For instance, the first three such monomials
in order four are $x_1^4,x_1^2x_2^2,x_2^4$.

\begin{definition}\label{def:rows}
For $\nu\ge0$ define the row $\Lambda_{\alpha,\nu}$ on $\Lfr$ by
taking the $z_\nu$ component of the evaluation at zero for
\begin{equation}\label{eq:squarechain}
 \begin{aligned}
   \dot x_1&=u,& \dot x_i&=x_{i-1}       &&(2\le i\le r_\alpha),\\
   \dot z_0&=Q_\alpha(x),& \dot z_i&=z_{i-1} &&(1\le i\le\nu).
 \end{aligned}
\end{equation}
The row is unchanged if we append further integrators after $z_\nu$.
\end{definition}

Set $\Tc=\bigoplus_{p\ge2} S_p$ and $\mathcal C=[\Tc,\Tc]$.
The space $\mathcal C$ is spanned by brackets with at least two
inputs on each side. This differs from the mixed-subtree condition
defining $C_{p,n}$ in Lemma~\ref{lem:trees}. To evaluate the rows
of Definition~\ref{def:rows}, we use
\begin{equation}\label{eq:balanced}
 W_j=[M_{j-1},M_j],\qquad
 B_\alpha=\ad_{M_j}^{2s}\ad_{M_{j-1}}^{p-2s-2}W_j
                         \in S_{p,n_\alpha}.
\end{equation}

\begin{lemma}\label{lem:lambda}
The row $\Lambda_{\alpha,\nu}$ vanishes on $\mathcal C$ and on
every bihomogeneous summand other than $S_{p,n_\alpha+\nu}$.
With $\Lambda_{\alpha,-1}=0$, one has
\begin{equation}\label{eq:rows}
 \Lambda_{\alpha,\nu}\Delta=\Lambda_{\alpha,\nu-1},\qquad
       \Lambda_{\alpha,0}(B_\alpha)=(p-2s)!(2s)! .
\end{equation}
In any system \eqref{eq:squarechain} whose monomial starts at an
index strictly greater than $j$, the field of $W_j$ vanishes identically.
\end{lemma}

\begin{proof}
Assign bidegrees $(1,i-1)$ to $x_i$ and $(p,n_\alpha+i)$ to $z_i$.
The input and drift derivations lower bidegree by $(1,0)$ and
$(0,1)$, respectively. This proves the support assertion.
The first identity of \eqref{eq:rows} follows from
$E(\Delta b)=Df_0(0)E(b)$ and the shift on the $z$ coordinates.

Successive bracketing with the drift preserves the class of
fields having a constant horizontal part and a vertical part
depending only on $x$, since the drift is affine in $z$ with
constant linear part. Thus all one-input fields are of this form.
Their brackets are vertical and depend only on $x$. The same holds
for all fields from $\Tc$, so these fields commute and
$\Lambda_{\alpha,\nu}$ vanishes on $\mathcal C$.

When $Q_\alpha$ starts at $x_j$, the fields of
$M_0,\ldots,M_{j-1}$ are $\partial_{x_1},\ldots,\partial_{x_j}$.
The vertical part of $f_{M_j}$ is
$(\partial_{x_j}Q_\alpha)\partial_{z_0}$. Its horizontal part is
$\partial_{x_{j+1}}$ if $s>0$ and zero otherwise. Thus
$f_{W_j}=(\partial_{x_j}^2 Q_\alpha)\partial_{z_0}$.
The remaining adjoints in \eqref{eq:balanced} differentiate the
coefficient $p-2s-2$ times in $x_j$ and, if $s>0$, $2s$ times in
$x_{j+1}$. This gives the factorials in \eqref{eq:rows}.
When the monomial starts later, $f_{M_{j-1}}$ and $f_{M_j}$ are
constant horizontal fields, so $f_{W_j}\equiv0$.
\end{proof}

With $\nu=0$, the last coordinate in \eqref{eq:squarechain}
can only increase. Lemma~\ref{lem:lambda} locates the only
bidegree whose evaluations can have a nonzero last component.

\begin{proposition}\label{prop:minimum}
In every strong classification all one-input elements in the
classification are good. For every $\alpha=(p,j,s)$ in its
input range, the bad span in $S_{p,n_\alpha}$ is not contained in
$\ker\Lambda_{\alpha,0}$. In particular,
\begin{equation}\label{eq:diagonalR}
                    \Lambda_{\alpha,0}(R_{p,n_\alpha})\ne0 .
\end{equation}
\end{proposition}
\begin{proof}
An integrator chain of length $r$ has a linear endpoint map on
$\cc(0,T)$ with independent kernels $(T-t)^i/i!$, $0\le i<r$.
The map is onto, and scaling preimages of a basis gives \ST.
The only nonzero Lie evaluations are generated by
$M_0,\ldots,M_{r-1}$, with values the successive coordinate vectors.
Since each $S_{1,i}$ has dimension one and $r$ is arbitrary,
\eqref{eq:nec} requires every one-input element to be good.

Now consider \eqref{eq:squarechain} with $\nu=0$. The one-input
values and $E(B_\alpha)$ have full rank by \eqref{eq:rows}.
If the bad span in $S_{p,n_\alpha}$ lay in $\ker\Lambda_{\alpha,0}$,
then every bad value would vanish by Lemma~\ref{lem:lambda}.
The good values would therefore span, contradicting \eqref{eq:suff}
since $z_0(T)\ge0$ for every control. Applying this argument to
Theorem~\ref{thm:main} gives \eqref{eq:diagonalR}.
\end{proof}

\subsection{A universal upper bound from a polynomial system}

Recall the subalgebra $\hfr=\Lie(X_0,R_{p,n})$ from
Lemma~\ref{lem:center}, and let $D^+$ denote its part of positive
input degree. Since the Lie algebra generated by all $\Delta^\nu R_{p,n}$
($\nu\ge0$) is closed under $\Delta$, it equals $D^+$. For any
bihomogeneous subspace $U\subseteq\Lfr$, write $U_{p,n}=U\cap S_{p,n}$
and $U_p=U\cap S_p$.

\begin{lemma}\label{lem:quotient}
If $G'$ is the good span of any strong classification through $k$,
then $G'_{p,n}+D^+_{p,n}=S_{p,n}$ for each $1\le p\le k$ and
all $n$. The same holds for a classification on the union of all
positive orders.
\end{lemma}

\begin{proof}
Fix $L\ge p+n$. In $\Lfr_L$ let $\mathfrak a$ be the image of
$\hfr$ and choose a bihomogeneous vector space complement $V$.
Each element $g$ of the group $\exp\Lfr_L$ factors uniquely as
\[
                   g=\exp a\exp v,\qquad a\in\mathfrak a,\ v\in V .
\]
Indeed, by \eqref{eq:shorter} the logarithm of this product in
length $i$ is $a_i+v_i$ plus a polynomial in the shorter terms.
Solving in increasing length expresses both $a$ and $v$
polynomially in $\log g$. The coordinate $v$ parametrizes the
right cosets $(\exp\mathfrak a)g$.

Right multiplication by $\exp(tX_i)$ acts on these cosets and
induces polynomial vector fields on $V$. These are the projections
of the left-invariant fields $g\mapsto gX_i$. The bracket of
$g\mapsto gX_i$ and $g\mapsto gX_j$ is $g[X_i,X_j]$.
The differential of the coset projection at the identity is
projection along $\mathfrak a$. Thus evaluation at the origin is
\[
              \Lfr\longrightarrow\Lfr_L
                      \longrightarrow \Lfr_L/\mathfrak a\simeq V
\]
as a linear map. In particular the drift vanishes there.
For the partition of Theorem~\ref{thm:main} on all positive orders,
every $E(R_{p',n'})$ vanishes and the good values span $V$. Hence
this system is \ST\ by \eqref{eq:suff}. Applying \eqref{eq:nec}
to the given classification, we conclude that every value in its
classified orders belongs to $E(G')$. Projection to bidegree
$(p,n)$ gives $G'_{p,n}+D^+_{p,n}=S_{p,n}$, since $p+n\le L$.
\end{proof}

\subsection{Free generators and a complement spanned by bracket monomials}

To attain the upper bound we need a complement to $D^+$ whose
intersection with $\Tc$ is an ideal of $\Tc$. We construct it
from bracket monomials on which all rows of
Definition~\ref{def:rows} vanish. We first choose free generators
on which the rows act diagonally.

For $p\ge2$ and a tuple $I=(i_1,\ldots,i_p)$ of positive integers
with $i_1=i_2\le i_3\le\cdots\le i_p$, set
\[
        B_I=\ad_{M_{i_p-1}}\cdots\ad_{M_{i_3-1}} W_{i_1},\qquad
        n(I)=1+\sum_{a=1}^p(i_a-1),
\]
omitting the adjoints when $p=2$. We call $I$ \emph{balanced} if its
entries are the indices of the variables in $Q_\alpha$, listed with
multiplicity, for some $\alpha=(p,j,s)$. In that case $B_I=B_\alpha$
and $n(I)=n_\alpha$.

\begin{lemma}\label{lem:free}
The elements $\Delta^\nu B_I$, $\nu\ge0$, freely generate $\Tc$.
They can be replaced by any bihomogeneous lifts of a bihomogeneous
basis of $\Tc/\mathcal C$. Furthermore
\begin{equation}\label{eq:dualrows}
   \Lambda_{\alpha,\nu}(\Delta^a B_I)=
       \begin{cases}
       (p-2s)!(2s)!,& I\text{ corresponds to }\alpha=(p,j,s)
                                  \text{ and }a=\nu,\\
       0,&\text{otherwise}.
       \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
We establish spanning modulo $\mathcal C$ by sorting adjoints, prove
freeness via generating series, and evaluate the generators on the
chains \eqref{eq:squarechain}.

\head{Step 1. Spanning modulo $\mathcal C$}
Both $\Tc$ and $\mathcal C$ are ideals of $\Lfr$ by the input
grading and Jacobi. At order two, equal indices give zero and
adjacent indices give $\pm W_j$. We reduce a larger gap by
\[
         [M_a,M_b]=\Delta[M_a,M_{b-1}]-[M_{a+1},M_{b-1}]
                                    \qquad(b>a+1).
\]
Now fix $p\ge3$ and suppose we have proved spanning at all
lower input orders. A bracket of $p$ letters $M_i$ outside
$\mathcal C$ has the form $[M_a,U]$ up to sign, with
$U\in\Tc_{p-1}$. We induct on total drift count and, at each
count, in decreasing order of the outer index $a$.

By the lower input orders and the ideal property of $\mathcal C$,
we may take $U=\Delta^\nu B_I$. If $\nu>0$, write
$b=\Delta^{\nu-1} B_I$. In
\[
          [M_a,\Delta b]=\Delta[M_a,b]-[M_{a+1},b]
\]
the bracket $[M_a,b]$ has smaller drift count, and
$[M_{a+1},b]$ has the original drift count and larger outer index.

Suppose $\nu=0$. If $a\ge\max I-1$, appending $a+1$ gives the
required tuple. Otherwise, when $I$ has at least three entries,
the two outermost adjoints commute modulo $\mathcal C$ by Jacobi,
so we can increase the outer index. For $I=(j,j)$ we use
\[
       [M_a,W_j]=[M_{j-1},[M_a,M_j]]-[M_j,[M_a,M_{j-1}]],
\]
which again increases the outer index. Hence the elements
$\Delta^\nu B_I$ span $\Tc_p$ modulo $\mathcal C_p$. Since
$\mathcal C_p$ is spanned by brackets of lower-order elements of
$\Tc$, induction on $p$ shows that these elements generate $\Tc$.

\head{Step 2. Independence}
The $M_a$ freely generate the positive input ideal. Indeed with
$1>0$ in lexicographic order the leading word of $M_a$ is $10^a$.
The leading words of associative products of the $M_a$ are distinct,
since the runs of zeros after the ones recover the indices.
Thus even their associative algebra is free.

We count products using $t$ for input degree and $z$ for drift degree.
Set
\[
  S=\frac{t}{1-z},\qquad P(t,z)=\prod_{a\ge0}(1-tz^a)^{-1}.
\]
The series $H$ counting the proposed generators $\Delta^\nu B_I$
satisfies
\[
  [t^p]H=\frac{z}{(1-z)(1-z^p)\prod_{i=1}^{p-2}(1-z^i)}
                      \quad (p\ge2),\qquad H=1-(1-S)P .
\]
Indeed, besides the one drift in $W_1$, the independent indices
$\nu$ and $i_1-1$ contribute weights $1$ and $p$. The successive
differences $i_a-i_{a-1}$, $3\le a\le p$, contribute weights
$p-a+1$. This gives the coefficient of $H$.

For the second identity, $P(tz,z)=(1-t)P(t,z)$ gives
$P_p:=[t^p]P=\prod_{i=1}^p(1-z^i)^{-1}$. The constant and linear
terms of $1-(1-S)P$ vanish, and for $p\ge2$ its coefficient is
\[
 \frac{P_{p-1}}{1-z}-P_p
 =\frac{z(1-z^{p-1})}{1-z}P_p=[t^p]H .
\]

Products of the proposed generators followed by a nondecreasing
sequence of single $M_a$ span the associative algebra of the $M_a$.
Indeed, we sort the single $M_a$ and move factors from $\Tc$ to
the left using $uv=vu+[u,v]$. Each commutator belongs to $\Tc$
and can be expanded in its generators by Step~1. Each commutator
term has fewer single $M_a$ to sort, while each interchange reduces
the number of inversions. This proves spanning by induction.

The counting series of these products is $P/(1-H)=1/(1-S)$,
exactly the series of all words in the $M_a$. Spanning and equality
of counts in each bidegree imply independence and hence freeness.
New lifts as in the statement generate by the induction at the end
of Step~1 and have the same counts. The resulting surjection from
a free Lie algebra onto $\Tc$ is therefore an isomorphism by
equality of dimensions in each bidegree.

\head{Step 3. The diagonal pairing}
By \eqref{eq:rows}, applying $\Delta^a$ reduces the row index
$\nu$ by $a$, giving zero if $a>\nu$. It remains to evaluate
$B_I$ in \eqref{eq:squarechain} for $\alpha=(p,j,s)$. We may
assume that $I$ has length $p$ by Lemma~\ref{lem:lambda}.

If $i_1<j$, then $f_{W_{i_1}}\equiv0$ by Lemma~\ref{lem:lambda}.
If $i_1=j$, that lemma gives
$f_{W_j}=(\partial_{x_j}^2 Q_\alpha)\partial_{z_0}$. Each further
adjoint differentiates this coefficient in the corresponding
variable or gives zero if the index exceeds $r_\alpha$.
Thus only the matching tuple contributes, and only in $z_0$.
For the original shifted element this requires $a=\nu$.

If $i_1>r_\alpha$, both fields in $W_{i_1}$ are vertical with
coefficients depending only on $x$, so they commute. The remaining
case is $i_1=r_\alpha=j+1$, so $s>0$. Put $r=j+1$.
The field of $M_r$ is vertical, with coefficients of degree at
most $2s$ in $x_r$. Indeed $M_{r-1}$ has vertical part
$(\partial_{x_j}Q_\alpha)\partial_{z_0}$, and forming $M_r=\Delta M_{r-1}$
uses the linear shift on $z$, the derivative $\partial_{x_r}Q_\alpha$
and the chain drift $\sum_{i<r}x_i\partial_{x_{i+1}}$, none of
which increase this degree. In $W_r$ and the subsequent brackets
we must differentiate $p-1$ times in $x_r$ or obtain zero from
a vertical pair. Since $2s\le p-2$, the result is zero.
This proves \eqref{eq:dualrows}.
\end{proof}

Let $K$ be the intersection in $\Tc$ of the kernels of all
$\Lambda_{\alpha,\nu}$. By \eqref{eq:dualrows} the elements
$\Delta^\nu B_I$ with $\nu\ge0$ and $I$ not balanced project to a
basis of $K/\mathcal C$. For fixed even $p$ and fixed $N$,
we pair the rows $\Lambda_{\alpha,N-n_\alpha}$ with the elements
$\Delta^{N-n_\beta}R_{p,n_\beta}$, using indices of order $p$
with $n_\alpha,n_\beta\le N$. The entry is zero for
$n_\alpha>n_\beta$ by \eqref{eq:rows}. On the diagonal it is
$\Lambda_{\alpha,0}(R_{p,n_\alpha})\ne0$ by \eqref{eq:diagonalR}.
Thus we can replace the balanced generators by the
$\Delta^\nu R_{p,n}$ and still have a basis modulo $\mathcal C$.

\begin{construction}\label{con:max}
Let $\mathcal J$ consist of all $\Delta^\nu B_I$ with $\nu\ge0$
and $I$ not balanced. The set
\[
            \mathcal J\ \cup\
       \{\Delta^\nu R_{p,n}:p>0\text{ even},\ n\text{ odd},\ \nu\ge0\}
\]
freely generates $\Tc$ by Lemma~\ref{lem:free}. Let $G^+$ be the
sum of $S_1$ and the ideal of $\Tc$ generated by $\mathcal J$.
Use $G^+$ for the good space and $D^+$ for the bad space.
\end{construction}

Fixing the generators $\Delta^\nu R_{p,n}$ and sending
$\mathcal J$ to zero defines a retraction of $\Tc$ onto $D^+$
with kernel $G^+\cap\Tc$. Thus $G^+$ and $D^+$ are complementary.
The ideal generated by $\mathcal J$ is spanned by bracket monomials
in $X_0,X_1$, since its generators are such monomials and $\Tc$
itself is spanned by them. By freeness and the description of
$K/\mathcal C$ we have
\begin{equation}\label{eq:K}
 \dim D^+_{p,n}=\kappa_{p,n},\qquad
 \mathcal C\subset K,\qquad
 \Delta K\subset K,\qquad K=(G^+\cap\Tc)+\mathcal C .
\end{equation}
The stability of $K$ under $\Delta$ follows from \eqref{eq:rows}.
At order two, $S_{2,n}$ has basis $[M_a,M_b]$ with $a<b$,
$a+b=n$, by freeness of the $M_i$. The number of pairs equals
the number of odd positive integers at most $n$. Thus the
independent rows already span $S_{2,n}^*$ and $G^+_2=0$.

Lemma~\ref{lem:quotient} and \eqref{eq:K} give the upper bound in
Theorem~\ref{thm:counts}. At order four, $D^+$ is spanned by
fourth-order generators and brackets of pairs of quadratic
generators. In each of the two orders there are
$m_i=\lfloor(i+1)/2\rfloor$ generators of drift degree $i$.
Counting unordered pairs of distinct quadratic generators gives
\begin{equation}\label{eq:kappa4}
  \kappa_{4,n}=m_n+
      \sum_{\substack{1\le i<j\\i+j=n}}m_i m_j+
      \begin{cases}\binom{m_{n/2}}2,& n\text{ even},\\
                    0,& n\text{ odd}.
      \end{cases}
\end{equation}
For $1\le n\le7$ the dimensions and bounds are
\[
\begin{tabular}{lrrrrrrr}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 \\
\midrule
$\dim S_{4,n}$ & 1 & 2 & 5 & 8 & 14 & 20 & 30 \\
Minimum bad count & 1 & 0 & 1 & 0 & 1 & 0 & 1 \\
Maximum bad count & 1 & 1 & 3 & 4 & 7 & 9 & 14 \\
\bottomrule
\end{tabular}
\]
The dimensions $\dim S_{p,n}$ come from the multigraded Witt formula
\cite[(5.2)]{BMq},
\[
 \dim S_{p,n}
   =\frac{1}{p+n}\sum_{a\mid\gcd(p,n)}\mu(a)\binom{(p+n)/a}{p/a},
\]
where $\mu$ is the M\"obius function.

For Construction~\ref{con:max}, suppose the good values span
$\R^d$ and the bad values vanish in the classified orders.
In particular all values together span, and $E(R_{p,n})=0$
in those orders since $R_{p,n}\in D^+$. Thus the good values of
Theorem~\ref{thm:main} span $\R^d$ in the same orders, and
\eqref{eq:suff} applies.

\section{Simultaneous compensation at the upper bounds}
\label{sec:compensate}

To prove necessity for Construction~\ref{con:max} we must express
the values of all $\Delta^\nu R_{p,n}$, $\nu\ge0$, and their
brackets in the smaller good span at each cutoff. We use the
leading weighted terms in the coordinates of Lemma~\ref{lem:normal}
to interpret the rows of Definition~\ref{def:rows} as integrals
along a linear chain.

\subsection{The graded equations}

In the chart of Lemma~\ref{lem:normal} for order $k$, let
$r=\dim\mathcal F_k$. For the $r$ coordinates of weights at most $k$,
retain in row $i$ of $F$ only the terms of weight $w_i$. Write
$\gradF$ for the resulting polynomial vector field on $\R^r$ and $B$
for the constant input field in that space. We obtain the
\emph{graded system}
\begin{equation}\label{eq:graded}
       \dot Y=\gradF(Y)+v B,\qquad Y(0)=0 .
\end{equation}
Write $Y_j$ for the block of weight $j$. Its drift has the form
$A_jY_j+N_j(Y_{<j})$, with a constant matrix $A_j$ and a weighted
homogeneous polynomial $N_j$. Here and below, block indices refer
to weights. Successive solution of these linear inhomogeneous
equations gives existence for all bounded controls on finite
intervals.

Let $D_s$ multiply each coordinate of weight $j$ by $s^j$.
A polynomial field has \emph{degree $a$} if each row of weight
$j$ is homogeneous of weight $j+a$. The degrees of $\gradF,B$
are $0,-1$, and degrees add under Lie brackets. With $y=D_sY$
and $u=sv$ in the full chart, $D_s^{-1}F(D_sY)$ tends as
$s\downarrow0$ to the terms of weight $j$ in each row of weight
$j$, including any rows of weight $k+1$. The Taylor series gives
convergence with derivatives of each fixed order on compact sets.
In the limit, rows of weight at most $k$ are independent of the
complementary coordinates.

For $b\in S_p$, $1\le p\le k$, the rescaled evaluation is
$s^p D_s^{-1}C^{-1}E(b)$. Since $E(b)\in\mathcal F_p$, only
the weight $p$ block can survive as $s\downarrow0$. Thus the value
in \eqref{eq:graded} is the projection of $E(b)$ to
$\mathcal F_p/\mathcal F_{p-1}$ in the chosen frame. The graded
system has full Lie rank at zero, as does each projection onto
an initial set of weights.

We will use the approximation of the true trajectory by these
blocks. Group the coordinates of the true system by weight, writing
$y_j$ for block $j$ in this notation. For the same input $u$ in
both systems and $U=\|u\|_\infty$ small,
\begin{equation}\label{eq:approx}
        y_j(t)=Y_j(t)+O(U^{j+1})\qquad (j\le k,\ 0\le t\le T_0),
\end{equation}
uniformly over controls for fixed small $T_0$. For $U=0$ both
trajectories vanish. For $U>0$ we take $s=U$ and $v=u/U$. The
rescaled fields differ from their limits by $O(U)$ on a common
compact neighborhood. For $T_0$ small the limiting trajectories
with $|v|\le1$ stay in its interior. Gronwall's inequality gives
an $O(U)$ trajectory error. Undoing the dilation multiplies this
error in block $j$ by $U^j$, proving \eqref{eq:approx}.

\subsection{Exclusion of a new quadratic direction}

Since $G^+_2=0$, necessity for Construction~\ref{con:max} at
order two requires $\mathcal F_2=\mathcal F_1$. To prove this,
and later to treat higher orders, we need an interpolation estimate
uniform in the interval length.

\begin{lemma}\label{lem:interp}
Suppose $g\in W^{l+m,\infty}(0,T)$ has zero left traces through
order $l+m-1$, where $l,m\ge1$. For $1\le q<\infty$,
\begin{equation}\label{eq:interp}
 \|g^{(l)}\|_\infty\le C_{l,m,q}
       \|g\|_{L^q}^{m/(m+l+1/q)}
       \|g^{(l+m)}\|_\infty^{(l+1/q)/(m+l+1/q)} .
\end{equation}
\end{lemma}
\begin{proof}
We extend $g$ by zero to the left. For any $s\in[0,T]$ and $h>0$,
consider the Taylor polynomial of $t\mapsto g(s-ht)$ at $t=0$ through
degree $l+m-1$. On $[0,1]$, the remainder is bounded by
$Ch^{l+m}\|g^{(l+m)}\|_\infty$. By equivalence of norms on a
finite-dimensional polynomial space, the coefficient of $t^l$ is
bounded by a constant times the $L^q(0,1)$ norm of this polynomial.
Hence
\[
 |g^{(l)}(s)|\le C\big(h^{-l-1/q}\|g\|_{L^q}
                           +h^m\|g^{(l+m)}\|_\infty\big).
\]
Balancing the terms gives \eqref{eq:interp}. If one norm vanishes,
the left traces imply $g=0$.
\end{proof}

The quadratic conclusion also follows from
\cite[Theorem~1.11, (1.19)--(1.20)]{BMo}. For each fixed $j$,
that theorem places $E(W_j)$ in $\mathcal F_1$ under
$W^{m,\infty}$ controllability for sufficiently large $m$.
The subspace $\mathcal F_1$ is invariant under $Df_0(0)$, and
the $\Delta^\nu W_j$ with $j\ge1$ and $\nu\ge0$ span $S_2$ by
Lemma~\ref{lem:free}. We give a direct proof using the graded
equations and Lemma~\ref{lem:interp}.

\begin{proposition}\label{prop:quadratic}
If \eqref{eq:system} is \ST, then $\mathcal F_2=\mathcal F_1$.
\end{proposition}
\begin{proof}
Suppose a block of weight two occurs and take the chart through
order two. The first two graded blocks have the form
\[
        \dot y=A y+b u,\qquad \dot z=C z+Q(y),
\]
where $Q$ is vector-valued quadratic and $b$ is cyclic for $A$.
Here $y,z$ denote just these two blocks, with $r=\dim y$.
Choose a row $\ell$ with $\ell A^i b=0$ for $0\le i<r-1$ and
$\ell A^{r-1}b=1$. The rows $\ell A^i$, $0\le i<r$, form a basis
by pairing them with the cyclic basis in reverse order. Thus along
the linear trajectory the coordinates are
\[
  g_i=g^{(i)}=\ell A^i y\quad(0\le i<r),\qquad
  g^{(r)}=u+\ell A^r y,\qquad g=\ell y .
\]

We eliminate the mixed products in $Q$ by the identities
\[
 g_i g_j=(g_i g_{j-1})'-g_{i+1}g_{j-1}\quad(i<j-1),\qquad
 g_i g_{i+1}=(g_i^2/2)' .
\]
From $z$ we subtract the corresponding vector multiple of
$g_i g_{j-1}$ or $g_i^2/2$. The subtracted product is independent
of $g_{r-1}$, so the input field remains constant. Substitution
in $Cz$ contributes a term with smaller sum of derivative indices.
At unchanged sum, the difference of indices decreases from $j-i$
to $j-i-2$. Induction first on the sum and then on the difference
reduces the second equation to
\begin{equation}\label{eq:diagonal}
                \dot z=C z+\sum_{i=0}^{r-1}c_i g_i^2 .
\end{equation}
We make the same changes of coordinates in the actual system.
At least one $c_i$ is nonzero, since otherwise the projected
graded system would lack full Lie rank.

Let $j$ be the largest index with $c_j\ne0$ and choose a row
$\nu$ with $\nu c_j=1$. Put $U=\|u\|_\infty$. The quadratic
changes in the second block commute with dilation, so
\eqref{eq:approx} still holds. Write $\widehat z(T)$ for the true
second block at time $T$. Its value in row $\nu$ agrees with the
response of \eqref{eq:diagonal} in that row up to
$O(U^3)$, uniformly for $T\le T_0$ with $T_0$ small. Since
$e^{(T-t)C}=I+O(T)$ and $\|g_i\|_{L^2}\le T^{j-i}\|g_j\|_{L^2}$
for $i<j$, we obtain
\[
 \nu\widehat z(T)\ge (1-O(T))\|g_j\|_{L^2}^2-O(U^3).
\]

Take $l=r-j$ and $m=2l+1$. The linear equation gives
$\|g^{(r)}\|_\infty\ge U/2$ for small $T$ and
$\|g^{(r+m)}\|_\infty\le C'\|u\|_m$. The zero left traces of
$g_j$ required in Lemma~\ref{lem:interp} follow from $y(0)=0$
and the zero left traces of $u$. With $q=2$ the exponents in
\eqref{eq:interp} are $2/3$ and $1/3$, so
$U^3\le C''\|u\|_m\|g_j\|_{L^2}^2$. Thus for sufficiently
short time and a small budget in $\|\cdot\|_m$ we have
$\nu\widehat z(T)\ge0$, contradicting \ST.
\end{proof}

\subsection{Rows left after compensation at lower orders}

We assume \ST\ and prove
\begin{equation}\label{eq:maxnec}
                   E(G^+_{\le p})=\mathcal F_p
\end{equation}
by induction on $p$. Order one is immediate and order two follows
from Proposition~\ref{prop:quadratic}. For odd $p$ there are no
bad elements at order $p$, so \eqref{eq:maxnec} follows from the
lower orders. Fix an even $p\ge4$ and assume \eqref{eq:maxnec}
below $p$. To isolate any directions still missing, put
\[
 H=E(G^+_{\le p}),\qquad V=\mathcal F_p/H,\qquad
                       \pi:\mathcal F_p\longrightarrow V .
\]
Then $\mathcal F_{p-1}\subset H$. We first express the remaining
values $\pi E(b)$ in terms of the rows of Definition~\ref{def:rows}.

\begin{lemma}\label{lem:active}
The space $H$ is invariant under $Df_0(0)$. Denote the induced
matrix on $V$ by $A$. There are unique $v_\alpha\in V$ for
$\alpha=(p,j,s)$ such that for every $b\in S_p$,
\begin{equation}\label{eq:expansion}
       \pi E(b)=\sum_{\alpha}\sum_{\nu\ge0} A^\nu v_\alpha
                                            \Lambda_{\alpha,\nu}(b),
\end{equation}
where the sum runs over all such $\alpha$ and $\nu\ge0$.
Only finitely many terms contribute for a fixed $b$.
\end{lemma}
\begin{proof}
First $E(\mathcal C_p)\subset H$. A bracket of two elements of
$\Tc$ with one factor in $G^+$ already belongs to $G^+$ by
Construction~\ref{con:max}. For $a\in D_i^+$ and $b\in D^+_{p-i}$
with $2\le i\le p-2$, choose $g\in G^+_{\le i}$,
$h\in G^+_{\le p-i}$ with $E(a-g)=E(b-h)=0$, using the induction
hypothesis. Since $\ker E$ is a Lie subalgebra,
\[
                 E[a,b]=E[g,b]+E[a,h]-E[g,h].
\]
Expand $g,h$ by input order. Each resulting term on the right
has either fewer than $p$ inputs or a factor in $G^+\cap\Tc$
at total order $p$. Thus all three values
belong to $H$. By \eqref{eq:K}, $E(K_p)\subset H$ and
$\Delta K_p\subset K_p$. As
$H=\mathcal F_{p-1}+E(K_p)$, this proves invariance.

Since $E(K_p)\subset H$, on $S_{p,N}$ we can write
\[
 \pi E(b)=\sum_{n_\alpha\le N}v_{\alpha,N-n_\alpha}
             \Lambda_{\alpha,N-n_\alpha}(b),\qquad b\in S_{p,N},
\]
with unique vector coefficients by \eqref{eq:dualrows}.
We have $\pi E(\Delta b)=A\pi E(b)$ by drift invariance.
In the expansion at $N+1$ for $\Delta b$, the terms with
$n_\alpha=N+1$ vanish by \eqref{eq:rows}. Comparing coefficients of
the independent rows at $N$ gives $v_{\alpha,\nu+1}=A v_{\alpha,\nu}$
for $\nu=N-n_\alpha\ge0$. This proves \eqref{eq:expansion} with
$v_\alpha=v_{\alpha,0}$.
\end{proof}

\subsection{Recovering the necessary primitives from the linear system}

Call an index $\alpha$ active if $v_\alpha\ne0$. To turn
\eqref{eq:expansion} into a finite-dimensional equation we need
finiteness of this set. We also need the linear system to record
the endpoint of every primitive used by the active monomials.

\begin{lemma}\label{lem:primitives}
There are only finitely many active indices. If there is at least
one, put $R=\max_{\alpha\ {\rm active}}r_\alpha$. The vectors
$E(M_0),\ldots,E(M_{R-1})$ are linearly independent modulo the
span of $E(M_a)$ with $a\ge R$.
\end{lemma}

\begin{proof}
We first describe two differentiations in the last variable of a
chain. We then apply them to a relation among the linear columns,
first at large indices and then at the largest active chain length.

\head{Step 1. Removing two factors}
For $\alpha=(p,j,s)$ put $r=r_\alpha$. Let $\alpha^-$ be the index
of order $p-2$ defined by
\[
       Q_{\alpha^-}=Q_\alpha/x_r^2,\qquad
       n_{\alpha^-}=n_\alpha-2(r-1).
\]
The smallest variable index is still $j$. At a fixed $r$ the map
$\alpha\mapsto\alpha^-$ is injective. Let $m_\alpha$ be the
exponent of $x_r$ in $Q_\alpha$. For any finite sum
\[
                    L=M_{r-1}+\sum_{a\ge r}c_a M_a
\]
and $b\in S_{p-2}$, we claim that
\begin{equation}\label{eq:strip}
  \Lambda_{\alpha,\nu}([L,[L,b]])
        =m_\alpha(m_\alpha-1)\Lambda_{\alpha^-,\nu}(b).
\end{equation}
In \eqref{eq:squarechain} the horizontal part of $L$ is
$\partial_{x_r}$ and the field of $b$ is vertical. Hence these
brackets differentiate its vertical coefficients twice in $x_r$.

To justify the effect on $Q_\alpha$, let $D$ denote the chain
drift $\sum_{i<r}x_i\partial_{x_{i+1}}$ and $C$ the shift matrix
in the $z$ variables. For a positive-input field $(h,w(x))$ with
constant $h$, the vertical part of its successor under $\Delta$ is
\begin{equation}\label{eq:vertical}
        (h\cdot\nabla Q_\alpha)e_0+Cw-Dw ,
\end{equation}
where $e_0$ is the first vector of the $z$ block. For two such
fields $(h,w),(h',w')$ the vertical bracket is
$h\cdot\nabla w'-h'\cdot\nabla w$. It follows recursively that all
vertical coefficients are linear in the forcing $Q_\alpha$ and
that differentiation in $x_r$ replaces the forcing by its derivative,
since $\partial_{x_r}$ commutes with $D$. This proves
\eqref{eq:strip}, dropping an unused last integrator if necessary.
In a shorter chain, the horizontal part of $L$ is zero, so the
left side vanishes there.

\head{Step 2. Testing a linear relation}
For an active $\alpha$ choose $U\in S_{p-2,n_{\alpha^-}}$ with
\begin{equation}\label{eq:dual}
       \Lambda_{\beta,\nu}(U)=
                    \mathbf 1_{\{\beta=\alpha^-,\ \nu=0\}}
             \qquad (\beta\text{ of order }p-2).
\end{equation}
By \eqref{eq:dualrows} we can take $U$ to be $B_{\alpha^-}$
divided by its nonzero diagonal entry. Its innermost pair is
$W_j$. Thus by Lemma~\ref{lem:lambda} the field of $U$ vanishes
identically on every test chain whose monomial starts after $j$.

By induction, we can fix a finite list from $G^+_{\le p-2}$
whose values span $\mathcal F_{p-2}$. We use the same list
for all $\alpha$.
For the chosen $\alpha$ we take $g$ in the span of this list with
$E(U-g)=0$, and write $g_{p-2}$ for its component of order $p-2$.
Then $g_{p-2}\in K$, so all the rows in \eqref{eq:dual} vanish
on $g_{p-2}$. If $E(L)=0$ for an $L$ as in Step~1, closure of
$\ker E$ under brackets gives
\begin{equation}\label{eq:testrelation}
              \pi E([L,[L,U-g_{p-2}]])=0 .
\end{equation}
Indeed the omitted terms with fewer than $p$ inputs have value in
$H$. In \eqref{eq:expansion}, all chains shorter than $r$ contribute
zero to \eqref{eq:testrelation}. By \eqref{eq:strip} and
\eqref{eq:dual}, those of length $r$ contribute exactly
$m_\alpha(m_\alpha-1)v_\alpha\ne0$ in total.

\head{Step 3. Longer chains}
For each $j$ admitting an active index we choose one with maximal
$r=r_\alpha$ at that $j$. Since the possible lengths at a given
start $i$ are $i$ and $i+1$, every longer active chain starts
strictly after $j$. Its rows vanish on $[L,[L,U]]$ by Step~2.

For sufficiently large $j$, those rows also vanish on
$[L,[L,g_{p-2}]]$. Indeed, the fixed list in Step~2 uses only
bounded indices when expressed in the $M_a$. In a chain starting
sufficiently late, all these $M_a$ are constant horizontal fields.
Hence every bracket monomial in the list with at least two inputs
vanishes identically there. The nonzero contribution at length
$r$ in Step~2 now excludes \eqref{eq:testrelation} for such $j$.

A finite relation among the $E(M_a)$ with first nonzero coefficient
at $i<r$ would, after applying $Df_0(0)^{r-1-i}$ and normalizing,
give an $L$ as in Step~1 with $E(L)=0$. Its exclusion gives
$r\le d$ for sufficiently large $j$. Since $j\le r$ and $p$ is
fixed, only finitely many indices can be active.

If any are active, choose one with globally largest $r_\alpha=R$.
There are now no longer active chains. Step~2 alone excludes every
such relation with $i<R$, proving independence modulo the tail.
\end{proof}

\subsection{A finite equation for the remaining directions}

Suppose $V\ne0$. By Lemma~\ref{lem:active} at least one index
is active. For $b\in S_p$ the array
$\Lambda b=(\Lambda_{\alpha,\nu}(b))_{\alpha,\nu}$ has finite
support. In Figure~\ref{fig:rows}(a), the bottom arrow sends
$c$ to $\sum_{\alpha,\nu}c_{\alpha,\nu}A^\nu v_\alpha$ by
\eqref{eq:expansion}. This factorization alone gives no uniform
bound on the lengths of the active chains.

Panel~(b) follows the proof of Lemma~\ref{lem:primitives}. We
need both its conclusions. Finiteness gives a common chain of
length $R$ for all the active monomials. Independence modulo
the tail lets us read its primitives from the linear system.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,thick]
 \node[font=\small] at (2.1,0.92) {(a)~Factorization of $\pi E$};
 \draw[black!35,thin] (0.15,0.66) -- (4.05,0.66);
 \node (sp) at (0.2,0) {$S_p$};
 \node (fp) at (4.0,0) {$\mathcal F_p$};
 \node (rows) at (0.2,-1.75) {$\Lambda(S_p)$};
 \node (quot) at (4.0,-1.75) {$V=\mathcal F_p/H$};
 \draw[->] (sp) -- node[above] {$E$} (fp);
 \draw[->] (sp) -- node[left] {$\Lambda$} (rows);
 \draw[->] (fp) -- node[right] {$\pi$} (quot);
 \draw[->] (rows) -- node[below] {\eqref{eq:expansion}} (quot);
 \node[align=center] at (2.1,-2.75) {$\ker\Lambda=K_p,\qquad \ker\pi=H$};
 \node[align=center] at (2.1,-3.42) {$K_p=G_p^++\mathcal C_p$};

 \draw[black!25,thin] (5.55,1.05) -- (5.55,-3.65);

 \node[font=\small] at (9.65,0.92) {(b)~Finiteness at fixed $p$};
 \draw[black!35,thin] (7.45,0.66) -- (11.85,0.66);
 \node[align=center] (local) at (9.65,0) {Longest active chain at fixed $j$};
 \node[align=center] (late) at (9.65,-1.15) {$j$ sufficiently large $\Longrightarrow\ r_\alpha\le d$};
 \node[align=center] (finite) at (9.65,-2.3) {Finitely many active indices};
 \node[align=center] (global) at (9.65,-3.42) {One chain of length $R$ in \eqref{eq:out}\\Lemma~\ref{lem:product} gives \eqref{eq:product}};
 \draw[->] (local) -- node[right,inner sep=3pt] {\eqref{eq:strip}--\eqref{eq:testrelation}} (late);
 \draw[->] (late) -- node[right,inner sep=3pt] {$j\le r_\alpha$} (finite);
 \draw[->] (finite) -- (global);
\end{tikzpicture}
\caption{Factorization of $\pi E$ and the bound on active chain lengths.}
\label{fig:rows}
\end{figure}
Write $\xi_i$ for the $i$th successive primitive of a control $u$
in this subsection, with $\xi_1(t)=\int_0^t u(s)\dd s$.
All primitives start at zero. In the graded system through order
$p$ let $Y_j$ be the trajectory in block $j$. The first block
has the form
\[
        \dot Y_1=A_1Y_1+b_1u,\qquad
        Y_1(t)=\sum_{i\ge0} A_1^i b_1 \xi_{i+1}(t).
\]
The series converges by the exponential series for the linear
solution. Its columns are $E(M_i)$ in the first block frame.
By Lemma~\ref{lem:primitives}, for each $1\le j\le R$ we can
choose a row taking value one on $E(M_{j-1})$ and zero on all
the other columns, including the entire tail. Applying these
rows to $Y_1(t)$ gives $\xi(t)=(\xi_1(t),\ldots,\xi_R(t))$.

Consider the additional equation on $V$
\begin{equation}\label{eq:out}
       \dot Z=AZ+\sum_{\alpha\ {\rm active}}v_\alpha Q_\alpha(\xi),
                  \qquad Z(0)=0 .
\end{equation}
Here $\xi$ is given by the chain of $R$ integrators.
Let $\pi_p$ denote the map from the weight $p$ block onto $V$
induced by $\pi$, which vanishes on $\mathcal F_{p-1}$.

\begin{lemma}\label{lem:product}
There is a polynomial $P$ homogeneous of weight $p$, without linear
terms, such that for every bounded control on a finite interval,
\begin{equation}\label{eq:product}
              Z(T)=\pi_pY_p(T)+P(Y_{<p}(T),\xi(T)).
\end{equation}
Each $\xi_i$ here has weight one.
\end{lemma}
\begin{proof}
We form the product of the graded system and the chain with
\eqref{eq:out}, driven by the same scalar input. In the $Z$ block,
the Lie evaluation on $S_p$ is the right side of
\eqref{eq:expansion}. Indeed the recursion uses \eqref{eq:vertical}
and the vertical bracket $h\cdot\nabla w'-h'\cdot\nabla w$.
Each recursion is linear in the forcing and uses only powers of
the vertical matrix. For one monomial the coefficient of the
$\nu$th power of this matrix is
exactly $\Lambda_{\alpha,\nu}$ at the origin, as is seen by using
the shift on a chain of at least $\nu+1$ vertical coordinates.
Substituting $A$ acting on $v_\alpha$ and summing gives
\eqref{eq:expansion}. Both $Z$ and $Y_p$ have zero Lie
evaluation below order $p$ by homogeneity. Thus the row map
$(Y,\xi,Z)\mapsto Z-\pi_pY_p$ annihilates all product evaluations
through order $p$.

Apply Lemma~\ref{lem:normal} to the product at order $p$, allowing
a complement. As in Proposition~\ref{prop:first}, composing the
row map with the frame matrix and the inverse chart gives an
analytic map with this differential and zero constant term.
It uses only complement coordinates of weight $p+1$ in the chart,
so its value for input $\theta u$ is $O(\theta^{p+1})$ by dilation.
For a fixed finite interval this estimate follows from the scaled
equations as in \eqref{eq:approx}. The limiting equations, including
the complementary block, are triangular and their trajectory for
the fixed input $u$ is bounded on that interval.
In the original product coordinates, scaling the input by
$\theta$ multiplies each block of weight $j$ exactly by $\theta^j$.
Hence the coefficient of $\theta^p$ in the analytic map vanishes.
Its linear contribution is $Z(T)-\pi_pY_p(T)$. The remaining
terms of weight $p$ use only the lower variables. Taking their
negative as $P$ gives \eqref{eq:product}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:counts}]
We rule out $V\ne0$ by testing an endpoint with vanishing lower
coordinates. We then choose a common basis for all the partitions.

\head{Step 1. The first nonzero coefficient}
Let $\alpha_0$ be an active index with minimal $n_\alpha$, and choose
a functional $\lambda\in V^*$ satisfying $\lambda v_{\alpha_0}=1$.
For each fixed $j$, set
\[
             J_{j,s}=\int_0^T \xi_j^{p-2s}\xi_{j+1}^{2s}\dd t,
                                \qquad 0\le s\le h=p/2 .
\]
For the comparison at $s=h$, we put
$\xi_{j+1}(t)=\int_0^t\xi_j(a)\dd a$ even when $j+1>R$ in
\eqref{eq:out}. Cauchy--Schwarz gives
$J_{j,s}^2\le J_{j,s-1}J_{j,s+1}$ for $0<s<h$. Applying
$\|g\|_{L^2}\le T\|g'\|_{L^2}$ to $g=\xi_{j+1}^h$ yields
$J_{j,h}\le h^2T^2 J_{j,h-1}$. For nonzero input $J_{j,h}>0$,
so the preceding inequalities propagate positivity and the ratio
bound backwards. For zero input all integrals vanish. In either case,
\[
        J_{j,s+1}\le h^2 T^2 J_{j,s}\quad(0\le s<h),\qquad
                     J_{j,h}=J_{j+1,0}.
\]
Writing $J_0=\int_0^T Q_{\alpha_0}(\xi)\dd t$, we obtain from
\eqref{eq:out} and $e^{(T-t)A}=I+O(T)$ that
\begin{equation}\label{eq:outbound}
 \lambda Z(T)\ge(1-O(T))J_0,\qquad
      \int_0^T |\xi_{r_{\alpha_0}}|^p\dd t\le C J_0
\end{equation}
for small $T$. Indeed each later monomial contributes $O(T^2J_0)$
and the sum is finite. For $\alpha_0=(p,j,s)$ the integral
$\int_0^T |\xi_{r_{\alpha_0}}|^p\dd t$ is $J_{j,0}$ if $s=0$ and $J_{j,h}$ otherwise.

\head{Step 2. An excluded direction}
In the true chart through order $p$, write $y_j$ for block $j$.
Consider a target with $y_{<p}=0$ and $\lambda\pi_p y_p<0$.
For any control reaching it in small time with $U=\|u\|_\infty$
small, \eqref{eq:approx} gives $Y_j(T)=O(U^{j+1})$ for $j<p$.
By Lemma~\ref{lem:primitives}, $\xi(T)=O(U^2)$. Every monomial
of $P$ in \eqref{eq:product} has weight $p$ and at least two
factors, so $P=O(U^{p+1})$. Applying \eqref{eq:approx} also at
order $p$ gives
\[
          \lambda\pi_p y_p(T)\ge(1-O(T))J_0-O(U^{p+1}).
\]
Set $l=r_{\alpha_0}$ and $m=pl+1$. The left traces of $g=\xi_l$
required in Lemma~\ref{lem:interp} follow from the initial
conditions and Definition~\ref{def:stlc}. Since $g^{(l)}=u$,
the lemma with $q=p$ gives
\[
       U^{p+1}\le C\|u^{(m)}\|_\infty\int_0^T|\xi_l|^p\dd t .
\]
By \eqref{eq:outbound}, for sufficiently short time and a small
budget in $\|\cdot\|_m$ we have $\lambda\pi_p y_p(T)\ge0$.
This excludes every such target, contradicting \ST. Thus $V=0$,
proving \eqref{eq:maxnec} and completing the induction.

\head{Step 3. One basis for all counts}
In each bidegree, we select a basis of $G^+_{p,n}$ consisting of
bracket monomials, as justified after Construction~\ref{con:max}. For
even $p>0$ and odd $n$, we have
\[
           \Lambda_{(p,1,0),n-1}|_{S_{p,n}}=p!\,\chi_{p,n},
\]
since the forcing $x_1^p$ followed by $n-1$ integrators evaluates only
the word $1^p0^n$ on the last coordinate at zero, with coefficient
$p!$. Hence $G^+_{p,n}\subset\ker\chi_{p,n}$ by \eqref{eq:K}. Using
Lemma~\ref{lem:trees}, we extend the chosen list to a basis of
$\ker(\chi_{p,n}|_{S_{p,n}})$ by adjoining bracket monomials, and
then append $R_{p,n}$. In every other positive input bidegree, we
extend the list by bracket monomials to a basis of the full space
$S_{p,n}$. These choices are rational and yield a basis satisfying
all conclusions of Theorem~\ref{thm:main}.

We keep the selected basis of $G^+$ good and all $R_{p,n}$ bad.
We assign each remaining monomial independently to the good or
the bad set. Since the good span contains $G^+$, necessity follows
at every cutoff and on the union by \eqref{eq:maxnec}.

For sufficiency, suppose the good values span $\R^d$ and the bad
values vanish at the chosen cutoff or on the union. In these
orders every bad element $R_{p,n}$ of Theorem~\ref{thm:main}
evaluates to zero, and the good elements of that theorem include
all those declared good here. Hence \eqref{eq:suff} applies.
Since the codimension of $G^+_{p,n}$ in $S_{p,n}$ is
$\kappa_{p,n}$, the independent choices realize every combination
of counts in \eqref{eq:minimum}.
\end{proof}

\section{Sharp bounds on the drift degree}\label{sec:finite}

Theorems~\ref{thm:main} and~\ref{thm:counts} hold in every
dimension. In fixed dimension $d$, how many drift degrees suffice
to recover the entire table at the same input orders? We use the
weight bounds of Lemma~\ref{lem:normal} and the graded system
\eqref{eq:graded} to obtain sharp bounds. We then determine which
tables are realizable and what can be prescribed independently at
the next order.

\subsection{Growth under successive drift brackets}

Recall $M_i=\Delta^i X_1$. We use the same notation for the
corresponding field in \eqref{eq:graded}, with $r=\dim\mathcal F_k$.
We assume $E(X_1)\ne0$. The next lemma controls the rank gain
when we adjoin one more $M_i$ to the generators.

\begin{lemma}\label{lem:growth}
Let $\hfr_a=\Lie(M_0,\ldots,M_{a-1})$ in \eqref{eq:graded}, with
$\hfr_0=0$, and let $R_a=\dim\hfr_a(0)$. If $R_a<r$, then
$R_{a+1}>R_a$. In fact for $a\ge1$ an increase over $R_a$ can be
obtained using brackets in these generators with at most one
occurrence of the additional generator $M_a$.
\end{lemma}

\begin{proof}
For $a=0$ we have $R_1>0$ since $B\ne0$. For $a\ge1$ let $W$
be the span of the values at zero of all allowed monomials,
including those without $M_a$. Suppose $W=\hfr_a(0)$. We choose
homogeneous fields $C_1,\ldots,C_{R_a}$ in $\hfr_a$ whose values
at zero form a basis of $\hfr_a(0)$. Their successive small flows
from zero parametrize
a local submanifold $S$ of dimension $R_a$.

We pull tangent vectors back to zero along these flows, as in
\eqref{eq:pull}. The direct sum of the spaces of homogeneous
fields of negative degree is a nilpotent Lie algebra. Indeed,
if $w$ is the largest weight, the bracket of $l$ homogeneous
fields of negative degree has degree at most $-l$ whenever it
is nonzero. No nonzero field has degree below $-w$, so every
such bracket vanishes for $l>w$. Thus the pullback series for
the $C_i$ are finite and the pulled-back parameter derivatives
lie in $\hfr_a(0)$. Near zero they remain independent, so they
span $\hfr_a(0)$. The pullback of $B$ lies there as well.

For $\gradF$ the constant term of the pullback vanishes at zero.
Each further term begins with a bracket $[C_i,\gradF]$ followed by
adjoints from $\hfr_a$. Applying the derivation $\Delta$ to a
monomial in $C_i$ raises the index of one letter $M_j$ by one.
Thus each resulting monomial contains at most one $M_a$.
Its evaluation lies in $W=\hfr_a(0)$. Hence $\gradF$ and $B$ are
tangent to $S$, and so are all their brackets. This contradicts
full Lie rank when $R_a<r$.
\end{proof}

\subsection{Recovering the entire table}

For spanning we need only a frame. For comparison we must also
recover the drift in this frame. In $UF=G$ from \eqref{eq:pull},
the field $f_0$ on the right contributes one drift occurrence
beyond those in the frame columns.

\begin{proof}[Proof of Theorem~\ref{thm:drift}]
If $E(X_1)=0$, then all data vanish identically. Otherwise, we
recover first the subspace filtration, then the truncated drift
$F^{[k]}$, and finally exhibit examples attaining the stated bounds.

\head{Step 1. Spanning}
Assume $d\ge2$. By Lemma~\ref{lem:growth},
$R_{d-1}\ge\min(r,d-1)$ in the graded system. If $R_{d-1}<r$,
then $r=d$ and the single missing direction can be obtained with
at most one $M_{d-1}$. All other indices are at most $d-2$.
A monomial of input degree $p$ in this list therefore has drift
degree at most $(p-1)(d-2)+(d-1)=p(d-2)+1$.

Only $p\le k$ can contribute, since a field of degree $-p$
evaluates solely in the block of weight $p$. Projecting onto
each block and lifting successively gives the spanning bound
for every $\mathcal F_j$, $j\le k$. In dimension one the nonzero
input already spans the space.

\head{Step 2. Comparison}
Suppose two $d$-dimensional systems agree for all $1\le p\le k$ and
$n\le p(d-1)+1$. By Step~1 we may use a common frame for both systems
in which each chosen $b_i$ is a Lie monomial in $M_0,\ldots,M_{d-1}$,
with $X_1$ included last. A column of weight $w_i\le k$ then uses at
most $w_i(d-1)$ drift occurrences. In \eqref{eq:pull}, the
coefficients of $G$ and $U_i$ needed at input order $p\le k$ use at
most $p(d-1)+1$ and $p(d-1)$ drifts, respectively. Hence both systems
yield the same polynomial $F^{[k]}$, and Lemma~\ref{lem:normal}
implies agreement at every drift degree.

\head{Step 3. Sharpness}
For $p=1$ take the chain
\[
 \dot y_1=u,\qquad \dot y_i=y_{i-1}\quad(2\le i\le d).
\]
Its last direction first appears in $E(M_{d-1})$. Adding
$c y_d$ with $c\ne0$ to the last equation first changes $E(M_d)$.

For $p\ge2$ we add $c y_d^p$ instead. On a coordinate function,
a word with $q$ inputs and $l$ uses of the nonlinear drift term
gives terms of ordinary degree $1-q+l(p-1)$. A change in the value
at zero requires $l\ge1$ and degree zero. Thus no lower positive
input order changes and, for $q=p$, we must have $l=1$.
It takes $p(d-1)$ linear drift derivatives to turn the $p$
copies of $y_d$ into $y_1$ before the input derivatives remove
them. At drift count $p(d-1)+1$ we obtain
\[
 E\big(\ad_{M_{d-1}}^{p-1}M_d\big)=c\,p!\,e_d ,
\]
since $f_{M_i}=\partial_{y_{i+1}}$ for $i<d$ and
$f_{M_d}=cp y_d^{p-1}\partial_{y_d}$. For $d=1$ the same
argument applies to $\dot y_1=u+c y_1^p$.

Finally, for $p\ge2$ and $d\ge2$, we take a chain of length $d-1$
and append $\dot y_d=y_{d-1}^p$. The same count gives the first
possible contribution to the last direction at $p(d-2)+1$ drifts.
The bracket $\ad_{M_{d-2}}^{p-1}M_{d-1}$ attains it, proving
sharpness of the spanning bound.
\end{proof}

\subsection{Compatibility of prescribed evaluations}

Theorem~\ref{thm:drift} compares two realizable tables. We next
allow a table whose realizability is unknown. For a prescribed real
linear map $e$ on
\[
          \Lfr_{\le k}^{\,\mathrm{in}}
            =\R X_0\oplus\bigoplus_{1\le j\le k} S_j
\]
with values in $\R^d$, write $K_i(e)=\ker e\cap
\Lfr_{\le i}^{\,\mathrm{in}}$ for $0\le i\le k$.
The relations in these kernels may mix input orders.

\begin{theorem}\label{thm:compatibility}
The map $e$ is the evaluation of a system \eqref{eq:system} if and
only if
\begin{equation}\label{eq:compatibility}
     e(X_0)=0,\qquad [K_i(e),K_j(e)]\subset K_{i+j}(e)
                                  \qquad (i+j\le k).
\end{equation}
Whenever a realization exists there is one in the same dimension
with constant input field and polynomial drift of ordinary degree
at most $k$.
\end{theorem}
\begin{proof}
\head{Necessity}
We have $e(X_0)=0$ by the equilibrium assumption. The bracket
of two fields vanishing at the origin vanishes there, which gives
the inclusions in \eqref{eq:compatibility} for $i+j\le k$.

\head{Sufficiency}
If $e(X_1)=0$, induction on bracket trees using
\eqref{eq:compatibility} gives $e=0$, realized by zero fields.
Otherwise choose a frame $b_1,\ldots,b_r$ of Lie elements for the
image of $e$ as in Section~\ref{subsec:chart}, ending with $X_1$,
of respective weights $w_i$. For this proof we work in the $r$
image coordinates. We will construct the fields by ordering
products, then evaluating their action on polynomials.

\head{Step 1. Ordering products}
We extend bases of the subspaces $K_i(e)$ successively as $i$
increases, assigning weight $i$ to each newly chosen basis element.
Together with the frame elements $b_1,\ldots,b_r$, these form a
filtered basis through order $k$, which we extend to all of $\Lfr$
using homogeneous elements of higher input orders. We order all
kernel elements before the frame elements, keeping the frame in its
given order.

In the enveloping algebra, here the free associative algebra, the
ordered products form a basis and sorting does not increase the
total weight. For clarity, the rule $ab=ba+[a,b]$ on inversions
terminates by induction on the number of factors and then the
number of inversions. The bracket term has weight at most the sum
of the two weights. Disjoint exchanges commute, and the discrepancy
from sorting an overlapping triple $a>b>c$ reduces in shorter
products to
$[[a,b],c]+[[b,c],a]+[[c,a],b]=0$. Induction therefore gives
a unique ordered expression. The reduction annihilates the
defining relations of the enveloping algebra in every surrounding
product and fixes the ordered products, proving independence.

Through weight $k$, let $\Pi$ discard ordered products containing
a kernel factor and retain the frame products
$b^\gamma=b_1^{\gamma_1}\cdots b_r^{\gamma_r}$.
If $\Pi(P)=0$, then $\Pi(PQ)=0$ whenever the two weight bounds
sum to at most $k$. Indeed, every ordered summand of $P$ starts
with a kernel factor. We first sort everything to its right.
The first factor then has to pass only other kernel factors.
Their brackets remain in the kernel by \eqref{eq:compatibility}.

\head{Step 2. Derivations}
We pair each frame product $b^\gamma$ with a polynomial $g$ by
$\langle b^\gamma,g\rangle=\partial^\gamma g(0)$. For any Lie element
$v$ of filtered weight at most $a$, define the operator $D_v$ by
\begin{equation}\label{eq:derive}
       \langle b^\gamma,D_v g\rangle
              =\langle\Pi(b^\gamma v),g\rangle,\qquad
                       w\cdot\gamma\le k-a .
\end{equation}
The same rule at any smaller cutoff $l$ maps polynomials truncated
through weight $l$ to polynomials truncated through weight $l-a$
for $a\le l\le k$. Step~1 gives
$\Pi(\Pi(P)v)=\Pi(Pv)$ within the allowed weights. Hence composition
$D_vD_{v'}$ corresponds to right multiplication by $vv'$ and
commutators represent Lie brackets.

For the product rule we use the substitution
$b\mapsto b\otimes1+1\otimes b$ on Lie elements, extended
multiplicatively in order. It respects Lie brackets and hence
defines an algebra homomorphism. On an ordered product containing
a kernel factor, each summand has a kernel factor on at least one
side and both sides remain ordered. Applying $\Pi$ on both sides
therefore gives zero. On a frame product we obtain the binomial
formula dual to differentiation of $gh$. In the expansion for
$b^\gamma v$ in \eqref{eq:derive}, the last factor $v$ acts on
exactly one side. Thus $D_v(gh)=(D_vg)h+g(D_vh)$ through the
specified weight.

\head{Step 3. Realization}
As $X_1$ is the last frame element, $D_{X_1}=\partial_{y_r}$
in the allowed weights. Put $F_i=D_{X_0}y_i$ through weight $k$.
By Step~1 these polynomials have no terms of weight less than
$w_i$. Their ordinary degrees are at most $k$ since every frame
weight is positive. By the product rule the polynomial drift $F$
and the constant input field act by the two prescribed derivations
in all required weights.

For $v\in\Lfr_{\le k}^{\,\mathrm{in}}$, evaluating $D_v y_i$
at zero gives $\langle\Pi(v),y_i\rangle$, the $i$th coordinate
of $e(v)$ in the frame. Appending zero fields in the unused
coordinates and applying the linear frame map gives the required
realization in $\R^d$.
\end{proof}

For a \emph{finite} prescription of all values in the comparison
range of Theorem~\ref{thm:drift}, realizability can be tested by
linear algebra and polynomial operations. We form matrices $W$ and
$P$ whose corresponding columns are the word expansions of the
listed Lie elements and their prescribed values. We require
$\ker W\subseteq\ker P$ so the assignments define a linear map
$e$ on their span, and set $e(X_0)=0$. If $e(X_1)=0$, we accept
exactly the zero table.

Otherwise we select successive frame columns from the spanning
range as in Section~\ref{subsec:chart}, completing with coordinate
vectors if needed. To compute a candidate $F^{[k]}$, we use
\eqref{eq:pull} within the drift bounds of Step~2 in the proof
of Theorem~\ref{thm:drift}. In $F=G-(U-I)F$ we keep $G$ through
weight $k$ and column $i$ of $U-I$ only through weight $k-w_i$,
setting unretained coefficients to zero. The ordinary-degree
recursion thus gives a candidate even for inconsistent data.
We compare its evaluations with \emph{every} supplied entry in
the original frame.

Every realizable table passes by Lemma~\ref{lem:normal} and the
proof of Theorem~\ref{thm:drift}. Passing gives a realization
and determines the continuation in drift degree uniquely through
order $k$. Rational entries can be tested and realized over $\Q$.
For an infinite prescription the additional entries must still
agree with that continuation.

\subsection{Independent values at the next input order}
\label{sub:independent}

The condition \eqref{eq:compatibility} concerns the whole prescribed
table. When all earlier orders are fixed, the remaining freedom at
one new order has a simpler description. It is important here to
fix the linearized drift on the entire space, since the earlier
values only determine its restriction to their span.

Fix realizable data through $k\ge1$ with $E(X_1)\ne0$, set $s=k+1$
and use the chart of Lemma~\ref{lem:normal}. The $r=\dim\mathcal F_k$
old coordinates have weights $w_i\le k$ and the remaining ones
have weight $s$. Write $Y$ for the old coordinates and
$\mathcal H_j$ for their scalar polynomials homogeneous of weight
$j$. Let $A$ be any linear extension of
$E(b)\mapsto E(\Delta b)$ from $\mathcal F_k$, expressed in this
frame. All evaluations in this subsection use frame coordinates.
Let $F_A$ be $F^{[k]}$ with the missing linear columns of
$A$ inserted. In their respective charts, the realizations with this
linearization all have drift of the form
\begin{equation}\label{eq:layerform}
         F_A+H(Y)+\text{terms of weight greater than }s,\qquad
                       H\in\mathcal H_s\otimes\R^d .
\end{equation}
Indeed the only weight-$s$ terms involving the additional coordinates
are linear. Conversely all such choices with convergent series
preserve the data through $k$. Write $E_A$ for evaluation with
drift $F_A$ and constant input $e$.

\begin{theorem}\label{thm:freevalues}
There are Lie polynomials $q_1,\ldots,q_m\in S_s$, depending only
on the old graded system and its frame, where
\begin{equation}\label{eq:freecount}
        m=\dim\mathcal H_{s-1}
               =[t^{s-1}]\prod_{i=1}^r(1-t^{w_i})^{-1},
\end{equation}
such that the vectors $(E-E_A)(q_i)$ can be prescribed arbitrarily
and independently in $\R^d$. They determine the entire difference
on $S_s$ linearly. Every choice is realized in dimension $d$ by
a polynomial drift of ordinary degree at most $s$. The construction
is rational for rational data, $A$ and prescribed vectors.
\end{theorem}

For example, let $d_i=\dim\mathcal F_i-\dim\mathcal F_{i-1}$.
At order four the number of independent vectors is
$\binom{d_1+2}{3}+d_1d_2+d_3$. For a controllable realization
$d_2=0$ by Proposition~\ref{prop:quadratic}. This count concerns an
entire input order with its lower data fixed. The dimensions in
Theorem~\ref{thm:counts} concern individual bidegrees in the free
algebra.

\begin{proof}
We identify the difference of evaluations with a linear integral,
construct a basis of scalar polynomials for these integrals, and
extract the required Lie elements.

\head{Step 1. Realization of a difference by an integral}
Let $Y(t;v)$ solve \eqref{eq:graded} on the old coordinates.
For input $\theta v$, the coefficient of $\theta^s$ in the
endpoint for \eqref{eq:layerform}, minus the corresponding
coefficient for $F_A$, is
\begin{equation}\label{eq:integralH}
    \mathcal I_H(T,v)=\int_0^T e^{(T-t)A} H(Y(t;v))\dd t .
\end{equation}
All lower coefficients of the difference vanish. Indeed, in a
coordinate of weight $j$ the leading possible term is $\theta^j$
times its graded value, by \eqref{eq:approx} and dilation. Terms
above weight $s$ are $O(|\theta|^{s+1})$. The difference equation
therefore has forcing $\theta^s H(Y)+O(|\theta|^{s+1})$ and
linear part $A+O(|\theta|)$ on any fixed short interval.
This proves \eqref{eq:integralH}.

More generally, append to the graded equation an auxiliary block
in a real finite-dimensional space $U$,
\begin{equation}\label{eq:auxiliary}
                 \dot Z=MZ+H(Y),\qquad Z(0)=0,
\end{equation}
where $M$ is any endomorphism of $U$ and $H\in\mathcal H_s\otimes U$.
Assign $Z$ weight $s$. Denote vertical bracket evaluation by $E_H^Z$.
For $M=A$ and $U=\R^d$, we claim that $E_H^Z=E-E_A$ on $S_s$.
To see this, we use a control constant on finitely many segments,
with independent values $v_i$. Differentiating the endpoint once
in each segment length at zero gives the chronological product
of the derivations for the drift plus $\theta v_i$ times the input.
Taking the coefficient of a product of $s$ distinct $v_i$ selects
the word with input letters at exactly those positions.

The coefficients agree by \eqref{eq:integralH}, since the vertical
solution of \eqref{eq:auxiliary} scales exactly by $\theta^s$.
The flows are analytic in the segment lengths near zero, so the
identity for positive lengths suffices. Taking Lie combinations
proves the claim.

\head{Step 2. Linear functionals on the forcing polynomials}
On polynomials in the old variables let $D$ be the derivation of
$\gradF$ and $B=\partial_x$ the input derivation. On $\mathcal H_j$
the ordered products of the $r$ old frame brackets of total weight
$j$, applied at zero, give a basis of $\mathcal H_j^*$. Indeed a
product with multiplicities $\gamma$ has top differential part
$\partial^\gamma$ at zero, since the graded frame evaluations
are the coordinate vectors. All other terms have smaller ordinary
differential order. Pairing with the monomials of weight $j$
therefore gives a triangular matrix with diagonal $\gamma!$.

Let $\eta_i$, $1\le i\le m$, be this basis at $j=s-1$.
The rows
\[
                   c_{ia}=\eta_i B D^a|_{\mathcal H_s},
                             \qquad a\ge0,
\]
span $\mathcal H_s^*$. Indeed, if they all annihilate a polynomial
$h$ then $BD^a h=0$ for all $a$. Every word containing the input
annihilates $h$ by its rightmost input. Since the bracket fields
of the frame span near zero, $h$ is constant, hence zero.
The rows at $a=0$ are independent because differentiation in
$x$ maps $\mathcal H_s$ onto $\mathcal H_{s-1}$.

We process the rows in increasing $a$, breaking ties by increasing
$i$, and retain each row independent of its predecessors. Let $l_i$
be the first $a$ discarded for $i$. Multiplying the first relation
on the right by powers of $D$ expresses each later row in that
chain in terms of earlier rows in the total order. Thus $l_i\ge1$
and the retained basis consists of the $c_{ia}$ with $a<l_i$.
Define $h_i\in\mathcal H_s$ by
\begin{equation}\label{eq:duals}
          c_{ja}h_i=\mathbf1_{\{j=i,\ a=l_i-1\}}
                                \qquad (0\le a<l_j).
\end{equation}

\head{Step 3. Lie elements dual to the chosen polynomials}
Let $P_i$ be the ordered frame product defining $\eta_i$, followed on
the right by $X_1$. Extending $\Delta$ to associative products as a
derivation via $\Delta P=PX_0-X_0P$, we see that $\Delta^a P_i$ is a
linear combination of products of positive-input Lie polynomials. For
any such combination $P$ of input order $s$, write $c(P)$ for its
action at zero on $\mathcal H_s$ and $\sigma(P)$ for its action at
zero on the coordinate $Z$ of \eqref{eq:auxiliary}. Since the
leftmost drift vanishes at zero and the rightmost drift sends $Z$ to
$MZ+H(Y)$, we obtain
\begin{align}
 c(\Delta P)&=c(P)D,&
 \sigma(\Delta P)&=M\sigma(P)+c(P)H,\nonumber\\
 c(P_i)&=c_{i0},&\sigma(P_i)&=0.                         \label{eq:lastslot}
\end{align}
In the last identity $\sigma(P_i)=0$ because the input derivation
annihilates $Z$.

From $\Delta^{l_i}P_i$, we subtract the linear combination of earlier
retained products corresponding to the linear dependence defining
$c_{i l_i}$, obtaining an element $Q_i$ with $c(Q_i)=0$. For
$H=\sum_j h_j z_j$ with arbitrary vectors $z_j\in U$, identities
\eqref{eq:duals} and \eqref{eq:lastslot} yield
$\sigma(\Delta^a P_j)=0$ for $0\le a<l_j$ and
$\sigma(\Delta^{l_j}P_j)=z_j$, so $\sigma(Q_i)=z_i$.

To replace $Q_i$ by a Lie element, we split each factor of input
order less than $s$ into a linear combination of frame elements
of that order and a factor with zero graded value. We place
zero-valued factors first and keep the frame factors in their
fixed order, commuting adjacent factors at the cost of a bracket
as in Theorem~\ref{thm:compatibility}.

A term starting with such a zero-valued factor has both actions
zero, since this factor has zero vertical evaluation by its order.
A single Lie factor of order $s$ has zero horizontal action at the
origin. The remaining ordered frame products have independent
horizontal actions by Step~2, so $c(Q_i)=0$ implies that all their
coefficients vanish. The sum $q_i\in S_s$ of the single Lie
factors therefore satisfies $E_H^Z(q_i)=\sigma(Q_i)$ for every
$H,M$. These reductions use only the old graded evaluations.

\head{Step 4. The kernel}
Every $H$ has a unique decomposition
\begin{equation}\label{eq:decomposition}
      H=\sum_i h_i E_H^Z(q_i)+DV-MV,\qquad
         V\in\mathcal H_s\otimes U,\quad BV=0 ,
\end{equation}
where $D$ acts componentwise. Indeed, replacing $Z$ by $Z+V(Y)$
adds $DV-MV$ to the forcing and preserves the input. The coordinate
change has identity derivative at the origin, since all old weights
are less than $s$. Thus these additions leave all bracket values
unchanged. The map $V\mapsto DV-MV$ on $BV=0$ is injective, since
$DV=MV$ gives $BD^aV=0$ for all $a$ and Step~2 then gives $V=0$.
The image has dimension $(\dim\mathcal H_s-m)\dim U$ by
surjectivity of $B$. By Step~3 this is exactly the dimension of
the kernel of $H\mapsto(E_H^Z(q_i))_i$. This proves
\eqref{eq:decomposition}.

Taking $M=A$, Step~1 now proves the assertion for the actual data.
One may take $H=\sum h_i z_i$ and discard all higher terms in
\eqref{eq:layerform}. The chart frame matrix converts the result to
the original tangent coordinates. All constructions use only
linear algebra and polynomial operations, giving rational choices
in the stated case.
\end{proof}

\section{Controllability of the graded system}\label{sec:graded}

Assume $\mathcal F_p=\R^d$ and use the full frame of
Lemma~\ref{lem:normal}. In \eqref{eq:graded}, controls returning
the lower coordinates to zero can be concatenated. Their
contributions to the next block are transported by matrix
exponentials. This gives an exact criterion for the graded system
and a sufficient condition in the presence of higher-weight terms.
We then return to the setting of Theorem~\ref{thm:freevalues}
to recover its independent vectors by scalar controls.

\subsection{Regular controls and returns to zero}

For an endpoint map at a fixed time, regularity means surjectivity of
the differential on smooth compactly supported variations. A regular
control with endpoint zero will be called a regular loop.

\begin{lemma}\label{lem:return}
Every projection of \eqref{eq:graded} onto an initial set of weights
admits a regular control in $\cc(0,T)$ for every $T>0$. If that
projection is \ST, it admits a regular loop in $\cc(0,T)$. In that
case, any initial state of the projection can be steered to zero
in time $T$ by a smooth compactly supported control without a
prescribed norm bound.
\end{lemma}
\begin{proof}
We use $v_*(t/T)$ from \eqref{eq:digits}. Let $\gamma$ be the
trajectory and $P(t)$ the derivative of its flow with respect to
the initial state at zero. This matrix is invertible. The endpoint
differential, pulled back by $P(T)^{-1}$, has columns $P(t)^{-1}B$.
For any field $W$ we have almost everywhere
\[
 \frac{d}{dt}\big(P(t)^{-1}W(\gamma(t))\big)
       =P(t)^{-1}[\gradF+v_*(t/T)B,W](\gamma(t)).
\]
Let $\ell$ annihilate the pulled-back differential. By continuity,
$\ell P(t)^{-1}W(\gamma(t))=0$ for all $t$ when $W=B$. Whenever
this identity holds for $W$, we differentiate it and approach
each jump of $v_*(t/T)$ from both sides through times when the
derivative formula holds. As in Lemma~\ref{lem:regular}, the two
limits give the identity at each jump for both $[\gradF,W]$ and
$[B,W]$. By density and continuity it holds everywhere for both
fields.

Iterating from $B$ and evaluating at $t=0$ shows that $\ell$
vanishes on the full Lie rank space. Thus the differential is
onto. A finite list of variations in $\cc(0,T)$ already gives full
rank. By continuous dependence of the state and variational
equations, sufficiently close $L^1$ approximations of $v_*(t/T)$
in $\cc(0,T)$ preserve this rank.

To obtain a loop under \ST, we start at zero with a regular
control of duration $T/2$ for the reversed fields $-\gradF,-B$.
They have the same rank property. Multiplying the control by
$s>0$ dilates the endpoint by $D_s$ and preserves regularity.
Running this control backwards under the original fields carries
that endpoint back to zero. This return is regular at its initial
state. Indeed, differentiating the identity between a flow and
its inverse relates the two control differentials by an invertible
matrix and time reversal.

For small $s$ the intermediate point is reachable from zero in time
$T/2$ by \ST. We approximate this first control in $L^1$ by smooth
compactly supported controls. On the regular second segment the
inverse function theorem corrects the resulting small endpoint
error, and regularity persists. This gives the required loop.

Taking the initial state as a parameter, the same theorem gives a
return from all sufficiently small initial states in time $T$.
For an arbitrary initial state we apply this to its image under
$D_s$ for small $s>0$ and divide the resulting control by $s$.
\end{proof}

\subsection{A cone test with drift transport}

For every nonempty block $j$, of dimension $d_j$, let
\begin{equation}\label{eq:cone}
 \Kc_j(T)=\{Y_j(T;v):v\in\cc(0,T),\ Y_{<j}(T;v)=0\}.
\end{equation}
Here $Y$ solves \eqref{eq:graded}. For $j>1$ the values in this set
are integrals of $e^{(T-t)A_j}N_j(Y_{<j}(t))$.
The set is closed under positive scaling, but two returns made on
successive intervals contribute with different linear transports.

\begin{theorem}\label{thm:cone}
The graded system is \ST\ if and only if for every nonempty even
block $j$ and every sufficiently small $T>0$,
\begin{equation}\label{eq:polar}
 \{\ell\in(\R^{d_j})^*: \ell z\ge0\ \text{for all }z\in\Kc_j(T)\}
                                                       =\{0\}.
\end{equation}
If \eqref{eq:polar} holds, every analytic system with this graded
system is \ST.
\end{theorem}
\begin{proof}
\head{Necessity}
By Lemma~\ref{lem:return}, the full graded system admits a regular
loop in time $T$. Varying its control covers a neighborhood of
zero in $\R^d$, in particular a neighborhood in block $j$ with
all lower coordinates zero. This implies \eqref{eq:polar}.

\head{Sufficiency for the graded system}
We construct a regular loop at each sufficiently short time by
induction over the nonempty blocks. Fix $j$ and assume that the
projection onto all lower blocks is \ST, with the empty projection
allowed. Let $\mathcal O_j(t)$ be the set of values in
\eqref{eq:cone} attained by controls regular for the projection
through $j$. This set is open by the inverse function theorem.
It is nonempty because a regular first segment can be followed
by a fixed return of the lower blocks using Lemma~\ref{lem:return}.
The latter flow has invertible differential in its initial state.

Moreover, $\Kc_j(t)\subset\overline{\mathcal O_j(t)}$.
Indeed, any control in \eqref{eq:cone} vanishes on a terminal
interval. The lower blocks vanish throughout that interval by
backward uniqueness. We insert there a regular control closing
the lower blocks, scaled by a small positive amplitude. The
initial value in block $j$ contributes only an additive linear
transport. The inserted segment therefore gives regularity, and
the endpoint change tends to zero with its amplitude.

For sufficiently small $t$, no nonzero linear functional is
nonnegative on $\mathcal O_j(t)$. For even $j$ this follows from
the closure inclusion and \eqref{eq:polar}. For odd $j$ it follows
from openness and symmetry under $v\mapsto-v$. By separation, zero
is in the interior of the convex hull of $\mathcal O_j(t)$.
The same holds for $e^{sA_j}\mathcal O_j(t)$ for every $s\in\R$,
since this linear transport is invertible.

Put $h=d_j$ and divide $[0,T]$ into $h+1$ intervals of length
$t=T/(h+1)$. Let $s_i=T-it$ for $1\le i\le h+1$.
By B\'ar\'any's colorful Carath\'eodory theorem
\cite[p.~141]{Barany}, a point in the convex hull of each of
$h+1$ sets in $\R^h$ belongs to the convex hull of a selection
of one point from each set. We apply this at zero to the sets
$e^{s_i A_j}\mathcal O_j(t)$, taking finite subsets witnessing
the convex combinations. We obtain
\begin{equation}\label{eq:colored}
  z_i\in\mathcal O_j(t),\qquad
  \lambda_i\ge0,\qquad \sum_i\lambda_i=1,\qquad
  \sum_i\lambda_i e^{s_i A_j} z_i=0 .
\end{equation}
On interval $i$ we multiply the control attaining $z_i$ by
$\lambda_i^{1/j}$. Each segment closes the lower blocks. The last
sum in \eqref{eq:colored} is the resulting final value in block
$j$, so that block also returns to zero.

At least one $\lambda_i$ is positive. That segment is still
regular. Earlier segments leave only a transported initial value
in block $j$, and later ones act by invertible flow differentials.
Hence the concatenation is a regular loop. Scaling it down puts
its $\|\cdot\|_m$ norm strictly below any positive budget at the
same time. Varying this loop covers a neighborhood of zero for
every sufficiently short $T$. Waiting at zero first gives every
longer time. Thus the projection through $j$ is \ST, completing
the induction.

\head{Transfer to the analytic system}
On a fixed sufficiently short interval we take a regular loop of
the full graded system. We choose $d$ smooth compactly supported
variations whose images under the endpoint differential form a
basis of $\R^d$. Under $y=D_sY$ and $u=sv$, the fields of the
analytic system converge in $C^1$ to those of \eqref{eq:graded}
on a compact neighborhood of the graded trajectories. Continuous
dependence for the state and variational equations gives uniform
convergence of the endpoint and its first parameter derivatives
near the loop.

The contraction argument in Lemma~\ref{lem:regular} therefore gives
an open ball about zero in rescaled coordinates for every small
$s>0$. The original control norms are $O_m(s)$. Undoing the
dilation and the local chart preserves a neighborhood of zero.
We choose the short interval within the requested time and wait
at zero first.
\end{proof}

In particular, a graded system with only odd weights is \ST.

\subsection{Recovering the next evaluations by scalar controls}

We return to the old graded system on $r$ variables, allowing
$r<d$. The independent vectors in Theorem~\ref{thm:freevalues} can be
recovered from differences of the integrals
\eqref{eq:integralH}. A difference is useful here because
$DV-AV$ in \eqref{eq:decomposition} contributes $V(Y(T))$,
which depends only on the lower endpoint.

\begin{proposition}\label{prop:read}
In the setting of Theorem~\ref{thm:freevalues}, for every $T>0$
there exist $v_0,v_1,\ldots,v_m\in\cc(0,T)$ and $\epsilon>0$
such that, simultaneously for all $H$ in \eqref{eq:layerform},
\begin{align}
           Y(T;v_i)&=Y(T;v_0),\nonumber\\
 \mathcal I_H(T,v_i)-\mathcal I_H(T,v_0)
                 &=\epsilon(E-E_A)(q_i) \qquad(1\le i\le m).
                                                          \label{eq:read}
\end{align}
The controls may meet any given positive norm budget at any
prescribed regularity, with a corresponding $\epsilon$. If the
old graded system is \ST, their common old endpoint can be zero.
\end{proposition}
\begin{proof}
Let $\mu$ be the minimal polynomial of $A$ and
$U_0=\R[t]/(\mu)$. Append $m$ blocks of weight $s$ to the old
graded equation, each starting at zero, with
\[
                 \dot W_i=t W_i+h_i(Y)\,1,\qquad W_i\in U_0.
\]
Here $t$ acts by multiplication in the quotient and $1$ denotes
the class of the constant polynomial. The combined equation has
full Lie rank. Indeed Step~3 of Theorem~\ref{thm:freevalues}
gives the pure vertical value $1$ in block $i$ and zero in the
other blocks for $q_i$. The values of $\Delta^a q_i$ for
$0\le a<\deg\mu$ give the basis $t^a$ of that block, and
the old frame values supply the horizontal space.

By Lemma~\ref{lem:return} choose a regular $v_0\in\cc(0,T)$
for the combined system. If the old system is \ST\ and we want
$Y(T;v_0)=0$, use a regular segment on the first half and apply
the same lemma to return the old variables on the second half.
The differential of this fixed continuation with respect to the
intermediate state is invertible, so $v_0$ is still regular.

Choose a finite-dimensional subspace $V_0\subset\cc(0,T)$ on which
the combined endpoint differential at $v_0$ is an isomorphism onto
$\R^r\times U_0^m$. By the inverse function theorem applied on
$v_0+V_0$, the image contains an open neighborhood of the endpoint
of $v_0$. For a single sufficiently small $\epsilon>0$, each of
the $m$ points obtained by adding $\epsilon\,1$ to a single block
$W_i(T;v_0)$ and leaving all other coordinates fixed lies in that
neighborhood. Choose $v_i\in v_0+V_0$ attaining the $i$th point.
These choices are independent of $H$.

For each $H$, evaluate the polynomial class $W_i(T)$ at the
matrix $A$. Integration of \eqref{eq:decomposition} gives
\[
     \mathcal I_H(T,v)=V(Y(T;v))+\sum_i W_i(T;v)(A)\,(E-E_A)(q_i).
\]
Taking differences proves \eqref{eq:read}. Scaling all controls
by a common factor $\delta>0$ preserves equality of the old
endpoints and multiplies all differences by $\delta^s$. This
gives the required budgets.
\end{proof}

For a single control $v$,
$\mathcal I_H(T,v)\in\R^d$ is the difference of the order-$s$
amplitude coefficients for the drift in \eqref{eq:layerform}
and for $F_A$, by \eqref{eq:integralH}.
In \eqref{eq:read} we subtract two such observations at a common
old endpoint. Recovering $m$ arbitrary vectors in $\R^d$ requires
at least $m$ linear observations with values in $\R^d$ by dimension.

For $M=A$ and $U=\R^d$, the auxiliary block \eqref{eq:auxiliary}
has endpoint $Z(T;v)=\mathcal I_H(T,v)$. If the common old endpoint
is zero, both $Z(T;v_i)$ and $Z(T;v_0)$ belong to the return set
$\Kc_s(T)$ defined by \eqref{eq:cone} for this block. Their difference
in \eqref{eq:read} need not belong to $\Kc_s(T)$.

\section{Finite tests for the full analytic problem}\label{sec:fulltests}

Knowing the independent evaluations at one more order still
leaves the question of how many orders to examine. If the polar
condition \eqref{eq:polar} fails, terms discarded by dilation may
decide controllability. Our tests use finitely many coefficients
at each stage and allow unbounded orders for a given analytic
system. For fixed finite data we also ask separately whether some
realization is \ST\ and whether every realization is \ST.

\subsection{Regular loops for analytic systems}

We first remove the homogeneity assumption from the local part of
Lemma~\ref{lem:return}. This will give strict inequalities that
can be detected by a finite Taylor polynomial.

\begin{lemma}\label{lem:true-loop}
If \eqref{eq:system} is \ST, then $\mathcal F_k=\R^d$ for some
finite $k$. For every $m,T,\rho$ as in Definition~\ref{def:stlc},
it has a regular loop in $\cc(0,T)$ of norm $\|\cdot\|_m<\rho$.
\end{lemma}
\begin{proof}
The increasing sequence of subspaces $\mathcal F_k$ eventually
equals its union. Suppose this union is proper. The case
$f_1(0)=0$ is immediate, so we may choose a frame for the union
and a complement as in \eqref{eq:chart}. On the coordinate plane
where the complementary coordinates vanish, every complementary
row of $G$ in \eqref{eq:pull} vanishes identically. Indeed all
Taylor coefficients on that plane come from Lie evaluations in
the union, and the fields are analytic. The same vanishing holds
in the frame columns of $U$.

Since $U(0)=I$, the complementary diagonal block is invertible
near zero. Thus $UF=G$ implies that the drift is tangent to the
plane, as is the constant input. Small controls on a short
interval cannot leave this plane, contradicting \ST.
Hence $\mathcal F_k=\R^d$ for some finite $k$.

To construct a loop, we fix a short duration $s<T$ and consider
the reversed fields $-f_0,-f_1$ starting at zero on an interval
of length $s/2$. A small nonzero multiple of the control in
\eqref{eq:digits}, rescaled in time, is regular by the argument
of Lemma~\ref{lem:return}. Here we use the input field along the
trajectory in place of $B$. The iterated adjoints of the input
span the positive input ideal, whose values have full rank.

Smooth approximation in $L^1$ with a common amplitude bound
preserves a nonzero determinant on $d$ fixed smooth variations.
For the resulting $v\in\cc(0,s/2)$ the determinant at $av$
is analytic in $a$ near $[0,1]$, by Picard iteration of the
state and variational equations in a small complex neighborhood
for short $s$. Since the determinant is nonzero at $a=1$, it is
nonzero for arbitrarily small $a>0$. Thus both the norm of $av$
and its endpoint can be made arbitrarily small.

By \ST\ at order $m+1$, time $s/2$ and budget $\rho/4$, a
neighborhood of zero is reachable. We choose $a$ as above with
$\|av\|_m<\rho/4$ and endpoint in this neighborhood.
Reversing this segment gives a regular return from that point,
as in Lemma~\ref{lem:return}. For the first half we take a control
reaching the point with the indicated budget.

Zero extension of this first control is justified by the zero
traces. Slight compression into $(0,s/2)$ followed by mollification
gives smooth compactly supported approximations in $L^1$ with
arbitrarily little increase in the order $m$ norm. On the regular
second segment we use the inverse function theorem to correct
the small endpoint error. Both segments can be kept strictly
below $\rho/2$ in $\|\cdot\|_m$, so the concatenation has norm
less than $\rho$. Initial waiting gives duration $T$.
\end{proof}

\subsection{Polynomial inequalities on a finite number of coefficients}

Use a chart \eqref{eq:chartdyn} with constant input $e$. Write
$\mathsf B_b$ for the set of drifts $F$ with zero constant term
and every Taylor coefficient of ordinary degree $l$ bounded in
absolute value by $b^{l+1}$, for an integer $b\ge1$. Every
analytic drift germ with $F(0)=0$ lies in some such box. These
boxes are compact in the topology of coefficientwise convergence.
For the tests in this section we
use the maximum norm and its induced matrix norm.

\begin{construction}\label{con:tests}
For integers $b,h\ge1$, take
\[
    T=(256 d b^2 h)^{-1},\qquad
    N\ge h,\qquad 2^N\ge16(1+d^2).
\]
For each such integer $N$, take the finite list of \emph{all} pairs
$(v,B)$ satisfying the restrictions below. Write
\[
   v(s,w)=v_0(s)+\sum_{i=1}^d w_i v_i(s),\qquad
                 B\in\Q^{d\times d},\qquad w\in[-1,1]^d .
\]
For every $0\le i\le d$,
$v_i\in\Q[s]$ has degree at most $N$ and is divisible by
$s^h(1-s)^h$. Every coefficient of these polynomials and every
entry of $B$, in lowest terms, has numerator of absolute value
at most $2^N$ and positive denominator at most $2^N$. We require
\begin{equation}\label{eq:budget}
   \sum_{a=0}^h T^{-a}
       \sup_{s\in[0,1],\,w\in[-1,1]^d}|\partial_s^a v(s,w)|
                  \le 1/(2h),\qquad \|B\|\le2^N .
\end{equation}
For such a pair let $P_N(w)$ be the expansion through degree $N$
in $\theta$ of $y(1)$, evaluated at $\theta=1$, for
\begin{equation}\label{eq:time}
       y'=\theta T(F(y)+e v(s,w)),\qquad y(0)=0,\quad 0\le s\le1 .
\end{equation}
This is a polynomial calculation. Starting with zero, the coefficient
of degree $a$ is the integral from $0$ to $s$ of the coefficient
of degree $a-1$ in $T(F(y)+e v)$. Only the coefficients of $F$
through ordinary degree $N-1$ enter.

Let $\mathsf U_{b,h,N}$ consist of the drifts for which at least
one pair on this list satisfies
\begin{equation}\label{eq:open}
       \max\left\{\|BP_N(0)\|,
       \sup_{w\in[-1,1]^d}\|I-B D_wP_N(w)\|\right\}<1/4 .
\end{equation}
Define $\mathsf C_{b,h,N}$ by replacing $<1/4$ by $\le1/8$.
For inadmissible $N$ both sets are empty.
\end{construction}

These are respectively open and closed conditions on finitely
many coefficients, by compactness of the parameter cube. They
are semialgebraic. We use real quantifier elimination in the form
of \cite[Theorems~1.9 and~2.6]{Coste}. A first-order combination
of polynomial equalities and inequalities over the reals is
equivalent to a quantifier-free one, effectively for rational
coefficients. For example the sum of suprema in \eqref{eq:budget} can be
tested by asking for separate upper bounds whose weighted sum
meets the budget. Quantifier elimination applies also to inclusion
and nonemptiness tests on finite coefficient boxes below.

\begin{lemma}\label{lem:uniform}
For $F\in\mathsf B_b$, membership in $\mathsf U_{b,h,N}$ implies
that the endpoints at the indicated time $T$ with
$\|u\|_h\le1/(2h)$ and zero traces contain a neighborhood of zero.
If the system is \ST, then for each $h$ there exists $N$ with
$F\in\mathsf C_{b,h,N}$.
\end{lemma}
\begin{proof}
By summing the geometric majorant $\sum_{l\ge0}d^l b^{l+1}R^l$
and its derivative at $R=1/(2db)$, we obtain
$\|F\|\le2b$ and $\|DF\|\le4db^2$ on the complex polydisc of
radius $R$. The control bound in \eqref{eq:budget} at $w=0$
gives $|v_0|\le1/(2h)$. Taking differences at opposite coordinate
vectors gives $|v_i|\le1/(2h)$ for $1\le i\le d$. Thus
$|v|\le1/h$ within complex distance $1/d$ of the real cube.

For $|\theta|\le4$, Picard iteration of \eqref{eq:time} is a
contraction on the closed ball of radius $R$ in the uniform norm,
since $4T(2b+1)<R$ and $4T\cdot4db^2<1$. The endpoint is
holomorphic in $(\theta,w)$. Its coefficient of $\theta^l$ has
norm at most $R4^{-l}$ by Cauchy's estimate. Taking a derivative
in a parameter costs at most a factor $d$, and the row sum costs
another factor $d$. Writing $P(w)$ for the endpoint at $\theta=1$,
we sum over $l>N$ to obtain
\begin{equation}\label{eq:uniformtail}
  \max\{\|P-P_N\|_\infty,\|D_wP-D_wP_N\|_\infty\}
                      \le (1+d^2)4^{-N}.
\end{equation}
Multiplying by $B$ (with $\|B\|\le2^N$) yields an error of at most
$(1+d^2)2^{-N}\le1/16$.

Under \eqref{eq:open}, both norms in \eqref{eq:open} with $P$
in place of $P_N$ are less than $5/16$. In particular
$B D_wP(0)$ is invertible, hence so is $B$. For $\|Bz\|<1/4$
the map $w\mapsto w-B(P(w)-z)$ has Lipschitz constant less than
$5/16$ on the closed unit cube. Its norm there is bounded by
$5/16+1/4+5/16=7/8$. Its fixed point gives $P(w)=z$.
The control $u(t)=v(t/T,w)$ satisfies the norm bound by
\eqref{eq:budget} and has the required traces by divisibility.

Now assume \ST. By Lemma~\ref{lem:true-loop} we can choose a
regular loop on $(0,T)$ of norm $\|\cdot\|_h<1/(2h)$.
We choose $d$ variations in $\cc(0,T)$ whose images under the
endpoint differential form a basis of $\R^d$. After rescaling
time to $[0,1]$, we multiply all variations by a common
$\delta>0$. In the sum of suprema in \eqref{eq:budget}, the loop
contributes its original norm and the variations add at most
$O(\delta)$. Thus the control bound holds strictly for small
$\delta$.

Write $P$ for the true endpoint of this family. With
$B=(D_wP(0))^{-1}$ we have $BP(0)=0$ and $BD_wP(w)\to I$
uniformly on the cube as $\delta\downarrow0$. Indeed, the factor
$\delta$ in the derivative cancels with its inverse in $B$, and
the endpoint differential is continuous at the loop. We fix
$\delta$ so that the control bound is strict and both residuals
for $P$ are below $1/32$.

We approximate the loop and all scaled variations in $C^h[0,1]$
by rational polynomials divisible by $s^h(1-s)^h$. The functions
remain smooth after division by this factor because they vanish
near both ends. We approximate their $h$th derivatives uniformly
by polynomials and integrate with the given initial data. We then
approximate the coefficients by rationals and restore the factor.
We also approximate $B$ by a rational matrix.

By the strict inequalities and continuous dependence of the state
and variational equations, we can fix one rational pair $(v,B)$
with the control bound strict and both residuals for its true
endpoint below $1/16$. Its degrees, numerators, denominators and
matrix norm are now fixed. Thus the pair occurs in the list of
Construction~\ref{con:tests} for every sufficiently large $N$.
By \eqref{eq:uniformtail}, each residual for $P_N$ is then at most
$1/16+(1+d^2)2^{-N}\le1/8$, giving $F\in\mathsf C_{b,h,N}$.
\end{proof}

\subsection{A given system and the two quantifiers on realizations}

To read the tests from the data of a given system, choose a
deterministic frame in order of increasing input degree, starting
with $X_1$ and placing it last after selection. For each degree
use a fixed ordered list of monomials in the spanning range of
Theorem~\ref{thm:drift}, retaining independent columns. Once the
frame is full it stays fixed. When $\mathcal F_h=\R^d$, write $F$
for the drift in this chart. The ordinary coefficients through
degree $N-1$ can be obtained from the data through input order
$h(N-1)$ by Lemma~\ref{lem:normal}, since all weights are at most
$h$. Theorem~\ref{thm:drift} bounds the drift counts required.

For prescribed realizable data through a fixed order $k$ with
$E(X_1)\ne0$, choose instead the common frame of
Lemma~\ref{lem:normal}, including complementary directions when
necessary. Put
\[
             \mathsf B_b^*=\{F\in\mathsf B_b:F^{[k]}=F_*\},
\]
where $F_*$ is the determined polynomial in this frame.
All analytic realizations are represented in the union over $b$,
and every member gives a realization after the linear frame change.
When $E(X_1)=0$, all realizations fail \ST.

\begin{theorem}\label{thm:alltests}
The following tests use Construction~\ref{con:tests}.
\begin{enumerate}
\item A given system is \ST\ if and only if for every integer
$H\ge1$ there are $h\ge H$ and $N$ such that $\mathcal F_h=\R^d$
and its chart drift belongs to $\mathsf U_{h,h,N}$.
\item Every realization of the prescribed data with $E(X_1)\ne0$
is \ST\ if and only if
\begin{equation}\label{eq:allboxes}
   \forall b,h\ge1\quad\exists M\ge1\qquad
           \mathsf B_b^*\subset\bigcup_{N\le M}\mathsf U_{b,h,N}.
\end{equation}
\item Some realization of these data is \ST\ if and only if
there exist an integer $b\ge1$ and a sequence of integers
$N_h\ge1$ such that
\begin{equation}\label{eq:someboxes}
  \forall H\ge1\qquad
     \mathsf B_b^*\cap\bigcap_{h=1}^{H}\mathsf C_{b,h,N_h}
                    \ne\varnothing .
\end{equation}
\end{enumerate}
Every test after the indicated integer or sequence choices uses
only finitely many real polynomial conditions. For rational
prescriptions the finite tests are decidable.
\end{theorem}
\begin{proof}
\parthead{(1)}
Under \ST, $\mathcal F_h=\R^d$ for all large $h$ by
Lemma~\ref{lem:true-loop}. The fixed chart drift eventually
belongs to $\mathsf B_h$, so Lemma~\ref{lem:uniform} gives
membership in $\mathsf U_{h,h,N}$ for some $N$ at each such $h$.

Conversely, along an unbounded sequence of successful $h$ the
frame is eventually fixed and the coefficient bound is valid.
Given $m,T,\rho$ in Definition~\ref{def:stlc}, we choose such an
$h\ge m$ with $1/(2h)\le\rho$ and test duration at most $T$.
Lemma~\ref{lem:uniform} gives the required neighborhood. Waiting
at zero first is allowed by the zero traces.

\parthead{(2)}
If all realizations are \ST, for each fixed $b,h$ the open tests
$\mathsf U_{b,h,N}$ cover $\mathsf B_b^*$ by Lemma~\ref{lem:uniform}.
Compactness gives a finite subcover, hence \eqref{eq:allboxes}.
Conversely, each realization belongs to some $\mathsf B_b^*$ in
its chart. For this $b$ it passes an open test at every $h$.
Taking $h$ sufficiently large in Lemma~\ref{lem:uniform} and
waiting at the origin first gives \ST.

\parthead{(3)}
A controllable realization supplies one box and, by
Lemma~\ref{lem:uniform}, one successful closed test at each $h$.
The resulting sequence $(N_h)_{h\ge1}$ satisfies
\eqref{eq:someboxes}. Conversely, for the single $b$ and sequence
in \eqref{eq:someboxes}, the intersections form a nested family of
nonempty closed subsets of one compact box. A drift in their
common intersection belongs to
$\mathsf C_{b,h,N_h}\subset\mathsf U_{b,h,N_h}$ for every $h$.
Lemma~\ref{lem:uniform} again gives \ST\ by taking $h$ sufficiently
large and waiting at zero first.

\head{Finite stages}
In a nonempty prescribed box, any assignment within bounds to
the free coefficients used at a finite stage extends to a member
of the box by setting the remaining free coefficients to zero.
The real quantifier elimination statement
after Construction~\ref{con:tests} now applies.
\end{proof}

For rational polynomial input systems, (1) gives a
$\Pi^0_2$ upper bound, meaning a universal integer quantifier
followed by an existential integer quantifier over a decidable
predicate. The same upper bound holds in (2) for finite rational
tables in the comparison range. In (3) the existential quantifier
over an integer sequence gives a $\Sigma^1_1$ upper bound. Choosing
a new realization for each individual $h$ would not justify (3).

For existence of a controllable rational polynomial realization,
enumeration of rational polynomial systems, finite comparison by
Theorem~\ref{thm:drift} and test (1) give a $\Sigma^0_3$ upper
bound. The extra leading quantifier is over the integer code of
one polynomial system. For rational tables, allowing a real
linear identification of tangent spaces does not affect this
argument. The required linear equations have rational coefficients,
and a real solution with nonzero determinant can be approximated
within the solution space by rational invertible ones. None of
these estimates gives a general decision procedure or a hardness
result.

\section{Analytic realizations with a one-dimensional last layer}
\label{sec:tests}

In Theorem~\ref{thm:alltests}(3) the compatible choices can involve
arbitrarily many unknown Taylor coefficients. When the last layer
is scalar and the lower graded system is controllable, finitely
many coefficients suffice to witness each attainable answer.
We eliminate even these coefficients from the two realization
tests, leaving integrals of the known equations.

Suppose $p\ge2$, $\mathcal F_p=\R^d$ and
$\dim\mathcal F_{p-1}=d-1$. Assume that the graded system of the
strictly lower blocks is \ST. Fix data through order $k\ge p$.
In the coordinates of Lemma~\ref{lem:normal} write $y=(y_{<p},z)$,
where $z$ is scalar of weight $p$. Its graded equation is
\begin{equation}\label{eq:scalar}
                  \dot z=a z+P(y_{<p}).
\end{equation}
If the full graded system satisfies \eqref{eq:polar}, all
realizations are \ST\ by Theorem~\ref{thm:cone}. In the remaining
case $p$ is even. We orient $z$ so that
$\Kc_p(T)\subset[0,\infty)$ for all sufficiently small $T$.
Indeed, failure of \eqref{eq:polar} at one short time gives this
inclusion at all smaller times by initial waiting. The regular
returns used in the proof of Theorem~\ref{thm:cone} give a
nonempty open subset of $\Kc_p(T)$ at each such time, hence a
strictly positive value. We use this orientation throughout the
section.

\subsection{A test for a single system}\label{subsec:small}

For $y_{<p}$ grouped by weights, put
\begin{equation}\label{eq:D}
                  D(y_{<p})=\sum_{j<p}|y_j|^{p/j}.
\end{equation}
A \emph{small sequence} consists of nonzero controls
$u_i\in\cc(0,T_i)$ with $T_i\to0$ and $\|u_i\|_m\to0$ for each
fixed $m$. In limits along such a sequence we suppress the index.
For an actual realization, denote the endpoint in the given
coordinates by $(\widehat Y,\widehat Z)$, with $\widehat Y$ the
strictly lower blocks.

\begin{proposition}\label{prop:tangent}
Under the assumptions of this section, a realization is \ST\ if and
only if along some small sequence
\begin{equation}\label{eq:tangent}
                    \widehat Z<0,\qquad
                     D(\widehat Y)=o(|\widehat Z|).
\end{equation}
\end{proposition}
\begin{proof}
\head{Necessity}
Choose $T_i\downarrow0$. At time $T_i$ we use \ST\ with
regularity $i+1$ and budget $1/(2i)$ to reach a point $(0,-r_i)$,
$r_i>0$. By the smoothing argument in Lemma~\ref{lem:true-loop}
we approximate this control in $L^1$ by $u_i\in\cc(0,T_i)$ with
$\|u_i\|_i<1/i$. By continuous dependence we can arrange
$\widehat Z<-r_i/2$ and $D(\widehat Y)<r_i/i$ for each $i$.
This gives \eqref{eq:tangent}.

\head{Sufficiency}
Fix an integer $m\ge0$, $T,\rho>0$ and a sufficiently short
time $0<s<T$. We choose a graded regular control on $(0,s)$
that closes the lower blocks and has positive last value.
We scale its amplitude so that this value becomes $e^{sa}$.
The scaled control is still regular. By \eqref{eq:scalar} it
steers $(0,-1)$ to zero. Changing the initial last coordinate
leaves the endpoint differential unchanged, since that coordinate
enters only as an additive linear term.

For a control in the sequence \eqref{eq:tangent}, put
$\sigma=|\widehat Z|^{1/p}$. Then
$D_\sigma^{-1}(\widehat Y,\widehat Z)\to(0,-1)$, since
$|\widehat Y_j|^{p/j}=o(|\widehat Z|)$ for every $j<p$.
On the next interval of length $s$ we use $\sigma$ times a control
in the regular family just chosen. As in the transfer argument of
Theorem~\ref{thm:cone}, the scaled fields converge with their
first derivatives. Here the initial states also converge, so the
same inverse function argument gives a ball about zero in scaled
coordinates.

The norm on the second interval is $O_m(\sigma)$. For a sufficiently
late member of the sequence, the sum of the two norms is below
$\rho$ and the two durations sum to less than $T$. Undoing the
dilation preserves a neighborhood of zero. Waiting at zero first
gives the requested time.
\end{proof}

\subsection{Integrals determined by a finite table}

Let $F_*=F^{[k]}$, let $n=2\lfloor k/2\rfloor+2$ be the first even
integer greater than $k$, and keep the constant input $e$.
Use the polynomial system with drift $F_*$ to compute the Taylor
polynomial through degree $n-1$ at $\theta=0$ of its endpoint for
input $\theta u$. Evaluate this polynomial at $\theta=1$, and denote
the resulting vector by $(Y_*,Z_*)$. The variable $\theta$ scales
the amplitude only. The time dependence, including every linear
drift exponential, is kept exactly. Set
\begin{equation}\label{eq:testsQuant}
  D_*=D(Y_*),\qquad
  X(t)=\int_0^t u(s)\dd s,\qquad J=\int_0^T|X(t)|^n\dd t .
\end{equation}

If $k$ is even, let $h_1,\ldots,h_l$ be all scalar monomials in
the full state of weight $k+1=n-1$. With $Y^{\mathrm g}(t;u)$
denoting the \emph{full} graded trajectory from zero, put
\begin{equation}\label{eq:V}
  V_i=\int_0^T e^{a(T-t)}h_i(Y^{\mathrm g}(t;u))\dd t,\qquad
                 V=(V_1,\ldots,V_l).
\end{equation}
If $k$ is odd take $l=0$ and omit $V$. Thus even when $k$ is
even, the calculations require no unspecified coefficient of
weight $k+1$. In the witnesses below, $x$ is the input coordinate
$y_d$ in the original ordering of \eqref{eq:chart}.

\begin{theorem}\label{thm:tests}
Under the assumptions and orientation of this section, the
following are exact criteria for same-dimensional real analytic
realizations of the data through order $k$.
\begin{enumerate}
\item There exists a realization that is \ST\ if and only if
there are a small sequence and a constant $C\ge0$ such that
\begin{equation}\label{eq:some}
                   D_*=o(J),\qquad Z_*\le C(|V|+J).
\end{equation}
\item Every realization is \ST\ if and only if for every sufficiently
large integer $L$ there are at most $l+2$ nonzero controls
$u_i\in\cc(0,T_i)$ with $T_i<1/L$, $\|u_i\|_L<1/L$ and numbers
$\lambda_i\ge0$, $\sum_i\lambda_i=1$, such that
\begin{equation}\label{eq:all}
  \sum_i\lambda_i Z_{*,i}
       +L\left(\left|\sum_i\lambda_i V(u_i)\right|
                    +\sum_i\lambda_i(D_{*,i}+J_i)\right)<0 .
\end{equation}
Here $V(u_i)$ denotes the whole vector in
\eqref{eq:V} for control $i$. If $l=0$ one control suffices.
\end{enumerate}
When \eqref{eq:some} holds, a controllable realization is obtained
by adding only
\begin{equation}\label{eq:realizer}
                  \sum_{i=1}^l b_i h_i(y)+c x^n
\end{equation}
to the last row of $F_*$. When \eqref{eq:all} fails, an
uncontrollable realization is obtained in the same form.
Each choice can be made so that all realizations of its data
through order $n$ have the same answer. In the controllable case
$b_i,c$ may be rational.
\end{theorem}

Only the coefficients in \eqref{eq:realizer} are being varied in
the proposed witnesses. The quantifiers in the two tests range over
\emph{all} analytic realizations, including those that change the
lower equations and feed the last variable back into them.
The convex combination in \eqref{eq:all} will eliminate an unknown
coefficient vector. It is not used to concatenate controls.

\subsection{An error bound relative to the first primitive}

To prove the theorem we compare the omitted amplitude terms with
$J$ even for rapidly oscillating inputs. Put $U=\|u\|_\infty$.
On every small sequence and for every $\eta>0$,
\begin{equation}\label{eq:J}
                 U^{n+\eta}=o(J).
\end{equation}
Applying \eqref{eq:interp} to the first derivative of $X$ with $q=n$ gives
$U^{n+(n+1)/m}\le C_m J\,\|u^{(m)}\|_\infty^{(n+1)/m}$.
Take $m>(n+1)/\eta$.

\begin{lemma}\label{lem:tail}
For each realization there is a fixed $b\in\R^l$ such that on every
small sequence,
\begin{align}
      \widehat Z&=Z_*+b\cdot V+O(J),                              \label{eq:tail}\\
      \sum_{j<p}|\widehat Y_j-Y_{*,j}|^{p/j}&=o(J).
                                                                     \label{eq:low}
\end{align}
For the drift $F_*$ modified by \eqref{eq:realizer}, the vector in
\eqref{eq:tail} is the chosen $b$. With $b$ fixed, the change of
$\widehat Z$ from $c=0$ to a fixed $c$ is $(c+o(1))J$.
The constant in $O(J)$ for $c=0$ is independent of the small sequence.
\end{lemma}
\begin{proof}
We give the estimates for an arbitrary realization in its frame.
The coordinate input is $e$ and the linearization is $A=DF(0)$.

\head{Step 1. Homogeneous responses}
Write $q_j(t)$ for the coefficient of $\theta^j$ in the state with
input $\theta u$, and $F_r=D^rF(0)/r!$ as a multilinear map.
Then
\begin{align}
 q_1(t)&=e X(t)+\int_0^t e^{(t-s)A}Ae X(s)\dd s,\nonumber\\
 q_j(t)&=\int_0^t e^{(t-s)A}
       \sum_{r=2}^j\ \sum_{\substack{j_1+\cdots+j_r=j\\j_i\ge1}}
            F_r(q_{j_1}(s),\ldots,q_{j_r}(s))\dd s\quad(j\ge2).
                                                               \label{eq:response}
\end{align}
The first formula is integration by parts in the linear equation.
For $T\le T_0\le1$, induction gives $\|q_j\|_\infty=O(U^j)$
for $1\le j\le n$. The sum through $n$
at $\theta=1$ solves the equation up to a residual $O(U^{n+1})$,
by Taylor's formula for $F$. Gronwall's inequality gives the same
bound on the state error.

By H\"older's inequality and the uniform bound on time integration
in $L^{n/j}$, \eqref{eq:response} also gives
\[
        \|q_j\|_{L^{n/j}}\le C_j\|X\|_{L^n}^{\,j}
                    \quad(1\le j\le n),\qquad
                      |q_n(T)|\le C J .
\]
For the last estimate use the integral at $T$ with the product in
$L^1$. Thus all terms from amplitude degree $n$ onwards contribute
$O(J)$ at the endpoint, by \eqref{eq:J}.

\head{Step 2. The first unspecified coefficient}
In a row of weight $j$, the coefficients of amplitude degree less
than $j$ vanish and the degree $j$ coefficient is the graded
trajectory in that row. This follows from the dilation preceding
\eqref{eq:approx}, or by substitution in \eqref{eq:response}.
For two drifts agreeing through weight $k$, the first possible
amplitude degree of a change is $k+1$. If $H$ is their difference
in weight $k+1$, the endpoint difference at that degree is
\begin{equation}\label{eq:firstdiff}
                \int_0^T e^{(T-t)A}H(Y^{\mathrm g}(t;u))\dd t .
\end{equation}
Indeed any change of trajectory in a nonlinear term of the common
drift has degree at least $k+2$, leaving only the linear propagation
at degree $k+1$. The common linearization is well defined since
all weights are at most $k$. Its last row is zero on all lower
blocks by Lemma~\ref{lem:normal}.

If $k$ is even, the last coordinate of \eqref{eq:firstdiff} is
$b\cdot V$, with $b$ the last-row coefficients of $H$ relative to
$F_*$. For odd $k$ we have $k+1=n$, so every possible change
is already included in the $O(J)$ remainder. This proves
\eqref{eq:tail}. In either case, the error in each lower row is
$O(U^{k+1})$. Since
$(k+1)p/(p-1)>n$ for $k\ge p$, \eqref{eq:J} gives \eqref{eq:low}.

\head{Step 3. A prescribed even term}
Changing only $c$ leaves all degrees below $n$ unchanged.
The last component of \eqref{eq:firstdiff}, now used at degree $n$,
is
\[
             c\int_0^T e^{a(T-t)}(q_1(t)_x)^n\dd t .
\]
The first formula of \eqref{eq:response} gives
$\|q_1(\cdot)_x-X\|_{L^n}\le C T\|X\|_{L^n}$. Since $n$ is even,
the integral including $c$ is $cJ+O(|c|TJ)$. The remaining error
$O_c(U^{n+1})$ is $o(J)$ by \eqref{eq:J}.
\end{proof}

\subsection{Eliminating the unknown coefficients}

We first explain how to retain a conclusion for all realizations
of the data of a polynomial witness through order $n$. The coordinates
in which we add \eqref{eq:realizer} need not be the flow coordinates
of the modified system.

\begin{lemma}\label{lem:transfer}
Let a drift $F$ with constant input $e$ be expressed in a full
frame with largest weight $p$ and the row weight bounds of
Lemma~\ref{lem:normal}. The last block may have any dimension. Assume the chosen brackets $b_i$ of input
orders $w_i$ evaluate to the coordinate vectors. Any system agreeing
with it through input order $n\ge p$ has local coordinates with
input $e$ in which its drift agrees with $F$ through weight $n$.
\end{lemma}
\begin{proof}
Let $\Phi$ be the flow chart built from the $b_i$ for the drift
$F$ and input $e$, so $D\Phi(0)=I$. Every row $\Phi_i$ has weight at least
$w_i$. In fact its Taylor coefficient at multi-index $\alpha$ is
the ordered product of the bracket derivations with multiplicities
$\alpha$ applied to $y_i$ at zero, divided by $\alpha!$. A bracket
derivation with $w_j$ inputs decreases weight by at most $w_j$.
No constant term can occur if $w\cdot\alpha<w_i$. The inverse chart
has the same row bounds, by recursion in ordinary degree using the
identity linear part.

In their respective flow charts the two drifts differ by terms of
weight greater than $n$ in all rows by Lemma~\ref{lem:normal}.
Pushing both forward by $\Phi$ preserves this bound. Substitution of
$\Phi^{-1}$ does not decrease weight, and multiplication by the
analytic matrix $D\Phi$ cannot decrease it either. Both input
fields become $e$. The first drift is now the given $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tests}]
By \eqref{eq:low} and the triangle inequality in each block,
$D(\widehat Y)=o(J)$ if and only if $D_*=o(J)$. For a controllable
realization we can choose the sequence in
Proposition~\ref{prop:tangent} with $D(\widehat Y)=o(J)$ as well
as $\widehat Z<0$. Indeed, each exact control reaching a negative
axis point has $J>0$, and $J$ is continuous under $L^1$
approximation at fixed time. When approximating the $i$th control
we may therefore require $D(\widehat Y)<J/i$.

\parthead{(1) Necessity.}
Along this sequence, \eqref{eq:tail} yields
$Z_*\le |b|\,|V|+O(J)$, which establishes \eqref{eq:some}.

\parthead{(1) Sufficiency.}
Assume \eqref{eq:some}. On a subsequence either $V=0$ throughout
or $V/|V|$ converges to a unit vector. In the first case we take
$b=0$. In the second we choose a fixed $b\in\Q^l$ with
$b\cdot V\le-(C+1)|V|$ eventually, using strict inequality at
the limiting unit vector. For this fixed $b$ we choose a
sufficiently negative rational $c$ in \eqref{eq:realizer}.
The bound for $c=0$ and the change $(c+o(1))J$ in
Lemma~\ref{lem:tail} give, eventually,
\[
              \widehat Z\le-|V|-J,\qquad D(\widehat Y)=o(J).
\]
Thus Proposition~\ref{prop:tangent} gives \ST.

The frame evaluations through order $k$ are unchanged by
Lemma~\ref{lem:normal}. Hence Lemma~\ref{lem:transfer} applies
to every analytic realization agreeing with this witness through
order $n$. The additional endpoint errors are $O(U^{n+1})=o(J)$
in every row by \eqref{eq:response} and \eqref{eq:J}. The same
sequence proves \eqref{eq:tangent} for each such realization.

\parthead{(2) A criterion for a fixed coefficient vector.}
We first prove that every realization is \ST\ if and only if for
every $b\in\R^l$ and every integer $L\ge1$ there exists a nonzero
control $u\in\cc(0,T)$ with $T<1/L$ and $\|u\|_L<1/L$ such that
\begin{equation}\label{eq:fixedb}
                 Z_*+b\cdot V+L(D_*+J)<0 .
\end{equation}
For necessity, fix $b,L$. For the drift in \eqref{eq:realizer}
with $c=0$, let $C_b$ bound the absolute error in
\eqref{eq:tail} divided by $J$ eventually along each small
sequence. The same $C_b$ works for all these sequences.
Choose $c>C_b+2L+1$ in \eqref{eq:realizer}. This realization
is controllable by assumption. On its negative sequence chosen
at the start of the proof, $D_*=o(J)$ and
\[
            0>\widehat Z\ge Z_*+b\cdot V+(c-C_b+o(1))J .
\]
This yields \eqref{eq:fixedb}. By Lemma~\ref{lem:transfer}, the
same reasoning applies if any realization agreeing through order
$n$ with this particular polynomial is controllable. Thus, if
\eqref{eq:fixedb} fails for some $b,L$, the polynomial and every
realization agreeing with it through order $n$ fail \ST.

Conversely, given a realization, fix its $b$ in \eqref{eq:tail}.
Choosing a control in \eqref{eq:fixedb} for each $L\to\infty$
gives a small sequence with
$\widehat Z<-L(D_*+J)+O(J)$. Hence $\widehat Z<0$ eventually
and $D_*+J=o(|\widehat Z|)$. By \eqref{eq:low},
$D(\widehat Y)=o(|\widehat Z|)$. Proposition~\ref{prop:tangent}
proves \ST.

\parthead{(2) Removal of the universal vector.}
Fix $L$ and suppose \eqref{eq:fixedb} admits a test control for
each $|b|\le L$. Each strict inequality persists on an open
neighborhood of $b$. By compactness finitely many tests cover
the closed ball. We claim that the convex hull of their vectors
\[
                    (V,Z_*+L(D_*+J))\in\R^l\times\R
\]
intersects the open cone $\{(v,z): z+L|v|<0\}$. Otherwise
separation would give a nonzero row $(b_0,t)$ nonnegative on
the hull and nonpositive on the cone. The separating level may
be taken to be zero by positive scaling of the cone. Testing
$(0,z)$ with $z<0$ gives $t\ge0$. Letting $z$ increase to
$-L|v|$ gives $b_0\cdot v\le Lt|v|$, hence $|b_0|\le Lt$.
Since the row is nonzero, $t>0$. This contradicts the test for
$b=b_0/t$.

By Carath\'eodory's theorem an intersection point is a convex
combination of at most $l+2$ vectors, giving \eqref{eq:all}.
Conversely, for any $|b|\le L$, the average of the left side of
\eqref{eq:fixedb} with the coefficients in \eqref{eq:all} is
negative. At least one control satisfies \eqref{eq:fixedb} for
this $b,L$. Taking $L$ sufficiently large covers every fixed $b$
and every smaller positive integer bound. If $l=0$, a negative
average already has a negative summand. This proves the criterion
and the witness assertions.
\end{proof}

We apply the scalar criterion to the fourth block when it has
dimension one.

\begin{proof}[Proof of Theorem~\ref{thm:extension} for $\dim\mathcal F_3=d-1$]
If $\mathcal F_2\ne\mathcal F_1$, every realization fails \ST\
by Proposition~\ref{prop:quadratic}, so $F_*$ itself suffices.
If $\mathcal F_2=\mathcal F_1$, the nonempty blocks below the
fourth have odd weights. Their projection is \ST\ by
Theorem~\ref{thm:cone}. If the fourth block also satisfies
\eqref{eq:polar}, every realization is \ST\ and again $F_*$
suffices. Otherwise we apply Theorem~\ref{thm:tests} with $p=4$.

In every case the witness has ordinary degree at most
$n=2\lfloor k/2\rfloor+2$ since every variable has weight at
least one. When all realizations of the given data through order
$k$ have the same answer, this remains true upon fixing the
witness's data through order $n$.

For rational evaluations, the frame can be selected from rational
Lie polynomials with a rational change of tangent basis, including
the sign choice. The formulas \eqref{eq:pull} and the recursion for
$F_*$ then use only rational arithmetic. The positive witness in
Theorem~\ref{thm:tests} also uses rational coefficients, and the
linear map $C$ returns it to the prescribed tangent coordinates.
In particular the $\Sigma^0_3$ upper bound for a rational
polynomial witness in Section~\ref{sec:fulltests} applies here
also to existence of a real analytic controllable realization.
\end{proof}

\section{Polynomial realizations when several directions first occur together}
\label{sec:vector}

In Proposition~\ref{prop:tangent} we followed a negative
endpoint by a rescaled regular segment with positive last value
from zero. With several last coordinates the returns may lie in
a cone whose opening tends to zero with time.
We construct a polynomial perturbation using the centers of balls
in the actual reachable sets. The construction uses the same free
controls as the proof of Theorem~\ref{thm:main}.

\subsection{A criterion using finitely many drift coefficients}\label{subsec:flat}

Suppose that $p\ge2$ is even, $\mathcal F_p=\R^d$, the block of
weight $p$ is nonempty, and all nonempty lower blocks have odd
weights. Write $Z$ for the block of weight $p$ and
$\iota:Z\to\R^d$ for its inclusion. Use the coordinates and
constant input of Lemma~\ref{lem:normal}. The drift $F$ may
contain arbitrary higher terms in all rows. For a small sequence
as in Section~\ref{subsec:small}, let $a=\|u\|_\infty$ and let
$R_F(T,u)$ be the full endpoint from zero.

We test whether there is a small sequence on which
\begin{equation}\label{eq:flat}
             |R_F(T,u)|=o(a^{N+1/2}).
\end{equation}
Here $N>p$ is an integer. A controllable system passes this test
by Lemma~\ref{lem:true-loop}. In fact the regular loops there are
nonzero, since the differential at zero reaches only $\mathcal F_1$.
Failure of \eqref{eq:flat} means that for some $m$, $T_0,\rho,c>0$
one has
\[
 |R_F(T,u)|\ge c\|u\|_\infty^{N+1/2}
     \quad(0<T<T_0,\ u\in\cc(0,T),\ \|u\|_m<\rho).
\]
Indeed, if these bounds all fail, take $m=i$ and
$T_0=\rho=c=1/i$.

The test depends only on the data through input order $N$.
A coordinate change fixing zero preserves \eqref{eq:flat} by local
bi-Lipschitz continuity. In common flow charts two realizations of
those data have identical drifts through weight $N$.
A variable of weight $j$ is $O(a^j)$ on the whole trajectory by
\eqref{eq:approx}. Thus the drift difference is $O(a^{N+1})$
there, and the endpoint difference has the same bound by
Gronwall's inequality. In testing \eqref{eq:flat} we may also
replace the endpoint by its amplitude Taylor sum through $N$,
computed by \eqref{eq:response}.

If there is only one lower coordinate $x$, the graded last
equation is $\dot z=A_p z+b x^p$ with $b\ne0$ by full rank.
Then $E(L_p)\notin\mathcal F_{p-1}$ and all realizations fail
\ST\ by \eqref{eq:even}. Henceforth assume there
are at least two lower coordinates. Put
\begin{equation}\label{eq:orderchoice}
 L=p(d-1)+1,\qquad
 q=\begin{cases}
 1,&\dim\mathcal F_1\ge2,\\
 \min\{j>1:\mathcal F_j\ne\mathcal F_1\},&\dim\mathcal F_1=1.
 \end{cases}
\end{equation}
In the latter case $q<p$ and $q$ is odd. We will use
$N=2qK$ with integer $K\ge L+1$. Write $\mathcal P_N$ for the set
of drifts in these coordinates for which \emph{every} realization
of their data through order $N$ is \ST.

\begin{theorem}\label{thm:vector}
Under these assumptions there exists a polynomial $H_N$ of weight
$N$ with values in $\iota Z$, depending only on the graded system
and $N$, such that for every $\lambda>0$,
\begin{equation}\label{eq:promote}
 F\text{ passes \eqref{eq:flat}}
 \quad\Longrightarrow\quad F-\lambda H_N\in\mathcal P_N .
\end{equation}
Fix data through order $k$ with $p\le k<N$. Let $G$ range over the
polynomial drifts obtained from $F^{[k]}$ by adding arbitrary real
terms of weights $k+1,\ldots,N$ in any row.
\begin{enumerate}
\item A controllable realization exists if and only if some $G$
passes \eqref{eq:flat}.
\item Every realization is controllable if and only if every $G$
passes \eqref{eq:flat}.
\end{enumerate}
Whenever either answer to \ST\ occurs, it occurs for a polynomial
of ordinary degree at most $N$ and for all analytic realizations
of that polynomial's data through order $N$.
\end{theorem}

We first obtain a full-dimensional ball about a point of the last
block. Two lower coordinates will then supply a variable duration for
this ball. Finally we place finitely many copies of these controls
at distinct times to compensate the endpoint of the perturbation.

\subsection{Balls with polynomial centers}

We need control of both the radius and the displacement of the center
for short durations $h$. Write $\overline B$ for the closed unit ball
of $\R^d$.

\begin{lemma}\label{lem:shortball}
There is a polynomial $w(h)=\sum_{j=0}^L w_j h^j$ in $Z$,
depending only on the graded system, with the following property.
For any analytic system in these coordinates with this graded
system, there are $c,h_0>0$ such that for
$0<h<h_0$ and $0<\theta^{1/p}\le c h^L$ the endpoints in time $h$
contain
\begin{equation}\label{eq:shortball}
          \theta\big(\iota w(h)+c h^L\overline B\big).
\end{equation}
On this ball there is a continuous choice of controls in
$\cc(0,h)$ with $\|u\|_m\le C_m\theta^{1/p}h^{-m}$ for each $m$.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:drift} applied to the graded system, we can
choose Lie monomials $b_i$ of lengths $\ell_i\le L$ whose values
form a basis. Indeed their input orders are at most $p$ and the
drift count at order $j$ need not exceed $j(d-2)+1$. Let $M$ have
these values as columns. In the free algebra truncated through
length $L$, prescribe the time-one signature
\[
    P_L\exp\Big(\epsilon\sum_i h^{L-\ell_i}\zeta_i b_i\Big),
                       \qquad |\zeta|\le1 .
\]
Lemma~\ref{lem:regular} gives a smooth family for fixed sufficiently
small $\epsilon>0$, with uniformly bounded shapes and parameter
derivatives on the unit interval. Compress time to $h$, with
amplitude unchanged. A word of length $l$ gains a factor $h^l$.
Since $\delta_h b_i=h^{\ell_i}b_i$, the compressed signature in
$\Afr_L$ is
\[
       (\delta_h P_L)\exp\Big(\epsilon h^L\sum_i\zeta_i b_i\Big).
\]

In the graded system the endpoint is
\begin{equation}\label{eq:shortcenter}
     \iota w(h)+\epsilon h^L M\zeta+O_{C^1}(h^{L+1}),
\end{equation}
where the $C^1$ norm concerns $\zeta$. To see this, first evaluate
$\delta_h P_L$ through length $L$ as in \eqref{eq:ball}. This gives
a polynomial in $h$. On projection to the lower system the drift
vanishes at zero. The other generators in Lemma~\ref{lem:center}
have even positive input order, whereas every nonempty lower
block has odd weight. By homogeneity these generators also vanish
at zero in the projection. The same holds for their Lie algebra,
so the leftmost Lie factor acts by zero in the projection, as in
Step~3 of the proof of \eqref{eq:suff}. The polynomial therefore
takes values in $\iota Z$.

Write $P_L^{(r)}$ for the length-$r$ component of $P_L$.
A product with $j\ge1$ factors from the exponent belongs to the
truncation when $r+\sum_{a=1}^j\ell_{i_a}\le L$. Before evaluation
it contributes
\[
 \frac{\epsilon^j}{j!}\,h^{r+jL}
  \zeta_{i_1}\cdots\zeta_{i_j}\,P_L^{(r)} b_{i_1}\cdots b_{i_j}.
\]
Among these products only $(r,j)=(0,1)$ gives the power $h^L$.
Since $P_L^{(0)}=1$, their sum at this power evaluates to
$\epsilon h^L M\zeta$. Every other pair has $r+jL\ge L+1$.
The remaining sum is $O_{C^1}(h^{L+1})$ since it is finite and
its coefficients are polynomials in $\zeta$ on the unit ball.

For the separate integral remainder of length $L+1$ in the proof
of \eqref{eq:ball}, put $t=h\sigma$. The integration simplex now has
fixed size and the Jacobian is $h^{L+1}$. The rescaled controls
and their first $\zeta$ derivatives are uniformly bounded. The
rescaled state equation has a factor $h$ on its right-hand side,
so the state stays in a fixed compact neighborhood and its first
$\zeta$ derivatives are $O(h)$ by the variational equation.
Differentiating the integrands therefore preserves the bound
$O(h^{L+1})$. This proves \eqref{eq:shortcenter}.

Now multiply the control by $s=\theta^{1/p}$. In coordinates
rescaled by $D_s^{-1}$ the true endpoint differs from
\eqref{eq:shortcenter} by $O_{C^1}(s)$ by the variational equation
as in Theorem~\ref{thm:cone}. After subtracting the center and
dividing by $h^L$ the derivative and value at zero differ from
those of $\epsilon M\zeta$ by $O(h+s/h^L)$, uniformly on the
parameter ball for the derivative. Taking $h_0,c$ small gives
a continuous inverse on a fixed ball about zero by contraction.
Upon undoing the dilation, a displacement $\theta c h^L\xi_j$
in block $j$ requires only $s^{p-j}c h^L\xi_j$ in the rescaled
coordinates. This gives \eqref{eq:shortball} and the norm bounds.
\end{proof}

For example, consider
\[
 \dot x=u+z_2,\quad \dot y=x+z_1,\quad
 \dot z_1=x^4,\quad \dot z_2=z_1+y^4 .
\]
The weights are $1,1,4,4$. Indeed $E(L_4)=24e_{z_1}$ and
$E(\Delta L_4)=24e_{z_2}$ modulo the first block. In the graded
system $y(t)=\int_0^t x(s)\dd s$, so
$\|y\|_{L^4(0,h)}\le h\|x\|_{L^4(0,h)}$. Since $z_1$ is
nondecreasing, $0\le z_2(h)\le(h+h^4)z_1(h)$. Thus a last-block
cone can become arbitrarily narrow. For $L=13$, write $X,Y$ for the first two
primitives of $v_{13}$ on $[0,1]$. The polynomial in
\eqref{eq:shortcenter} is
\[
  w(h)=(c h^5,c h^6/2+c' h^9),\qquad
              c=\int_0^1 X^4\dd t,\quad c'=\int_0^1 Y^4\dd t .
\]
Both coefficients are positive. The factor $1/2$ follows from
the symmetry of $X^4$ in Lemma~\ref{lem:bernoulli}.
All these terms occur within the truncation. The feedback in the
first block is absent from the graded system but will be present
in the transport of the actual endpoint.

This example also illustrates the two orders in \eqref{eq:shortcenter}.
Take $b_1=X_1$, $b_2=M_1$, $b_3=L_4$, $b_4=\Delta L_4$.
In the graded system the first two derivations are
$B=\partial_x$ and $M_1=\partial_y+4x^3\partial_{z_1}$.
Of the four orderings of three $B$'s and one $M_1$, only
$B^3M_1$ acts nontrivially on $z_1$, giving $24$. The fourth
power in the second exponential thus contributes
$\epsilon^4 h^{52}\zeta_1^3\zeta_2$ to this coordinate after
division by $4!$. Its word length is only $5$.

\subsection{Two coordinates of the lower system}

We choose two linear functions $x_*,y_*$ on the lower blocks,
of weights $1,q$ respectively. In the estimates below they
are evaluated on the graded trajectory under $u$ on $(0,\tau)$.
Put $S=\|x_*\|_\infty$. For $\tau$ small the functions can be
chosen so that
\begin{align}
 a/2\le\|\dot x_*\|_\infty&\le C a,\qquad
 \|\dot y_*-x_*^q\|_\infty\le C\tau S^q,\nonumber\\
 \|\dot y_*-x_*^q\|_{L^{2K}}&\le C_K\|y_*\|_{L^{2K}} .
                                                           \label{eq:twocoord}
\end{align}
In fact write $\dot Y_1=A_1Y_1+b u$. If $\dim\mathcal F_1\ge2$,
then $b,A_1b$ are independent by cyclicity. Take $\ell b=0$,
$\ell A_1 b=1$, $y_*=\ell Y_1$ and $x_*=\ell A_1Y_1$. Then
$\dot y_*=x_*$ and $\dot x_*=u+O(\tau a)$.
If $\dim\mathcal F_1=1$, take $x_*=Y_1$ with input coefficient
one. The next block satisfies $\dot Y_q=A_qY_q+b_q x_*^q$,
where $b_q\ne0$ by full rank. Take $y_*=\ell Y_q$ with
$\ell b_q=1$. We have $\|Y_q\|_\infty\le C\tau S^q$, and
\[
          Y_q=b_q y_*+\int_0^\cdot (I-b_q\ell)A_qY_q\,dt .
\]
The integral operator has norm $O(\tau)$ in $L^{2K}$, proving
\eqref{eq:twocoord}.

For a short input define
\[
         I_j=\int_0^\tau |x_*|^{N-2qj}|y_*|^{2j}\dd t
                          \qquad (0\le j\le K).
\]
These integrals order the terms in the perturbation. For steering
we need $I_L$ to dominate errors of higher order in the input.

\begin{lemma}\label{lem:Ibound}
Along every small sequence, for each $\beta>0$ and all sufficiently
late terms,
\begin{equation}\label{eq:Ibound}
 I_{j+1}\le C\tau^2 I_j\quad(0\le j<K),\qquad
 c_\beta a^{N+\beta}\le I_L\le I_0\le C a^N .
\end{equation}
\end{lemma}
\begin{proof}
Integrating the derivative of $y_*^K$ and using H\"older's
inequality and \eqref{eq:twocoord} gives
\[
 I_K^{1/2}\le K\tau\big(I_{K-1}^{1/2}+C_K I_K^{1/2}\big).
\]
Here $\||y_*|^{K-1}(\dot y_*-x_*^q)\|_{L^2}\le C_K\|y_*\|_{L^{2K}}^K$.
Absorbing the last term and using $I_j^2\le I_{j-1}I_{j+1}$
gives the successive inequalities by descending induction, also
when an integral is zero. The upper bound on $I_0$ follows from
$S\le C\tau a$.

For each integer $m\ge1$, $\|x_*^{(m+1)}\|_\infty$ is bounded
along the sequence by the first linear block. The left traces of
$x_*$ through order $m$ vanish. By Lemma~\ref{lem:interp} with $l=1$
and Lebesgue exponent one,
\[
                     S\ge c_m a^{1+2/m}.
\]
Immediately to the left of a maximum of $|x_*|$, on an interval
of length $c S/a$, we have $|x_*|\ge S/2$ with constant sign.
By \eqref{eq:twocoord}, $\dot y_*$ has constant sign there and
$|\dot y_*|\ge c' S^q$. On a fixed fraction of this interval
$|y_*|\ge c'' S^{q+1}/a$. Consequently
\[
                  I_L\ge c S^N(S/a)^{2L+1}.
\]
Taking $m$ with $2(N+2L+1)/m<\beta$ proves the claim.
\end{proof}

\subsection{Compensating the perturbation in the actual system}

Define the following vector polynomial on the state space using
the two linear functions in \eqref{eq:twocoord} and the polynomial
of Lemma~\ref{lem:shortball}.
\begin{equation}\label{eq:pert}
 H_N=\sum_{j=0}^L \iota w_j\, x_*^{N-2qj}y_*^{2j}.
\end{equation}
Every summand has weight $N$. In particular the perturbation
preserves all data through order $N-1$ by Lemma~\ref{lem:normal}.
We will represent its effect by finitely many centers from
\eqref{eq:shortball}, including the transport to the final time.

\begin{proof}[Proof of \eqref{eq:promote}]
Fix $\lambda>0$ and consider an arbitrary analytic realization of the
data of $F-\lambda H_N$ through input order $N$. By
Lemma~\ref{lem:transfer}, we may work in the coordinates used in
\eqref{eq:pert}, in which its drift takes the form
\[
              \widetilde F=F-\lambda H_N+
                            \text{terms of weight greater than }N .
\]
Write $A=DF(0)=D\widetilde F(0)$ for the full linearization.
It can carry the last block into lower coordinates. Fix an integer
$m\ge0$, a budget $\rho>0$ and a short total time $T>0$. We
first compute the endpoint displacement on a sequence satisfying
\eqref{eq:flat}. We then choose disjoint intervals for the controls
and estimate the effect of the initial state at each junction.

\head{Step 1. The displaced endpoint}
Let $\tau$ denote the duration of a control in the sequence satisfying
\eqref{eq:flat}. Along the graded trajectory $Y(t)$ driven by this
control, we define
\[
 d\mu=|x_*|^N\dd t,\qquad
 \sigma=y_*^2/x_*^{2q}\quad(x_*\ne0),\qquad
 \sigma=0\quad(x_*=0).
\]
All integrals against $\mu$ are over $[0,\tau]$. Since $K\ge L+1$,
we have $\int\sigma^j\dd\mu=I_j$ for $0\le j\le L$.
At $j=L+1$ we use only $\int\sigma^{L+1}\dd\mu\le I_{L+1}$.
We claim that
\begin{equation}\label{eq:pulse}
 R_{\widetilde F}(\tau,u)
    =-\lambda\int_0^\tau e^{(\tau-t)A}\iota w(\sigma(t))\dd\mu(t)
                                      +o(a^{N+1/2}).
\end{equation}
Indeed, every exponent $N-2qj$ in \eqref{eq:pert} is positive,
so $H_N(Y(t))\dd t=\iota w(\sigma(t))\dd\mu(t)$ also where
$x_*=0$. By \eqref{eq:approx}, evaluating $H_N$ along the true
trajectory instead of $Y$ changes it by $O(a^{N+1})$. Gronwall's
inequality bounds the difference of the two true trajectories
by $O(a^N)$. The mean derivative of $F$ between them is
$A+O(a)$. Variation of constants and \eqref{eq:flat} now give
\eqref{eq:pulse}.

\head{Step 2. Choosing distinct time intervals}
We specify each segment by the time remaining \emph{after} it
ends. Choose distinct $a_i\in(0,T)$ such that the $e^{a_i A}$
form a basis of $\Span\{e^{tA}:t\in\R\}$. This is possible by
analyticity, since a linear functional vanishing on the curve
$t\mapsto e^{tA}$ over $(0,T)$ vanishes on the entire curve.
Put $J=d+2$. We choose $J$ additional lists $b_{li}$ near the
$a_i$, with all times distinct, so that for all small $s\ge0$
and each $1\le l\le J$,
\begin{equation}\label{eq:transports}
 \mathcal D(s):=\sum_i e^{(a_i+s)A}
      =\sum_i d_{li}(s)e^{b_{li}A},\qquad
                          1/2\le d_{li}(s)\le2.
\end{equation}
The coordinates of $\mathcal D(s)$ in each nearby basis vary
continuously and equal one when $b_{li}=a_i$ and $s=0$. Fix
$\delta>0$ smaller than $h_0$ in Lemma~\ref{lem:shortball} for
$\widetilde F$ and small enough that intervals of length at
most $\delta$ ending at the elapsed times $T-a_i$ and $T-b_{li}$
are disjoint in $(0,T)$. For sufficiently late terms,
$\tau<\delta$. We place a copy of the control in
\eqref{eq:pulse} on $[T-a_i-\tau,T-a_i]$ for each $i$.
The sum of their endpoints from zero, transported by $e^{a_iA}$,
is
\begin{equation}\label{eq:pending}
      -\lambda\int\mathcal D(\tau-t)\iota w(\sigma(t))\dd\mu(t)
                                           +o(a^{N+1/2}).
\end{equation}

\head{Step 3. Replacing the integral by attainable centers}
Choose $\alpha>0$ small enough that $\alpha(m+L+1)<N/p$, and denote
by $\widehat\sigma$ the truncation of $\sigma$ to the interval
$[a^\alpha,\delta]$. Taking $0<\beta<\min(\alpha,1/2)$ in
Lemma~\ref{lem:Ibound}, we obtain
\begin{align}
 \int |w(\widehat\sigma)-w(\sigma)|\dd\mu
  &\le C a^\alpha I_0+C_\delta I_{L+1}=o(I_L),\nonumber\\
                \int\widehat\sigma^L\dd\mu&\ge I_L/2 .
                                                         \label{eq:clipping}
\end{align}
On $\sigma<a^\alpha$ we use the Lipschitz bound on $[0,\delta]$.
On $\sigma>\delta$ both $1+\sigma^L$ and the change of
$\sigma^L$ are bounded by $C_\delta\sigma^{L+1}$.
By \eqref{eq:Ibound}, $a^\alpha I_0=O(a^{\alpha-\beta} I_L)$,
$I_{L+1}=O(\tau^2 I_L)$ and $a^{N+1/2}=o(I_L)$.

Since $I_0\ge I_L>0$, we average
$(\mathcal D(\tau-t)\iota w(\widehat\sigma),\widehat\sigma^L)$
against $\mu/I_0$. The values lie in the compact image of
$[0,\tau]\times[a^\alpha,\delta]$ under
$(s,h)\mapsto(\mathcal D(s)\iota w(h),h^L)$. By Carath\'eodory's
theorem in $\R^{d+1}$, a convex combination using at most $J$
pairs $(s_l,h_l)$ represents this average. Multiplying the
positive coefficients by $I_0$ gives masses
$\mu_l$ with $\sum_l\mu_l=I_0$ and
$\sum_l\mu_l h_l^L=\int\widehat\sigma^L\dd\mu\ge I_L/2$.
On each $[T-b_{li}-h_l,T-b_{li}]$ we use Lemma~\ref{lem:shortball}
with $\theta_{li}=\lambda\mu_l d_{li}(s_l)$.
Since $\theta_{li}\le C a^N$ and $h_l\ge a^\alpha$, we have
$\theta_{li}^{1/p}/h_l^L=O(a^{N/p-\alpha L})=o(1)$.
The controls have norms at most $C_m a^{N/p-\alpha m}=o(1)$
and peak amplitude at most $C a^{N/p}$.

For the centers in \eqref{eq:shortball} reached from zero,
we sum over $i$ using \eqref{eq:transports}, then use the vector
component of the convex combination to obtain
\[
 \sum_{l,i}\theta_{li}e^{b_{li}A}\iota w(h_l)
 =\lambda\sum_l\mu_l\mathcal D(s_l)\iota w(h_l)
 =\lambda\int\mathcal D(\tau-t)\iota w(\widehat\sigma)\dd\mu .
\]
Since $\mathcal D$ is bounded on $[0,\delta]$, the transported
sum cancels \eqref{eq:pending} up to $o(I_L)$ by \eqref{eq:clipping}.
Some $l$ satisfies $\mu_l h_l^L\ge I_L/(2J)$. Since
$d_{li}(s_l)\ge1/2$, we can choose a pair, denoted by a star,
with $\theta_* h_*^L\ge\lambda I_L/(4J)$. We use the continuous
choice on its whole ball, with parameter $\xi\in\overline B$.
The transported sum of all segments is now
\[
        M_*\xi+o(I_L),\qquad
        M_* = c\theta_*h_*^L e^{b_*A},\qquad
                         \|M_*^{-1}\|\le C/I_L .
\]
Figure~\ref{fig:time} shows three representative intervals in
one possible order. At local time $t$ in a pulse, the elapsed
time is $T-a_i-\tau+t$, leaving $a_i+\tau-t$ for transport.
A compensating segment ends at $T-b_{li}$, leaving $b_{li}$.
Both transports act on the full state space. The construction
uses one pulse per $a_i$ and one list of compensating segments
for each selected pair $(s_l,h_l)$. It requires no particular
relative order.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,thick]
 \draw[->] (0,0) -- (14,0) node[below] {$T$};
 \node[below] at (0,0) {$0$};
 \draw[->] (14,-1.65) -- (0,-1.65);
 \node[below] at (14,-1.65) {$0$};
 \node[below] at (0,-1.65) {$T$};
 \node[above] at (7,1.45) {Elapsed time};
 \node[below] at (7,-2.25) {Time remaining};
 \foreach \a in {4.1,8.15,12.3}
    \draw[densely dashed,semithick] (\a,-.05) -- (\a,-1.77);
 \draw[fill=black!12] (1,0) rectangle (4.1,.58);
 \draw (5.8,0) rectangle (8.15,.58);
 \draw[double,double distance=1.1pt,semithick] (10,0) rectangle (12.3,.58);
 \node at (2.55,.29) {Pulse, $\tau$};
 \node at (6.975,.29) {Center, $h_l$};
 \node at (11.15,.29) {Ball, $h_*$};
 \node[above] at (1.0,.62) {$T{-}a_i{-}\tau$};
 \foreach \a/\b/\c in {4.1/a_i/{T-a_i},8.15/b_{li}/{T-b_{li}},12.3/b_*/{T-b_*}}
    {\node[above] at (\a,.62) {$\c$};
     \node[below] at (\a,-1.70) {$\b$};}
 \draw[semithick] (2.25,-.14) -- (2.25,.05);
 \draw[<->,semithick] (1,-.60) -- node[fill=white,inner sep=1.5pt] {$t$} (2.25,-.60);
 \draw[<->,semithick] (2.25,-.60) -- node[fill=white,inner sep=1.5pt] {$\tau-t$} (4.1,-.60);
 \node at (2.55,-1.05) {$e^{(a_i+\tau-t)A}$};
 \node at (6.975,-1.05) {$e^{b_{li}A}$};
 \node at (11.15,-1.05) {$e^{b_*A}$};
 \node at (3.2,-3.12) {$\tau,\,h_l,\,h_*\le\delta$};
 \node at (9.8,-3.12) {$M_*=c\theta_*h_*^L e^{b_*A},\quad
                             \theta_*h_*^L\ge\lambda I_L/(4J)$};
\end{tikzpicture}
\caption{The double frame marks the segment with the adjustable ball.}
\label{fig:time}
\end{figure}
\head{Step 4. Concatenation from the true initial states}
We set the control to zero on the unused intervals. Number all
segments, including these intervals, in chronological order. On
segment $i$ of length $l_i$ the control has peak amplitude $O(a)$
and the endpoint $q_i$ from zero is $O(a^N)$, uniformly in
$\xi\in\overline B$. From an initial state $y$ the endpoint is
\[
         q_i+e^{l_iA}y+O\big((a+|y|)|y|\big).
\]
Indeed, the trajectories are $O(a+|y|)$, so the variational
equation in the initial state has coefficient $A+O(a+|y|)$.
The number of segments is bounded independently of the sequence
index. By induction, the state is $O(a^N)$ at every junction.
Thus the accumulated error in the transported sum is
$O(a^{N+1})=o(I_L)$ by \eqref{eq:Ibound}.

The continuous terminal map has the form $M_*\xi+E_*(\xi)$ with
$\sup_{\xi\in\overline B}|E_*(\xi)|=o(I_L)$. Since
$\|M_*^{-1}\|\le C/I_L$, we may fix $c'>0$ so small that for
all sufficiently late terms and every $|y|\le c'I_L$ the map
$\xi\mapsto M_*^{-1}(y-E_*(\xi))$ sends $\overline B$ into
itself. A fixed point given by Brouwer's theorem yields the true
endpoint $y$. The controls belong to $\cc(0,T)$ and their norms
$\|\cdot\|_m$ tend uniformly to zero, so one sufficiently late
term works for the whole target ball with budget $\rho$. This
holds for every sufficiently short $T$. Initial waiting gives
all longer times and proves \eqref{eq:promote}.
\end{proof}

Since the perturbation $H_N$ preserves the graded system, the
polynomial \eqref{eq:pert} associated with $F+H_N$ is again $H_N$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:vector}]
\parthead{(1)}
A controllable realization passes \eqref{eq:flat}. Truncating
its drift in flow coordinates through weight $N$ gives an
admissible $G$ with the same data through order $N$. Hence $G$
passes \eqref{eq:flat} as well. Conversely, for any such $G$
passing \eqref{eq:flat}, we have $G-H_N\in\mathcal P_N$ by
\eqref{eq:promote}. This drift still has the prescribed data
through order $k$.

\parthead{(2)}
If all realizations are controllable, every admissible $G$
passes \eqref{eq:flat}. Conversely, suppose every such $G$
passes \eqref{eq:flat}. Write $F$ for the drift of an arbitrary
realization in flow coordinates. The truncation of $F+H_N$
through weight $N$ is an admissible $G$, so $F+H_N$ passes
\eqref{eq:flat}. By \eqref{eq:promote},
$F=(F+H_N)-H_N\in\mathcal P_N$. In particular $F$ is \ST.

If some $G$ fails \eqref{eq:flat}, every analytic realization
agreeing with it through input order $N$ fails the test and
hence fails \ST. Both polynomial witnesses have ordinary degree
at most $N$. The linear frame change returns them to the
original tangent coordinates.
\end{proof}

\subsection{Consequences at order four}

For $p=4$ the lower weights in Theorem~\ref{thm:vector} can
only be $1$ and $3$, so the choice of $q$ in \eqref{eq:orderchoice}
allows a common degree bound.

\begin{proof}[Proof of Theorem~\ref{thm:extension}, general case]
If $\mathcal F_2\ne\mathcal F_1$, every realization fails \ST\ by
Proposition~\ref{prop:quadratic}. If $\mathcal F_2=\mathcal F_1$ and
$\mathcal F_3=\R^d$, then all nonempty blocks have odd weights, so
every realization is \ST\ by Theorem~\ref{thm:cone}. If there is
only a single coordinate strictly below a nonempty fourth block, then
$E(L_4)\notin\mathcal F_3$ by the one-coordinate calculation in
Section~\ref{subsec:flat}, so \eqref{eq:even} rules out
\ST. In each of these three cases, the truncated drift $F^{[k]}$
witnesses the unique possible answer.

Otherwise, \eqref{eq:orderchoice} gives $L=4(d-1)+1$ and $q\in\{1,3\}$.
The bound $N=6\max\{\lfloor k/6\rfloor+1,\,4d-2\}$ in
Theorem~\ref{thm:extension} is a multiple of $6$ strictly exceeding
$k$ and satisfying $N\ge6(L+1)$, so it is admissible in
Theorem~\ref{thm:vector} for both values of $q$. The result follows.
\end{proof}

For a fixed realization under the hypotheses of
Theorem~\ref{thm:vector}, bounded-degree witnesses and finite
determination of its own answer are distinct questions. Suppose
no finite input cutoff determines its answer. Then for
\emph{every} admissible $N$ and every $\lambda>0$,
$F-\lambda H_N\in\mathcal P_N$, whereas every realization of
the data of $F+\lambda H_N$ through order $N$ fails \ST.

Indeed, $F$ must pass \eqref{eq:flat} at each such $N$, since
failure would determine its answer. Apply \eqref{eq:promote}
to get $F-\lambda H_N\in\mathcal P_N$. If $F+\lambda H_N$
passed \eqref{eq:flat}, the same implication would give
$F\in\mathcal P_N$, again determining its answer. Conversely,
such opposite answers at unbounded $N$ preclude any determining
cutoff, since both drifts agree with $F$ through order $N-1$.
Whether finite determination can fail in this fourth-order
setting remains open.

\section{Quartic competition and a limit of finite data}
\label{sec:examples}

For the quartic example, we use Theorem~\ref{thm:cone} above
the threshold and estimate the true endpoint via \eqref{eq:square}
at and below it. The common threshold for all realizations restricts
strong classifications attaining the minimum bad count.
We then give a sixth-order example in which no finite input
cutoff determines controllability at a fixed system.

\subsection{The quartic threshold for all realizations}

The four-dimensional system in \cite[p.~8, (1.29)]{BMq} is
\begin{equation}\label{eq:competition}
       \dot x=u,\qquad \dot y=x,\qquad \dot g=y,\qquad
                       \dot z=x^2g^2-\lambda y^4 .
\end{equation}
Beauchard and Marbach \cite[p.~8, Proposition~1.21]{BMq} give
a threshold $\lambda^*>0$ for \eqref{eq:competition}. They prove
\ST\ for $\lambda>\lambda^*$ and failure of $W^{-1,\infty}$-STLC
for $\lambda\le\lambda^*$.
In version~1 they denote by $W^{3,1}_0(0,1)$ the class with
$g,g',g'',g'''\in L^3(0,1)$ and $g,g',g''$ zero at both ends
\cite[p.~29, immediately before Section~6.1]{BMq}.
The threshold $\lambda^*$ is the supremum of the $\lambda>0$
for which every $g$ in this class satisfies
\[
       \lambda\int_0^1(g')^4\dd t\le\int_0^1(gg'')^2\dd t .
\]
Their integration by parts
$\int(g')^4=-3\int gg''(g')^2$ and Cauchy--Schwarz give
$\lambda^*\ge1/9$. Testing with $g(t)=t^3(1-t)^3$ gives
$\lambda^*\le22/9$
\cite[p.~29, Section~6.1, Lemma~6.1, (6.1)--(6.2) and Remark~6.2]{BMq}.

In a five-dimensional system with two bounded measurable inputs
\cite[Section~1, Theorem~1]{Jin}, Jin proves for closed chains
\cite[p.~2, Section~2, Lemma~2, (6)]{Jin} the identity
\[
 \int\big(gg''+(g')^2/3\big)^2
   =\int(gg'')^2-\tfrac19\int(g')^4 .
\]
Along his curves with a $t^{3/4}$ segment the left side stays
bounded while $\int(g')^4\to\infty$
\cite[p.~4, Section~3, Lemma~3, (11)--(12)]{Jin}. Dividing the
identity by $\int(g')^4$ therefore gives
\[
                 \frac{\int(gg'')^2}{\int(g')^4}\longrightarrow\frac19 .
\]
Jin's curves have Lipschitz second derivatives and the required
endpoint jets. Rescaling the amplitude to bound $g'''$ preserves
this ratio. Combined with the lower bound of Beauchard and Marbach,
the limit gives $\lambda^*=1/9$. The same value holds for the usual
$W^{3,1}_0(0,1)$, since the integration by parts remains valid and
Jin's curves belong to both classes.

For \eqref{eq:competition} we use smooth compactly supported
profiles. For higher-order terms we also need the identity when
the chain does not close. Even if a trajectory of an analytic
realization ends on the last axis, the linear chain driven by
the same input may have nonzero terminal jets. We retain the
boundary term and estimate the error for each realization,
including at $\lambda=1/9$.

\begin{proposition}\label{prop:threshold}
For each $\lambda\in\R$, every four-dimensional analytic realization
of the data of \eqref{eq:competition} through order four is \ST\
if and only if $\lambda>1/9$. For $\lambda\le1/9$ none is \ST.
\end{proposition}
\begin{proof}
In \eqref{eq:competition} we have $x=g''$, $y=g'$, and $u=g'''$.
Integrating the identity $(g(g')^3)'=(g')^4+3gg''(g')^2$ from the zero
initial jet yields
\begin{align}
   z(T)&=\int_0^T H^2\dd t+
       (1/9-\lambda)\int_0^T(g')^4\dd t
                       -\tfrac29 g(T)g'(T)^3,\nonumber\\
   H&=g g''+\tfrac13(g')^2,\qquad
       \int_0^T H\dd t=g(T)g'(T)-\tfrac23\|g'\|_{L^2}^2 .
                                                              \label{eq:square}
\end{align}

\head{Positive and negative returns for $\lambda>1/9$}
On $[0,1]$ set $g_\eps(t)=t^{3/4}\psi(t/\eps)\chi(t)$.
The smooth cutoff $\psi$ vanishes up to $1$ and equals one
from $2$ onwards. The smooth function $\chi$ equals one on
$[0,1/2]$ and vanishes near $1$. On $[2\eps,1/2]$ we have
$H=0$ and $(g_\eps')^4=(3/4)^4/t$. On $[\eps,2\eps]$,
$g_\eps,g_\eps',g_\eps''$ are respectively
$O(\eps^{3/4}),O(\eps^{-1/4}),O(\eps^{-5/4})$, so $H^2=O(1/\eps)$
there. The contribution from $[1/2,1]$ is bounded independently
of small $\eps$. Thus $\int_0^1 H^2\dd t=O(1)$ while
$\int_0^1(g_\eps')^4\dd t\to\infty$ as $\eps\downarrow0$.
By \eqref{eq:square} this gives a negative return.

For a positive return take $g(t)=\eta(t)(1+h\sin(t/h))$ with
nonzero $\eta\in\cc(0,1)$. Here $\int_0^1(g')^4\dd t=O(1)$,
whereas
\[
   h^2\int_0^1 g^2(g'')^2\dd t\longrightarrow
                         \tfrac12\int_0^1\eta^4\dd t>0
\]
by integration by parts in the oscillatory term. Both signs
persist on every interval $(0,T)$ by affine rescaling, since the
two integrands have the same total derivative order.

\head{The common coordinates}
System \eqref{eq:competition} is graded with weights $(1,1,1,4)$. For
$B=\partial_x$, we compute
\begin{align}
 M_1&=\partial_y+2xg^2\partial_z,&
 M_2&=\partial_g-(4\lambda y^3+4xyg)\partial_z,\nonumber\\
          \ad_{M_2}^2[B,M_1]&=4\partial_z .                   \label{eq:quarticcol}
\end{align}
In \eqref{eq:chart} we choose the ordered columns
$\tfrac14\ad_{M_2}^2[B,M_1],M_2,M_1,B$ from \eqref{eq:quarticcol}.
Since $x=y=0$ on the $M_2$ segment and $x=0$ on the $M_1$
segment, the coordinates are exactly $(z,g,y,x)$. By
Lemma~\ref{lem:normal} every four-dimensional realization has
\eqref{eq:competition} as its drift through weight four in these
coordinates. For $\lambda>1/9$ the two signs just proved give
\ST\ for all realizations by Theorem~\ref{thm:cone}.

\head{The endpoint obstruction for $\lambda\le1/9$}
Fix a realization and a short $T>0$. For $U=\|u\|_\infty$
small, the true endpoint differs from that of
\eqref{eq:competition} by $O(U^5)$ by \eqref{eq:response}.
If the true endpoint lies on the $z$-axis, the linear chain
driven by the same control satisfies $g(T),g'(T)=O(U^5)$. Thus
the last term in the first line of \eqref{eq:square} is
$O(U^{20})$. By Cauchy--Schwarz,
$\int_0^T H^2\dd t\ge T^{-1}(\int_0^T H\dd t)^2$.
Using $(a-b)^2\ge b^2/2-a^2$ in the second line of
\eqref{eq:square}, we obtain for the actual last coordinate
\[
               \widehat Z\ge\frac{2}{9T}\|g'\|_{L^2}^4-C_T U^5 .
\]
Here $C_T$ may depend on the realization. Applying
Lemma~\ref{lem:interp} to $g'$ with $l=q=2$ and $m=10$ gives
$U^5\le C\|u^{(10)}\|_\infty\|g'\|_{L^2}^4$. Thus the negative
$z$-axis is excluded for sufficiently small $\|u\|_{10}$, even
at $\lambda=1/9$.
\end{proof}

\subsection{Why one bad bracket must be a linear combination}

For a nonzero vector $v$ its oriented ray is $\{s v:s>0\}$,
and we record zero separately. In \eqref{eq:competition} these
data for evaluations of individual bracket monomials are
independent of $\lambda$ on $(0,\infty)$.

\begin{proposition}\label{prop:tree}
For each bracket monomial $b$ in \eqref{eq:competition}, either
$E(b)=0$ for all $\lambda>0$ or $E(b)$ lies on one fixed oriented
ray for all $\lambda>0$. In any strong classification through $k\ge4$ with
exactly one bad element in $S_{4,5}$, this element cannot be a
scalar multiple of a bracket monomial.
\end{proposition}
\begin{proof}
Write $D=x\partial_y+y\partial_g$ on functions independent of $z$.
In addition to \eqref{eq:quarticcol} we have
\begin{align*}
 M_3&=\big(6x^2g+(12\lambda+4)xy^2\big)\partial_z,\\
 [B,M_1]&=2g^2\partial_z,\qquad
 [B,M_2]=-4yg\partial_z,\qquad
 [M_1,M_2]=-(12\lambda y^2+8xg)\partial_z .
\end{align*}
Each $M_i$ for $i\ge3$ follows from $M_3$ by applying $-D$
repeatedly to its vertical coefficient. Every nonzero monomial with
one input is an $M_i$ up to sign. Bracketing two such fields
gives, up to sign, one of the three pairs just computed,
a partial derivative of a vertical coefficient, or zero. All monomials with at
least two inputs are vertical and independent of $z$. Two such
fields commute. Bracketing one with the drift or with a one-input
field applies, up to sign, $D$, a coordinate derivative, or zero.
It follows by induction that every vertical coefficient from two
or more inputs has, up to a single overall sign, nonnegative
coefficients as a polynomial in $x,y,g,\lambda$. This proves the
ray assertion.

Now allow the last equation to be
$\dot z=\alpha x^2 g^2+\beta y^4$. The only possible last-coordinate
evaluation occurs at $(4,5)$, by the bidegrees
$(1,0),(1,1),(1,2),(4,5)$. The two brackets
$\ad_{M_2}^2[B,M_1]$ and $\ad_{M_1}^3 M_2$ evaluate there to
$4\alpha e_z$ and $24\beta e_z$, respectively. Any proposed
single bad element in that bidegree has value
$(A\alpha+B'\beta)e_z$, by linearity of the vertical coefficients
in the two parameters. If $B'=0$, taking $(\alpha,\beta)=(0,1)$
would give zero bad values and full good span in an uncontrollable
system. Indeed the only other nonzero evaluations have order one
and are good by Proposition~\ref{prop:minimum}.
Thus $B'\ne0$. Taking $(\alpha,\beta)=(1,-A/B')$ gives the same
rank and vanishing hypotheses, so by \eqref{eq:suff} and
Proposition~\ref{prop:threshold} we must have
\begin{equation}\label{eq:ratio}
                              A/B'>1/9 .
\end{equation}
The evaluation of this bad element in \eqref{eq:competition}
therefore changes sign at a positive parameter. The ray assertion
excludes every scalar multiple of a bracket monomial.
\end{proof}

Take the basis of Theorem~\ref{thm:main} with good elements
chosen as monomials. By the two-parameter evaluation in the proof
of Proposition~\ref{prop:tree}, the only possibly nonzero bad value
in \eqref{eq:competition} is $E(R_{4,5})=(A-\lambda B')e_z$.
By \eqref{eq:ratio} we can take $\lambda_-=1/9$ and
$1/9<\lambda_+<A/B'$. Thus this bad value has the same oriented
ray for both parameters, as do all nonzero good values. The good
values span in both systems, since
$\ad_{M_2}^2[B,M_1]$ belongs to the hyperplane
\eqref{eq:hyperplane}. Proposition~\ref{prop:threshold} distinguishes
the two systems. This example separates the two implications in
Definition~\ref{def:strong} from a criterion based on directions.

\subsection{A fixed sixth-order system with no deciding finite cutoff}

The preceding pair has different values as soon as the coefficients
of the quartic evaluations are retained. At a higher order even
the entire table through any prescribed finite cutoff may be
insufficient. The following example has a fixed dimension and
already has full rank at order six.

\begin{proposition}\label{prop:gaussian}
There is a five-dimensional polynomial system over $\Q$ with
$\dim\mathcal F_5=4$ and $\mathcal F_6=\R^5$ which fails \ST\
and has the following property. For every $k\ge6$ and every even $N>k$, subtracting a
single monomial of degree $N$ from one drift component produces
a polynomial system over $\Q$ that is \ST\ and has identical
evaluations through order $k$ at every drift count.
\end{proposition}
\begin{proof}
Take the four coordinates $(f,f',f'',f''')$ of an integrator chain
together with one additional coordinate $z$, and consider
\begin{equation}\label{eq:gauss}
 f^{(4)}=u,\qquad
 Q=f^2 f'''-3ff'f''+2(f')^3,\qquad
                  \dot z=Q^2-c f^N ,
\end{equation}
first with $c=0$ and then with $c=1$. When $c=0$, we have
$z(T)\ge0$ for every control, so \ST\ fails.

For the drift $F$ in \eqref{eq:gauss} and $B=\partial_{f'''}$
we have $[B,[B,F]]=2 f^4\partial_z$. Since $M_3$ has horizontal
part $\partial_f$ and all coefficients are independent of $z$,
we obtain $\ad_{M_3}^4[B,[B,F]]=48\partial_z$. The integrator
chain gives the remaining four directions. For $c=0$ the system
is graded with weights $(1,1,1,1,6)$, so brackets with fewer
than six inputs have zero last component at the origin. The new
term $-f^N$ has weight $N$. By the word argument of
Lemma~\ref{lem:normal} the two systems agree through input order
$N-1$ at every drift count. Their first differing ordinary Taylor
coefficients also have degree $N$.

We prove \ST\ for $c=1$. On a fixed short interval choose a
smooth compactly supported cutoff $\eta$ equal to one near an
interior point $t_0$. Set
\[
             f_h(t)=e^{-1/h}\eta(t)
                   \exp\big(-(t-t_0)^2/(2h^2)\big),\qquad h>0 .
\]
The inputs $u_h=f_h^{(4)}$ tend to zero in each fixed norm
$\|\cdot\|_m$ as $h\downarrow0$. On the neighborhood where
$\eta\equiv1$, the identity $Q=f^3(\log|f|)'''$ gives
$Q(f_h)=0$. Outside this neighborhood $|t-t_0|$ is bounded
below by a positive constant. Differentiating the Gaussian
there gives constants $C,M,\gamma>0$ such that
\[
 \int Q(f_h)^2\dd t\le C e^{-6/h} h^{-M}e^{-\gamma/h^2},
 \qquad
 \int f_h^N\dd t\ge c_N h e^{-N/h}.
\]
For the lower bound we integrate over $|t-t_0|\le h$ and use
that $N$ is even. For each fixed $N$ the upper bound is
$o(h e^{-N/h})$, so the last endpoint is negative for small
$h$, while the lower chain closes exactly. We take intervals
of length tending to zero and choose $h$ sufficiently small
on each. This gives a small sequence with $\widehat Z<0$ and
$\widehat Y=0$.

The graded system for $c=1$ is the one with $c=0$. In that
system $\mathcal O_6(t)$ consists of the last values attained
by controls in $\cc(0,t)$ that return the lower chain to zero
and are regular for the projection through weight six. Since
the lower chain is \ST, this set is nonempty and open in $\R$
by the sufficiency proof of Theorem~\ref{thm:cone}. It lies in
$[0,\infty)$ since $\dot z=Q^2\ge0$, so it contains a positive
value. Proposition~\ref{prop:tangent} now gives \ST\ for $c=1$.
\end{proof}

\section{When fourth-order data decide controllability}\label{sec:lowrank}

Proposition~\ref{prop:threshold} gives a decision from the labelled
values through order four, including a case where a quartic
integral is at its threshold. We now give finite tests for all the
data in Theorem~\ref{thm:finitefour}. The proof uses two facts
about scalar controls. Concentrated derivatives can have a prescribed
signed cubic integral. For a nonnegative quartic integral, a lower bound in terms
of a primitive can exclude controllability for every choice of
higher terms.

\subsection{Reduction to the blocks of weights one, three and four}
\label{subsec:reducefour}

Put $r=\dim\mathcal F_1$. If $r=0$, both fields vanish at
zero. If $\mathcal F_2\ne\mathcal F_1$ or $E(L_4)\notin\mathcal F_3$,
no realization is \ST, by Proposition~\ref{prop:quadratic}
and \eqref{eq:even}, respectively. Henceforth assume $r>0$,
$\mathcal F_2=\mathcal F_1$ and $E(L_4)\in\mathcal F_3$.
Form the graded system through order four on $\mathcal F_4$.
Write $R,Z$ for its cubic and quartic variables, respectively,
allowing empty blocks. The system below $Z$ is \ST\ by
Theorem~\ref{thm:cone}. If $Z$ is absent, the graded test is
complete. Section~\ref{subsec:completefour} distinguishes full
from proper span for the realization questions.

The linear block is cyclic. For $r\le3$ write its coordinates
in decreasing order of differentiation, starting with $x$.
For $r=2$ we have $\dot y=x$, and for $r=3$ we have
$\dot g=y$, $\dot y=x$. In all cases $\dot x$ equals $u$ plus
a linear function of the linear block. To see this, use the row
$\ell$ and its successive products with $A_1$ from the proof of
Proposition~\ref{prop:quadratic}, taking $x=\ell A_1^{r-1}Y_1$.
The coefficient of $x^4$ in the last drift is zero, by projection
of $E(L_4)$ to this block. We will also make polynomial coordinate
changes preserving weights and the constant input. Estimate
\eqref{eq:approx} continues to hold, since these changes commute
with dilation.

Here is the form of the obstruction we use for $r=2,3$. Write
$U=\|u\|_\infty$ and let $f$ be $y$ or $g$ in the linear block
of the graded trajectory. If $l=2$ for $y$ and $l=3$ for $g$,
then for small fixed $T$,
\[
 \|f^{(l)}\|_\infty\ge U/2,\qquad
 \|f^{(l+m)}\|_\infty\le C_m\|u\|_m .
\]
This follows from the linear equation and its derivatives, since
the linear trajectory is $O(TU)$. Lemma~\ref{lem:interp} with
Lebesgue exponent two and $m=4l+2$ gives
\begin{equation}\label{eq:lowinterpolate}
             U^5\le C\|u\|_m\|f\|_{L^2}^4 .
\end{equation}
The zero left traces in Lemma~\ref{lem:interp} follow from
the zero initial condition for smooth compactly supported controls.

Suppose $Z$ is nonempty and an actual realization is \ST.
By Lemma~\ref{lem:true-loop} it admits regular loops
$u\in\cc(0,T)$ with arbitrarily small $\|u\|_m$. They are
nonzero since the endpoint differential at zero has image
in $\mathcal F_1$. On these loops the graded linear endpoint is
$O(U^2)$ and $Z(T)=O(U^5)$ by \eqref{eq:approx}. To rule out
such loops it suffices to prove, for a fixed row $v$ and constants
independent of $u$,
\begin{equation*}\tag{13.1a}\label{eq:looprow}
       vZ(T)\ge c_T\|f\|_{L^2}^4-C_T U^5,\qquad c_T>0 .
\end{equation*}
Indeed, combining \eqref{eq:looprow} with $Z(T)=O(U^5)$ and
\eqref{eq:lowinterpolate}, we obtain
\[
       c_T\|f\|_{L^2}^4\le C'_T U^5
                          \le C''_T\|u\|_m\|f\|_{L^2}^4 .
\]
Since $U>0$, \eqref{eq:lowinterpolate} gives $\|f\|_{L^2}>0$.
Hence $c_T\le C''_T\|u\|_m$, which is impossible as $\|u\|_m\to0$.

\subsection{A one-dimensional linear block}\label{subsec:rankone}

For $r=1$ the remaining graded equations must be
\[
        \dot R=B R+b x^3,\qquad \dot Z=A Z+x C R .
\]
Here and below the matrices are constant. For a matrix $M$ and
a vector $b$ we write $\R[M]b=\Span\{M^i b:i\ge0\}$, and for a
subspace $U$ we write $\R[M]U=\sum_{b\in U}\R[M]b$.
Under the assumptions of Section~\ref{subsec:reducefour} we show
that this graded system is always \ST.

Fix $T>0$ and suppose a row $\ell$ is nonnegative on $\Kc_4(T)$.
Put $\lambda(t)=\ell e^{(T-t)A}$. Fix $T_0=T/2$.
Any compactly supported smooth $x$ on $(0,T_0)$ is allowed by
choosing $u$ from the linear equation. If $R(T_0)=O(\delta^3)$,
the lower state can be returned to zero on $(T_0,T)$ with an input
of size $O_T(\delta)$, contributing $O_T(\delta^4)$ to $Z(T)$
in addition to the transport of $Z(T_0)$. Indeed, the inverse
at a regular loop of the lower system gives bounded controls for
all starting points near zero. Dilation by a sufficiently large
constant times $\delta$ gives the asserted return. The same
observation applies below for $r=2,3$.

Take $0<s<T_0$ and use a pulse in $x$ with $\int x^3=1$ near $s$, followed by $x=\delta\psi$ with
$\psi\in\cc(s,T_0)$. More precisely the pulse is
$\epsilon^{-1/3}\varphi((t-s)/\epsilon)$ with
$\varphi\in\cc(-1,1)$ and $\int\varphi^3=1$.
Its $L^1$ norm tends to zero. After the support of $\psi$ place
finitely many such pulses of signed cubic masses making the total
limiting contribution of all pulses to $R(T_0)$ zero. This is
possible because the vectors $e^{(T_0-t)B}b$ span $\R[B]b$ on
every open interval, by analyticity. Any real mass is obtained
by multiplying the pulse by its real cube root.

The cubic trajectories stay bounded. As $\epsilon\to0$, the
pulse contributions to $\int x\lambda C R$ on their own supports
vanish. On the support of $\psi$ the cubic state tends to
$e^{(t-s)B}b+O_T(\delta^3)$. For each fixed $\delta$ take the
widths small enough to leave $R(T_0)=O_T(\delta^3)$ and then
close the lower system. Using both signs of $\psi$ and letting
$\delta\downarrow0$ gives
\[
         \int_s^{T_0}\psi(t)\lambda(t) C e^{(t-s)B}b\dd t=0 .
\]
The kernel vanishes for $s<t<T_0$. The variables $T-t$ and $t-s$
range over an open set, so analyticity gives
$\ell A^i C B^j b=0$ for all $i,j\ge0$. The last block must be
spanned by the $A^i C B^j b$, since the system stays in the
subspace $R\in\R[B]b$, $Z\in\R[A]C\R[B]b$ and has full graded
Lie rank. Thus $\ell=0$. Theorem~\ref{thm:cone} proves the claim.

\subsection{Normal forms and the finite conditions}
\label{subsec:normalforms}

For $r=2,3$ the input is determined by the last coordinate of
the linear chain. Within the pulse construction denote this
coordinate by $f$, so $f=y$ when $r=2$ and $f=g$ when $r=3$.
We have $x=f^{(r-1)}$. In particular
any $f\in\cc(0,T)$ closes the linear block with a control in
$\cc(0,T)$.
The cubic and quartic equations can be written
\begin{equation}\label{eq:commonform}
 \dot R=B R+\sum_{j=0}^J b_j M_j^*,\qquad
 \dot Z=A Z+x^3 L+x^2 Q+P+f C R .
\end{equation}
Here $J=2$ for $r=2$ and $J=5$ for $r=3$. The $M_j^*$ are
scalar cubic monomials. The forms $L,Q,P$ of degrees one, two
and four are vector valued. For $r=2$ use
\begin{equation}\label{eq:twoform}
 (M_j^*)_{j=0}^2=(x^3,x^2y,y^3),\qquad
        L=l_1 y,\quad Q=q_1y^2,\quad P=a y^4 .
\end{equation}
For $r=3$ use
\begin{align}
 (M_j^*)_{j=0}^5&=(x^3,x^2y,x^2g,y^3,y^2g,g^3),\nonumber\\
 L&=l_1 y+l_2 g,\qquad Q=q_1 y^2+q_2 yg+q_3g^2,\nonumber\\
 P&=a y^4+b g y^3+c g^2 y^2+d_0 g^4 .                      \label{eq:threeform}
\end{align}
The dimensions of $R$ and $Z$ are unrestricted.

To obtain these forms, first subtract a cubic $V(y,g)$ from $R$,
omitting $g$ for $r=2$. The forcing changes by $BV-xV_y-yV_g$,
with the last term omitted for $r=2$. Integration in $y$ cancels
the terms linear in $x$, and for $r=3$ the remaining freedom to
add a multiple of $g^3$ cancels $yg^2$. In the last block we can
subtract $y C_0 R$ to eliminate $x C_0 R$ from the derivative.
For $r=3$ subtracting $g C_1 R$ then eliminates $y C_1 R$.
The remaining terms involving $R$ have precisely the form $f C R$.
Finally the same integration in $y$ for a quartic in the last
block cancels terms linear in $x$ and, for $r=3$, the term in
$yg^3$. These changes preserve weights and the input. No term
in $x^4$ is introduced.

Write $[v]$ for the span of the rows $v A^i$, $i\ge0$, on the
last block. When $[v]$ annihilates a polynomial, we mean that
every row in this span annihilates all its vector coefficients.
Define
\begin{equation}\label{eq:subspaces}
 U_{-1}=0,\qquad U_j=\sum_{i=0}^j\R[B]b_i,\qquad
 \mathcal N_j=\{v:[v]L=0,\ [v]C U_j=0\}.
\end{equation}
A one-sided quartic integral in a suitable row can obstruct
controllability. In the following proposition we use the coefficients
of \eqref{eq:commonform}--\eqref{eq:threeform} and the row spaces
in \eqref{eq:subspaces}.

\begin{proposition}\label{prop:lowtests}
Assume the reductions in Section~\ref{subsec:reducefour}, with
a nonempty fourth block. For $r=2$ the obstruction is
\begin{equation}\label{eq:twotest}
             \exists\, v\in\mathcal N_1\quad (v q_1,v a)\ne(0,0) .
\end{equation}
For $r=3$ the obstruction is the existence of a row
$v\in\mathcal N_2$ satisfying one of the following conditions.
\begin{enumerate}
\item The form $vQ$ is positive definite, or it is nonnegative of
rank one with $v q_1>0$ and $[v]Q\subseteq\Span\{vQ\}$.
\item $[v]q_1=[v]q_2=0$, $\gamma=v q_3>0$, and either
$v(a+q_3/9)>0$ or $[v](a+q_3/9)=0$.
\item $[v]Q=0$ and $v a>0$.
\item $[v]Q=[v]a=[v]b=0$, $v\in\mathcal N_4$, and either
$v c>0$ or both $[v]c=0$ and $v d_0>0$.
\end{enumerate}
If the obstruction holds, no analytic realization of the data
through order four is \ST. Otherwise the graded system on
$\mathcal F_4$ is \ST.
\end{proposition}

For instance, \eqref{eq:twotest} fails exactly when
\[
           q_1,a\in \R[A]l_1+\R[A]C U_1 .
\]
Thus even the direction of a nonnegative monomial can be
compensated by a cubic state in another equation. To prove the
proposition we first restrict the rows nonnegative on returns,
then test their quadratic forms, and finally estimate the true
endpoints for each obstruction.

\subsection{Cubic integrals on short intervals}
\label{subsec:concentrate}

Fix $T>0$ and suppose $\ell$ is nonnegative on $\Kc_4(T)$.
For any $f$ as in Section~\ref{subsec:normalforms}, the value
$\ell Z(T)$ is the integral over $(0,T)$ of
\begin{equation}\label{eq:readrow}
  \lambda(t)\big(x^3 L+x^2 Q+P+f C R\big),\qquad
                        \lambda(t)=\ell e^{(T-t)A}.
\end{equation}
The sign assumption applies when $R(T)=0$. We first show how this sign assumption restricts the contribution
of the cubic state to the integral.

\begin{lemma}\label{lem:concentrate}
If $r=2$ then $\ell\in\mathcal N_1$. If $r=3$ then
$\ell\in\mathcal N_2$. In the latter case, if also
$[\ell]Q=[\ell]a=[\ell]b=0$, then $\ell\in\mathcal N_4$.
For either $r$, if $[\ell]Q=[\ell]P=0$, then $\ell=0$.
\end{lemma}
\begin{proof}
We concentrate the cubic monomials in the order of increasing
$j$ in the table below. This proves $[\ell]L=0$ at stage zero
and $[\ell]C U_j=0$ at each applicable stage $j$. Within stage
$j\ge1$ we correct the cubic endpoint in the reverse order
$j\to j-1\to\cdots\to0$. We fix the widths of one type before
choosing those of the next. The contribution of $U_{j-1}$ to
\eqref{eq:readrow} already vanishes at stage $j$.

\head{Step 1. A pulse of prescribed signed mass}
A pulse is a function $f$ supported in a shrinking interval
about an interior time $s$. Except for $(r,j)=(3,2)$ we take
$f(t)=h^\nu\varphi((t-s)/h)$, with a fixed
$\varphi\in\cc(-1,1)$ and $h\downarrow0$. The table gives the
exponent for which the integral of $M_j^*$ is independent of
$h$, or the formula for the pulse when two scales are needed.
The last column lists the local coefficients already annihilated
by $[\ell]$. At every stage we also have $[\ell]C U_{j-1}=0$,
starting with $U_{-1}=0$.
\[
\begin{tabular}{cclccc}
\toprule
$r$ & $j$ & $M_j^*$ & $\nu$ or formula & Nonzero integral & Annihilated coefficients \\
\midrule
2 & 0 & $x^3$   & $2/3$                  & $\int(\varphi')^3$         & none \\
2 & 1 & $x^2y$  & $1/3$                  & $\int(\varphi')^2\varphi$  & $L$ \\
2 & 2 & $y^3$   & $-1/3$                 & $\int\varphi^3$            & $L,Q,P$ \\
\midrule
3 & 0 & $x^3$   & $5/3$                  & $\int(\varphi'')^3$        & none \\
3 & 1 & $x^2y$  & $4/3$                  & $\int(\varphi'')^2\varphi'$& $L$ \\
3 & 2 & $x^2g$  & \eqref{eq:compoundpulse} & $\int(\varphi'')^2$      & $L$ \\
3 & 3 & $y^3$   & $2/3$                  & $\int(\varphi')^3$         & $L,Q,a,b$ \\
3 & 4 & $y^2g$  & $1/3$                  & $\int(\varphi')^2\varphi$  & $L,Q,a,b$ \\
3 & 5 & $g^3$   & $-1/3$                 & $\int\varphi^3$            & $L,Q,P$ \\
\bottomrule
\end{tabular}
\]
For the entries with an undifferentiated factor $\varphi$ take
a nonnegative bump.
For $\int(\varphi')^3$ and $\int(\varphi'')^2\varphi'$ take
$\varphi'$ to be two disjoint bumps with opposite integrals and
different widths, obtained by rescaling the same bump. Indeed,
at fixed mass their contributions scale as inverse width squared
and inverse width to the fourth power, respectively.
For $\int(\varphi'')^3$ take $\varphi''$ to be three disjoint
equally spaced translates of a positive bump with coefficients
$1,-2,1$. Then $\int\varphi''=\int t\varphi''=0$ and
$\int(\varphi'')^3\ne0$.

For each single-scale pulse the $L^1$ norms of the cubic monomials in order
are constant multiples of powers of $h$ with exponents
\[
 \begin{array}{ll}
 r=2:&3\nu-2,\ 3\nu-1,\ 3\nu+1,\\
 r=3:&3\nu-5,\ 3\nu-4,\ 3\nu-3,\ 3\nu-2,\ 3\nu-1,\ 3\nu+1 .
 \end{array}
\]
Thus after multiplying by a fixed real cube root, $M_j^*$ tends
as a measure to any specified mass at $s$, with bounded total
variation. All later monomials tend to zero in $L^1$.
The $L^1$ norm of $f$ tends to zero. For $j=0,1$ the integral of
the absolute value of each local quartic term $x^3 L,x^2 Q,P$
tends to zero, except possibly $x^3 L$ at $j=1$, when it will
already have zero coefficient in the row. For $r=3$, stages
$j=3,4$ are used only after $Q,a,b$ have zero coefficients there.
Then $\int (g^2 y^2+g^4)\to0$ as well. The final stage $j=J$
is used only when all local quartic terms vanish in the row.

The entry $r=3$, $j=2$ requires two time scales. Take
$\chi,\varphi\in\cc(-1,1)$ with $\chi=1$ near zero and
$\int(\varphi'')^2=1$. Set
\begin{equation}\label{eq:compoundpulse}
      g=h^2\chi((t-s)/h)+h^8\varphi((t-s)/h^6).
\end{equation}
Choose $0<\kappa<1$ such that $\chi=1$ on $[-\kappa,\kappa]$.
For $h^5<\kappa$, the support of the second summand lies in
$|t-s|<h^6<\kappa h$. There the first summand equals $h^2$
and its derivatives vanish (Figure~\ref{fig:scales}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,thick]
 \draw[semithick] (-5.65,0) -- (5.65,0);
 \foreach \a in {-1,1} {
   \draw (\a*5.65,-.12) -- (\a*5.65,.12);
   \draw (\a*5.65,0) -- (\a*5.25,0)
      .. controls (\a*4.35,0) and (\a*4.45,1.03) .. (\a*3.5,1.03);
   \draw[densely dotted] (\a*3.5,1.03) -- (\a*3.5,0);
   \draw[densely dashed,semithick] (\a*1.32,1.03) -- (\a*1.32,-1.08);
   \draw (\a*1.32,-.96) -- (\a*1.32,-1.20);
 }
 \draw (-3.5,1.03) -- (3.5,1.03);
 \draw[very thick] (-1.32,-1.08) -- (1.32,-1.08);
 \node[above] at (0,1.08) {$\chi((t-s)/h)=1$};
 \node[below] at (-5.65,-.12) {$s-h$};
 \node[below] at (5.65,-.12) {$s+h$};
 \node[below] at (-3.5,-.12) {$s-\kappa h$};
 \node[below] at (3.5,-.12) {$s+\kappa h$};
 \draw (0,-.10) -- (0,.10);
 \node[below] at (0,-.12) {$s$};
 \node[left] at (-1.42,-1.08) {$s-h^6$};
 \node[right] at (1.42,-1.08) {$s+h^6$};
 \node[below] at (0,-1.23) {Support window for $\varphi((t-s)/h^6)$};
\end{tikzpicture}
\caption{The inner interval lies in the plateau of the scaled cutoff in
\eqref{eq:compoundpulse} (schematic).}
\label{fig:scales}
\end{figure}

On the inner interval $g=h^2+O(h^8)$, $y=O(h^2)$ and
$x=h^{-4}\varphi''((t-s)/h^6)$. With $t=s+h^6 v$ we obtain
\[
 \int_{s-h^6}^{s+h^6} x^2g\dd t
     = \int_{-1}^1 \varphi''(v)^2(1+h^6\varphi(v))\dd v
     \longrightarrow 1 .
\]
On this interval $\int x^2(y^2+g^2)=O(h^2)$. On the rest of
the support $x=O(1)$, $y=O(h)$ and $g=O(h^2)$. This proves the
same mass and error assertions for $x^2g$, with $x^3 L$ already
absent. The pulse may again be multiplied by any fixed real cube
root.

\head{Step 2. Correcting the cubic endpoint}
Put $T_0=T/2$. At stage $j$ place a unit pulse at $s\in(0,T_0)$
and a slow function $f=\delta\psi$ with $\delta>0$. For $j>0$ take
$\psi\in\cc(s,T_0)$, so the two supports are disjoint for small $h$.
For $j=0$ allow any $\psi\in\cc(0,T_0)$, adding the pulse to it.
In this case let $f_{\rm p}$ denote the pulse alone and
$x_{\rm p}=f_{\rm p}^{(r-1)}$. The derivatives $f_{\rm p}^{(i)}$
tend uniformly to zero for $0\le i\le r-2$. Although
$\|x_{\rm p}\|_\infty=O(h^{-1/3})$, we have
$\int|x_{\rm p}|=O(h^{2/3})$ and $\int|x_{\rm p}|^2=O(h^{1/3})$.
Thus all mixed terms in the cubic integrals tend to zero.

Use additional pulses of type $j$ in an interval after $s$ and
the support of $\psi$, before $T_0$, to cancel the limiting
contribution of the mass at $s$ to $R(T_0)$ modulo $U_{j-1}$.
Indeed the vectors $e^{(T_0-t)B}b_j$ span $\R[B]b_j$ over any
open interval in $t$, by analyticity. With these finitely many
masses fixed, the residual modulo $U_{j-1}$ is
$O(\delta^3)+o(1)$. In this quotient the whole trajectory is
bounded as the widths decrease, by the total variation estimates
in Step~1.

We fix these widths before correcting the other components.
For $j\ge1$, choose a fixed splitting of the flag of subspaces
$U_i$. In a later unused interval use pulses of type $j-1$ to
cancel the component of $R(T_0)$ in $U_{j-1}/U_{j-2}$. The
needed masses are finite for the widths already chosen, even if
they grow when those widths shrink. The new widths can thus be
chosen sufficiently small to keep the errors in this and all
previously treated quotients below any prescribed tolerance.
In fact in the quotient by $U_{j-1}$ the change in the cubic
trajectory is uniformly small, since all later monomials have
vanishing $L^1$ norm. We continue in decreasing order to type
zero, each time in a fresh interval. Hence we can arrange
$R(T_0)=O(\delta^3)$. The linear block is zero there.

By the regular-loop and dilation argument in
Section~\ref{subsec:rankone}, we can now close the lower blocks on
$(T_0,T)$ with an input of size $O_T(\delta)$. Its contribution
to $Z(T)$ beyond the linear transport is $O_T(\delta^4)$. The
sign condition on $\ell$ applies to this return.

\head{Step 3. The coefficient of $\delta$}
By induction $[\ell]C U_{j-1}=0$. The quotient by $U_{j-1}$
therefore suffices to compute $\lambda(t) C R(t)$ exactly.
In this quotient the cubic trajectory induced by the first pulse
tends, away from $s$ and before the corrections, to zero for $t<s$
and to $e^{(t-s)B} b_j$ for $t>s$. The slow part alone contributes
$O(\delta^3)$ to $R$. On the pulses themselves $\int|f|\to0$
for each fixed mass, so their direct contribution to the integral
of $f\lambda C R$ tends to zero. These limits hold successively
in the choice of widths in Step~2. Large components in $U_{j-1}$
are annihilated identically.

At stage zero, on the overlap with the slow function, the term
$x^3 L$ contributes in the limit
$\delta\,\lambda(s)L_\psi(s)$, where $L_\psi$ is $L$ on the
linear trajectory with $f=\psi$. This follows from the unit
cubic mass and the bounds on $\int|x_{\rm p}|$ and
$\int|x_{\rm p}|^2$ in Step~2. The other local quartic
contributions on the overlap tend to zero, since
$x$ occurs at most quadratically. At subsequent stages
$[\ell]L=0$. Step~1 applies to all the correcting pulses as well.
Thus for each fixed $\delta$ we can take the errors from all
widths below $\delta^4$, obtaining
\[
 \ell Z(T)=\delta\left(
  \mathbf1_{\{j=0\}}\lambda(s)L_\psi(s)
       +\int_s^{T_0}\psi(t)\lambda(t) C e^{(t-s)B}b_j\dd t\right)
                                                     +O(\delta^4).
\]
The slow function alone and the final return both enter the error.

Both signs of $\psi$ are allowed. Letting $\delta\downarrow0$
and testing first with support strictly after $s$ shows that
$\lambda(t) C e^{(t-s)B}b_j=0$ for $s<t<T_0$. As in
Section~\ref{subsec:rankone}, analyticity in the two variables
$T-t,t-s$ gives $[\ell]C\R[B]b_j=0$.
At $j=0$ we may now prescribe the values at $s$ of $\psi$ and,
for $r=3$, of $\psi'$ independently. Hence $[\ell]L=0$.
This completes the induction through each of the asserted stages.

If $[\ell]Q=[\ell]P=0$ we can include the last stage, so
$[\ell]C U_J=0$. The subspace defined by $R\in U_J$ and
$Z\in\bigcap_{v\in[\ell]}\ker v$ is then tangent to both fields
of the graded system. Full rank implies $\ell=0$.
\end{proof}

\subsection{Testing a supporting row on the linear chain}

The next argument treats the local terms in \eqref{eq:readrow}
even when a single compact profile does not close the cubic block.
The odd degree of that block permits exact cancellation without
changing the signs of local quartic integrals.

\begin{proof}[Proof of Proposition~\ref{prop:lowtests}. Graded failure implies an obstruction]
We prove the second implication by contraposition. Suppose the
graded system fails \ST. By Theorem~\ref{thm:cone}
there is a nonzero row $\ell$ nonnegative on $\Kc_4(T)$ for
some $T>0$. For $r=2$, if
\eqref{eq:twotest} fails, every row in $\mathcal N_1$ annihilates
$q_1,a$. Since $[\ell]\subset\mathcal N_1$ by
Lemma~\ref{lem:concentrate}, the same lemma gives $\ell=0$,
a contradiction.

Assume $r=3$. We have $\ell\in\mathcal N_2$ and
$[\ell]L=0$. Thus the term $g C R$ in the row involves only
the forcing $b_3 y^3+b_4 y^2g+b_5g^3$ of the cubic equation.
Its integrated contribution has absolute value at most
\begin{equation}\label{eq:memory}
  C_*\left(\int_0^T |g|\dd t\right)
       \left(\int_0^T\big(|y|^3+|y|^2|g|+|g|^3\big)\dd t\right),
\end{equation}
with $C_*$ bounded for small times.

\head{Step 1. Positivity of the quadratic form}
We claim $\lambda(t)Q\ge0$ for every interior time.
For any $\dim R+1$ functions $g_i$ with disjoint compact supports
inside $(0,T)$, we can take
\[
              g=\sum_i\alpha_i g_i,\qquad \max_i|\alpha_i|=1,
                    \qquad R(T;g)=0 .
\]
Indeed $R(T;g)=\sum_i\alpha_i^3 R(T;g_i)$, so a real linear
dependence and real cube roots suffice. The integrals of the local
quartic terms are then sums with coefficients $\alpha_i^4$.
Estimate \eqref{eq:memory} includes all interactions between the
different intervals.

If $\lambda(t)Q$ were negative on some pair $(y_0,g_0)$, it
would remain negative on that pair on an open interval. Choose
$\dim R+1$ distinct times $s_i$ there, with disjoint small
neighborhoods. In each take a smooth compactly supported background
$G_i$ with $(G_i',G_i)(s_i)=(y_0,g_0)$, and put
\[
       g_i(t)=G_i(t)+\delta h\varphi((t-s_i)/h)
\]
for a nonzero $\varphi\in\cc(-1,1)$. Fix $\delta>0$ sufficiently
small. On the inner support the pair $(g_i',g_i)$ differs from
$(y_0,g_0)$ by $O(\delta+h)$, and
$g_i''=G_i''+\delta\varphi''((t-s_i)/h)/h$.
Thus each integral of $\lambda(t)x^2 Q$ is at most
$-c_\delta/h+O(1)$ with $c_\delta>0$. The local $P$ integrals
and \eqref{eq:memory} are bounded since $y,g$ are bounded.
The combined function contradicts nonnegativity, proving the claim.

Let $v$ be the average of $\lambda(t)$ on $(0,T)$.
Then $[v]\subset[\ell]$, and $vQ$ is nonnegative. Here we use
that $\Span\{\lambda(t):0<t<T\}=[\ell]$, by analyticity of
the matrix exponential.
If $v q_1>0$, the nonnegative binary form $vQ$ is either positive
definite or of rank one. In the latter case every $\lambda(t)Q$
vanishes on $\ker(vQ)$ by nonnegativity. All these forms are
multiples of $vQ$, hence so are those in $[v]Q$ by analyticity.
Thus $v$ satisfies Proposition~\ref{prop:lowtests}(1).

\head{Step 2. The coefficient of $y^4$}
If $v q_1=0$, the nonnegative forms have the form
$\lambda(t)Q=\gamma(t)g^2$ with $\gamma(t)=\lambda(t)q_3\ge0$.
In particular $[\ell]q_1=[\ell]q_2=0$. We claim
\begin{equation}\label{eq:margin}
                 \lambda(t)a+\gamma(t)/9\ge0 .
\end{equation}
If \eqref{eq:margin} fails at an interior time $t$, there is
a profile $\varphi\in\cc(0,1)$ for which
\begin{equation*}\tag{13.10a}\label{eq:profile}
  \int_0^1\!\left(\gamma(t)\varphi(s)^2\varphi''(s)^2+
                         \lambda(t)a\,\varphi'(s)^4\right)\dd s<0 .
\end{equation*}
For $\gamma(t)>0$ use the profiles in the proof of
Proposition~\ref{prop:threshold}. For $\gamma(t)=0$ any nonzero
profile suffices. The same strict sign holds throughout a smaller
open interval. At $\dim R+1$ distinct times $s_i$ there, take
$g_i(t)=\varphi((t-s_i)/h)$ and combine them as in Step~1.
After multiplication by $h^3$, the sum of the two leading integrals
for each profile tends to the left side of \eqref{eq:profile}
at $t=s_i$. All other local terms vanish in this limit.
The bound in \eqref{eq:memory} is
$O(h^{-1})$ before multiplication. Since $\max_i|\alpha_i|=1$,
this contradicts nonnegativity and proves \eqref{eq:margin}.

If $v q_3>0$, averaging \eqref{eq:margin} gives
Proposition~\ref{prop:lowtests}(2). Indeed, zero average in
\eqref{eq:margin} implies vanishing throughout the interval,
hence $[v](a+q_3/9)=0$.
If $v q_3=0$, then $\gamma(t)=0$ throughout, so $[\ell]Q=0$.
If $v a>0$, we obtain Proposition~\ref{prop:lowtests}(3).
In the remaining case \eqref{eq:margin} gives $[\ell]a=0$.

\head{Step 3. The terms of lower derivative order}
We must now have $[\ell]b=0$. Indeed, choose a profile with
$\int\varphi(\varphi')^3\ne0$. A triangular function with unequal
rising and falling times has this property, and smooth approximation
in $W^{1,3}$ preserves it. Reflection changes the sign. If
$\lambda(t)b\ne0$ somewhere, choose the sign giving a negative
integral and use the disjoint profiles of Step~2, this time
multiplying by $h^2$. The other terms, including
\eqref{eq:memory}, tend to zero after this multiplication. This
is again a contradiction.

By Lemma~\ref{lem:concentrate}, $\ell\in\mathcal N_4$.
If $[\ell]c\ne0$, choose a row in $[\ell]$ positive on $c$.
If $[\ell]c=0$ but $[\ell]d_0\ne0$, choose one positive on $d_0$.
Either choice gives Proposition~\ref{prop:lowtests}(4). Otherwise
$[\ell]P=0$, contradicting $\ell\ne0$ by the final assertion of
Lemma~\ref{lem:concentrate}.
\end{proof}

\subsection{One-sided estimates for all analytic realizations}

We now show that each obstruction persists under arbitrary
analytic terms of higher weight, including at equality in
Proposition~\ref{prop:lowtests}(2). For each realization we verify
\eqref{eq:looprow} on small regular loops at a fixed sufficiently
short time $T$.

\begin{proof}[Proof of Proposition~\ref{prop:lowtests}. Obstruction implies failure of \ST]
Given an obstructing row $v$, put $\lambda(t)=v e^{(T-t)A}$
and $U=\|u\|_\infty$. On a true loop the graded linear endpoint
is $O(U^2)$ and $Z(T)=O(U^5)$. Throughout this proof, for a
trajectory or a function of it, $\|\cdot\|_q$ denotes the
$L^q(0,T)$ norm. For a control we retain Definition~\ref{def:stlc}.

\head{Two linear coordinates}
If some $v\in\mathcal N_1$ has $v q_1\ne0$, choose the sign so
$v q_1>0$. Otherwise take $v\in\mathcal N_1$ with $v a>0$.
In this second case $[v]q_1=0$ by invariance of $\mathcal N_1$.
In both cases only $b_2 y^3$ can contribute to the integral of
$y\lambda C R$. Its absolute contribution is bounded by
\[
   C_*\int_0^T |y(t)|\dd t\int_0^T |y|^3\dd t
                                   \le C_* T\int_0^T y^4\dd t .
\]
Since $\int y^4\le4T^2\int x^2 y^2$ by differentiating $y^2$,
in either case $v Z(T)\ge c_T\|y\|_2^4$ with $c_T>0$.
This gives \eqref{eq:looprow} with $f=y$.

\head{Three linear coordinates}
For $v\in\mathcal N_2$ the contribution from $g C R$ satisfies
\eqref{eq:memory}. The right side is bounded by
$C T^2\int y^4$ for small $T$, using $\|g\|_4\le T\|y\|_4$
and H\"older's inequality. In condition~(2) below we need a
sharper bound when $[v](a+q_3/9)=0$.

\parthead{(1)}
For small $T$ we have $\lambda(t)Q\ge c_1(y+\kappa g)^2$
with fixed $\kappa\in\R$ and $c_1>0$. In the positive definite
case take $\kappa=0$. In the rank-one case $\lambda(t)Q$ is
a multiple of $vQ$ by the condition on $[v]Q$, and the multiple
is positive by continuity. Put $w=y+\kappa g$. Since
$\|g\|_4\le T\|y\|_4$, we have $\|y\|_4\le2\|w\|_4$ for small $T$.
As $w(0)=0$, the inequalities
$\|w^2\|_2\le T\|(w^2)'\|_2$ and $w'=x+\kappa y$ give
\[
       \|w\|_4^2\le2T\big(\|w x\|_2+
                               |\kappa|\|w\|_4\|y\|_4\big).
\]
For small $T$ we absorb the term bounded by
$4T|\kappa|\|w\|_4^2$ into the left side. Consequently
$\int_0^T y^4\dd t\le C T^2\int_0^T x^2\lambda(t)Q\dd t$.
Both the absolute integral of $\lambda(t)P$ and the bound
\eqref{eq:memory} are $O(\int_0^T y^4\dd t)$. The positive term
therefore dominates, giving \eqref{eq:looprow} with $f=y$.

\parthead{(2)}
Put $w(t)=\lambda(t)q_3$ and $H=g x+y^2/3$. For small $T$,
$w$ stays bounded below by a positive constant and
$\lambda(t)a+w(t)/9\ge0$. The identities
\begin{align}
 g^2 x^2-y^4/9&=H^2-\tfrac29(gy^3)',\nonumber\\
 (g^2 y^2)'&=2gyH+\tfrac43 gy^3,\qquad
 (g y|y|)'=2|y|H+\tfrac13 |y|^3                           \label{eq:critical}
\end{align}
will control all terms. On a true loop the graded trajectory
satisfies $g(T),y(T)=O(U^2)$. By \eqref{eq:square},
\begin{equation}\label{eq:Hcontrol}
 \|H\|_2^2\ge \frac{2}{9T}\|y\|_2^4-O_T(U^8).
\end{equation}
Moreover, $\|g\|_\infty\le\sqrt T\|y\|_2$, whence
$\|g y\|_2^2\le T\|y\|_2^4$ and $\int_0^T g^4\dd t\le T^3\|y\|_2^4$.

After integrating the first identity of \eqref{eq:critical}
against $w$, the boundary term is $O_T(U^8)$. The coefficient of
$g y^3$ in the remaining integral is
$D(t)=\lambda(t)b+2w'(t)/9$, bounded with its first derivative.
For any $\eta>0$, we use the second identity in \eqref{eq:critical}
to write $gy^3=\tfrac34(g^2y^2)'-\tfrac32 gyH$. Integration by
parts and Young's inequality give
\[
 \left|\int_0^T D(t)g y^3\dd t\right|
       \le \eta\|H\|_2^2+C_\eta T\|y\|_2^4+O_T(U^8).
\]
Integrating the third identity in \eqref{eq:critical}, for
$(g y|y|)'$, gives the bound needed for the cubic state,
\[
          \int_0^T |y|^3\dd t\le 6\|y\|_2\|H\|_2+O_T(U^6).
\]
Since $\int_0^T |g|\dd t\le T^{3/2}\|y\|_2$ and
$\|g\|_3\le T\|y\|_3$, the bound \eqref{eq:memory} is at most
$\eta\|H\|_2^2+C_\eta T^3\|y\|_2^4+O_T(U^7)$. We choose $\eta$
small compared with the positive lower bound for $w$ and then
take $T$ small. By \eqref{eq:Hcontrol},
$vZ(T)\ge c_T\|y\|_2^4-O_T(U^7)$ with $c_T>0$. For $U\le1$
this gives \eqref{eq:looprow} with $f=y$ even when
$[v](a+q_3/9)=0$.

\parthead{(3)}
For small $T$, the coefficient $\lambda(t)a$ remains bounded below by
a positive constant. By \eqref{eq:memory} and
$\|g\|_4\le T\|y\|_4$, the remaining terms together have
absolute integral at most $CT\int_0^T y^4\dd t$. This again
gives \eqref{eq:looprow} with $f=y$.

\parthead{(4)}
Because $v\in\mathcal N_4$, we have $\lambda(t)C U_4=0$, so only the
forcing term $b_5g^3$ contributes to the coupled integral in
\eqref{eq:readrow}. By H\"older's inequality and boundedness of the
matrix exponentials,
\[
 \left|\int_0^T g(t)\lambda(t)C R(t)\dd t\right|
 =\left|\int_0^T g(t)\lambda(t)C
       \int_0^t e^{(t-s)B}b_5g(s)^3\dd s\dd t\right|
 \le C_* T\int_0^T g^4\dd t .
\]
If $v c>0$, the term in $g^2 y^2$ dominates for small $T$ by
$\int_0^T g^4\dd t\le4T^2\int_0^T g^2 y^2\dd t$.
Otherwise $[v]c=0$ and $\lambda(t)d_0$ stays bounded below by
a positive constant. In either case we obtain \eqref{eq:looprow}
with $f=g$.

Thus each obstruction excludes \ST\ for every analytic
realization of the prescribed fourth-order data.
\end{proof}

\subsection{Completion of the finite tests}\label{subsec:completefour}

The preceding decisions on $\mathcal F_4$ also describe the
realizations when the prescribed values do not span the whole space.

\begin{proof}[Proof of Theorem~\ref{thm:finitefour}]
If $r=0$, both fields vanish at zero in every realization, so
none is \ST. The zero fields realize these data. For $r>0$ we
always have the polynomial realization $F^{[4]}$ of
Lemma~\ref{lem:normal}. Proposition~\ref{prop:quadratic} excludes
every controllable realization if $\mathcal F_2\ne\mathcal F_1$,
and \eqref{eq:even} does so if
$E(L_4)\notin\mathcal F_3$.

In the remaining cases, if $\mathcal F_4=\mathcal F_3$, the
graded system on $\mathcal F_4$ has only odd blocks and is
\ST\ by Theorem~\ref{thm:cone}, for any $r>0$. If the fourth
block is nonempty, the hypotheses give $1\le r\le3$. For $r=1$
the graded system is \ST\ by Section~\ref{subsec:rankone}.
For $r=2,3$, Proposition~\ref{prop:lowtests} either excludes
every controllable realization or gives \ST\ on the graded system.

When the graded system is \ST\ and $\mathcal F_4=\R^d$,
Theorem~\ref{thm:cone} gives \ST\ for every realization. Suppose
instead that the graded system is \ST\ and $\mathcal F_4$ is a
proper subspace. The complementary rows of $F^{[4]}$ vanish,
giving a negative witness. For a positive witness, we keep
the old rows and use the complementary coordinates for the chain
\[
      \dot z_1=x^5,\qquad \dot z_i=z_{i-1}
                         \quad(2\le i\le d-\dim\mathcal F_4),
\]
using the input coordinate $x$ of Lemma~\ref{lem:normal}.
We assign weight five to exactly these missing coordinates.
The data through order four are unchanged. The evaluations of
$\Delta^i L_5$ for $0\le i<d-\dim\mathcal F_4$ project to $5!$
times the successive new coordinate vectors. Thus the enlarged
graded system has full rank and satisfies \eqref{eq:polar},
since the new block is odd. Theorem~\ref{thm:cone} proves
\ST\ in the original dimension $d$.

All tests use the finite table in Theorem~\ref{thm:drift}.
Cyclic spans need only finitely many matrix powers by
Cayley--Hamilton. Positivity and rank of a binary quadratic
form are tests on its coefficients. Existence of a row in
Proposition~\ref{prop:lowtests} is therefore a finite first-order
polynomial condition over $\R$. By real quantifier elimination
\cite[Theorems~1.9 and~2.6]{Coste} as stated after
Construction~\ref{con:tests}, finitely many arithmetic operations
and order comparisons suffice. The signs and ranks are tested
over $\R$ even for rational data.

The witnesses have ordinary degree at most five. For rational
data we can compute the frame and $F^{[4]}$ over $\Q$. The fifth
power, the linear chain and the linear frame change then give
polynomial witnesses over $\Q$ as well.
\end{proof}

To see how the cubic block affects the decision, consider the
six-dimensional system with $r=3$ given by
\begin{equation}\label{eq:mixedexample}
 \dot x=u,\quad \dot y=x,\quad \dot g=y,\quad
 \dot R=x^2g,\quad
 \dot Z_1=y^4+gR,\quad \dot Z_2=Z_1+g^4 .
\end{equation}
In this example $U_2=\R$ and $C=(1,0)^{\mathsf T}$.
The vectors $C,AC$ span the last block, so $\mathcal N_2=0$.
To check full rank, take $M_i=\Delta^i X_1$ as fields. We have
$[M_0,M_1]=2g\partial_R$ and
$[M_2,[M_0,M_1]]=2\partial_R$. Also
$[\partial_R,f_0]=g\partial_{Z_1}$,
$[M_2,g\partial_{Z_1}]=\partial_{Z_1}$ and
$[\partial_{Z_1},f_0]=\partial_{Z_2}$. Thus
Proposition~\ref{prop:lowtests} and Theorem~\ref{thm:finitefour}
give \ST\ for every realization through order four. If we delete
$gR$, the bracket $\ad_{M_1}^3 M_2$ has value $24\partial_{Z_1}$
at zero, so full rank persists. Now $C=0$ and the first row
satisfies condition (3) of Proposition~\ref{prop:lowtests}.
No realization through order four is \ST.

\section{Conclusion}\label{sec:end}

Theorem~\ref{thm:main} answers the free-choice question in
\cite[pp.~26--27, Definition~5.3 and Open problem~5.4]{BMq}.
One rational bihomogeneous basis and one partition satisfy
\eqref{eq:suff} and \eqref{eq:nec} at every input cutoff and on
the union of all positive orders. The prescribed-basis question
in \cite[Open problem~1.20]{BMq} remains open here.

The partition attains the minimum bad count in each bidegree.
On the same basis the counts can vary independently within the
bounds of Theorem~\ref{thm:counts}. In bidegree $(4,5)$ a single
bad element cannot be a scalar multiple of a bracket monomial
by Proposition~\ref{prop:tree}. Even on this basis the relative
sizes of the values matter for controllability.

When $\mathcal F_4=\R^d$, Theorem~\ref{thm:extension} bounds
both the degree of a polynomial witness for each attainable
answer and the input order that determines the answer of that
witness. For $\dim\mathcal F_3=d-1$, the next even order above
$k$ suffices. We have no such general bound for higher layers
with several even weights. The two classification implications
and the witness bound leave open a general decision procedure
for a given analytic system.

Theorem~\ref{thm:finitefour} decides the two realization questions
when $\dim\mathcal F_1\le3$ or $\mathcal F_4=\mathcal F_3$,
including all dimensions through four. Full span through order
four then guarantees agreement. Proposition~\ref{prop:gaussian}
gives a fixed five-dimensional system for which no finite cutoff
determines controllability. Its first full rank is at order six.
Whether finite determination can fail at first full rank four
when $\dim\mathcal F_1\ge4$ and $d\ge5$ remains open here.

\section*{Declaration of AI use and author responsibility}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\noindent\textbf{Antigravity (AI assistant)}\quad
Editorial suggestions for the prose, tables and diagrams,
assessed and selectively adapted by Codex

\end{document}